\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multicol,graphicx}
\usepackage{longtable}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[colorlinks=true,linkcolor=linkred,citecolor=citeblue,urlcolor=urlgreen,pdfusetitle,bookmarksnumbered=true,pdflang={en}]{hyperref}

\makeatletter
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}%
  {1.5ex plus .3ex}{.6ex}{\normalfont\bfseries}}
\makeatother
\setlist[enumerate]{itemsep=2pt, topsep=3pt}
\setlist[itemize]{itemsep=2pt, topsep=3pt}
\allowdisplaybreaks[1]
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{mainprop}[maintheorem]{Proposition}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\begin{document}
\title[Prime dilations and weighted supercongruences]{Prime dilations on supersingular discs and weighted supercongruences at CM parameters}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\hypersetup{pdftitle={Prime dilations on supersingular discs and weighted supercongruences at CM parameters},pdfauthor={Vedran Menđušić and Santiago Pineda Montoya}}
\date{30 December 2026}
\subjclass[2020]{11A07, 11F33, 11G15, 11B65, 33C20}
\keywords{Supercongruences, complex multiplication, hypergeometric series, factorial ratios}
\begin{abstract}
At regular inert CM points a truncated period exchanges places
with a quadratic moment. For four factorial ratios and $p\ge5$
this gives a two-step congruence at every cutoff, with the
endpoint factorial retained even when there are carries. We
classify the zeros modulo $p^3$ at length $p$ in forty-four
rational examples. For every unramified lift of a regular
supersingular residue a common analytic series controls the
errors at all heights of either parity. Its coefficients determine
the least recurrence, when one exists, of any finite linear
combination of normalized moments. We also characterize analytic
tests yielding a single endpoint, interpolate at ramified lifts
and compute the relative de Rham class of the endpoint column.
\end{abstract}
\maketitle
\tableofcontents
\par\medskip\begingroup\small\noindent\textbf{Main results.} \hyperref[main:exchange]{\ref*{main:exchange}~exchange}
$\cdot$ \hyperref[main:class]{\ref*{main:class}~zero set}
$\cdot$ \hyperref[main:finite]{\ref*{main:finite}~finite test}
$\cdot$ \hyperref[main:tail]{\ref*{main:tail}~return tail}
$\cdot$ \hyperref[main:observed17]{\ref*{main:observed17}~observed recurrences}.\par\endgroup\medskip

\section{Introduction and main results}
We begin with a question of V.~Men\dj{}u\v{s}i\'c. Which part of
an error survives multiplication of the cutoff by $p$? At length
$mp^r$ write $W_r$ for a weighted sum and
$d_r=W_r-p\chi W_{r-1}$ for its discrepancy with multiplier $\chi$.
Suppose, for example, that an integral column $Q_r$ and a row $c$
satisfy, with $J,c$ integral and $r\ge1$,
\[
 Q_r=p^2JQ_{r-1}+O(p^{3r}),\qquad
 d_r=p^2cQ_{r-1}+O(p^{3r}).
\]
If $cJ=c$, substitution gives
$d_r-p^2d_{r-1}\in p^{3r-1}\mathcal O$ for $r\ge2$,
even if $J$ has order two. Indeed the two remainders from
height $r-1$ are multiplied by $p^2$. This example explains why
one must keep the row as well as the transition. Here we construct
both from the factorial ratio. Theorem~\ref{main:observed17} returns
to the question for combinations of moments at different cutoffs.

Li and Sun \cite{LS} evaluate fourteen sums at length
$p$ and study local splitting. Their Corollary 9.2 proves the congruence
at $1458$ for which \cite[Corollary 28.4]{Joint} used a transfer
comparison. We acknowledge their unconditional result. Our question
concerns all cutoffs, the converse to cancellation and the exceptional
primes across a fixed catalogue.

We work at $p\ge5$ for all four levels and all positive integer
cutoffs. Section~\ref{sec:path13} keeps both endpoint lifts and
the additive column throughout a chain of transfers.

The companion paper \emph{From Picard--Fuchs equations to integral
boundaries of truncated periods}, Theorems A and B and Section 9,
separates the existence of a boundary from the determination of
this CM row. The period alone determines neither the two sheet
signs nor the integral precision. The two-step return proved here
supplies the regular supersingular input at $p\ge5$ for the
height-three calculations in the companion paper \emph{Signed
local factors, Newton polygons and ramification of hypergeometric
truncations}. Its computation at $p=3$ uses a separate argument.
The use of an analytic row over successive heights leads in
Corollary~\ref{c:filter16} to the type of scalar observation studied
in \emph{Exact boundary terms and higher differences of weighted
trinomial sums}, Section 12.

We use the catalogue of Cohen and Guillera \cite{CG}. The construction
in Sections~\ref{sec:digit}--\ref{sec:cmtransport} and the modular
certificates in Section~\ref{sec:catalogue} are given in full below. In particular
we use the frame argument of Z.-H.~Sun described in
Section~\ref{sec:cmtransport}. We make no novelty claim for that
construction, for the one-step weighted congruences or for any
of the fourteen evaluations as statements at length $p$.
In particular, arbitrary cutoffs already occur in Sun's level-one
formula (8.2) under its stated hypotheses \cite{SunL}.
Section~\ref{sec:consequences} compares also \cite{SunQ,SunI}. The two-step estimates for Gauss
transforms in our earlier work concern different sums. We prove integrality
of the normalized weight on the regular open and give a conjugate
formula. Section~\ref{sec:fullreturn} gives the signed return at all
unramified degrees. We also examine 59 branch pairs for weighted
sums and derive seven Ap\'ery congruences at lengths $pn$.
In Section~\ref{s:suncuts17} we use Z.-H.~Sun's two truncations
to evaluate row 19 at every full cutoff. The difference between
the full and half sums at $17^a$ has valuation exactly $a+3$.

\subsection{From a functional to a finite congruence}
The common object is a continuous linear functional on analytic
functions on an open residue disc. Write $\theta=x\,d/dx$.
For an equation $L=P(\theta)-CxH(\theta)$ with $P(0)=0$ and a
continuous right inverse, the test $Z$ factors through $L$
exactly when it kills its homogeneous solutions. If
$Z=\Lambda L$ and $P(n+1)g_{n+1}=CH(n)g_n$, the resulting
boundary at cutoff $n$ is
\[
 \sum_{m<n}g_m Z(x^m)=-P(n)g_n\Lambda(x^n).
\]
Theorem~\ref{th:dual12} includes the converse with the precise
growth condition. For the four levels below $P=X^3$. We construct
the inverse, including on the branch disc, in
Lemma~\ref{lem:inverse12}. The target row of the matrix is exactly
the correction that kills the homogeneous solutions at regular
reduction. At branch reduction there are two tests on the base
disc, and transport on a square-root cover selects the full row.
A single inhomogeneous solution $Ly=1$ then recovers
$\Lambda(1)$ by Proposition~\ref{prop:four12}.

The open-disc theorem applies to arbitrary ramification. Its
conclusion is local analyticity with an explicit precision bound.
To get the stronger integral estimates, we first develop direct
polynomial division and follow three specializations. A CM
self-correspondence selects the middle row, the supersingular
endomorphism ring determines a two-step return, and an Eisenstein
identity forces cancellation of the fourth column at cyclic
endomorphisms. The catalogue records the resulting valuations
and exceptional cutoffs.

\subsection{The four levels and the first consequences}
For each level $N$ take the data
\[
\begin{array}{c|rrl}
 N&C&\alpha&g_k\\\hline
 1&1728&1/6&(6k)!/((3k)!(k!)^3)\\
 2&256&1/4&(4k)!/(k!)^4\\
 3&108&1/3&(2k)!(3k)!/(k!)^5\\
 4&64&1/2&\binom{2k}{k}^{3}
\end{array}
\]
The index $d=1/\alpha$ denotes the signature. Put $w=1/M$,
$R=1-Cw$, $\sigma_0=\alpha(1-\alpha)$ and
\[
 L_n(f)=\sum_{0\le k<n} f(k)g_kw^k,\qquad S_n=L_n(1).
\]
Here $f$ is a polynomial and the dependence on the chosen row is
implicit. In the catalogue in Section~\ref{sec:catalogue}, $e=A/b$
and $D$ is the square class of $s/R$. Define
\[
 a=\frac{C}{2(M-C)},\quad \Delta=e^2-\frac{C\sigma_0}{M-C},
 \qquad P(X)=X^2+(e-a)X+\Delta/2.
\]
A prime $p\ge5$ with $p\nmid M$ is admissible. A regular prime in
the catalogue is an admissible prime with $p\nmid M-C$.
At these primes $b$ and the representative $D$ in the accompanying
table of certificates are units. Inert and split refer to the
quadratic character of $D$ having value $-1$ and $1$, respectively.
We normalize $v_p(p)=1$ and put $v_p(0)=+\infty$. A restricted
series over a ring of integers $\mathcal O$ belongs to
$\mathcal O\langle X\rangle$, so its coefficients tend to zero.
For a general CM point take $w=x(\tau)$, $e=e(\tau)$ and the field
discriminant $D=D_{\Q(\tau)}$ of
Section~\ref{sec:cmtransport}, with $e$ defined by \eqref{eq:cmweight}.
Use $M=1/w$ in the same formulas for $a,\Delta,P$.
Regular unramified reduction means \eqref{eq:cmgood}.

\begin{maintheorem}[Exchange and two steps]\label{main:exchange}
For every catalogue row and every regular inert prime there is a
unit $u\in\Z_p^\times$, independent of $n$, such that for $n\ge1$
\begin{align*}
 S_{pn}&=p^2u L_n(P)+p^3 n^3g_n w^n U(n),\\
 L_{pn}(P)&=u^{-1}S_n+p^3 n^3g_n w^n V(n),\\
 S_{p^2n}-p^2S_n&=p^5 n^3 g_n w^n W(n).
\end{align*}
Here $U,V,W$ are restricted power series over $\Z_p$, constant
modulo $p$. In particular either all the last differences have
valuation $5+3v_p(n)+v_p(g_n)$ or every one gains a digit.
The same assertions hold at every CM point of
Section~\ref{sec:cmtransport} with $w\in\Q_p$, $w,R$ units and
$p\ge5$ inert. In fact $e\in\mathcal O_{\Q_p(w)}$ at every
regular unramified CM point, including those over split primes.
\end{maintheorem}
The proof in Section~\ref{sec:exchange} gives a conjugate version
for the individual steps. It also gives different error exponents
for the other two coordinates.

\begin{maincorollary}[The complete zero set]\label{main:class}
For the unweighted $S_p$ at every admissible prime in the catalogue,
\[
 S_p\equiv0\pmod{p^3}
\]
holds precisely in the following cases, with $i$ denoting the row.
\begin{enumerate}[label=(\roman*)]
\item $i=31$ and $p\equiv2\bmod3$.
\item The regular pairs of Table~\ref{tab:finite}.
\item $(i,p)\in\{(4,23),(8,7),(17,5),(23,13),(38,5)\}$.
\end{enumerate}
For row 31 and $p>5$ inert, at every $j\ge0$ one has
\[
 S_{p^{2j+1}}\equiv p^{2j} S_p\pmod{p^{2j+6}},
 \qquad S_{p^{2j}}\equiv p^{2j}\pmod{p^{2j+3}} .
\]
\end{maincorollary}
See Section~\ref{sec:zeros}. The prime $5$ of row 31 in (i) is the
sixth branch pair. The third digit refers to the coefficient of
$p^2$ after the two lower digits vanish.

\begin{mainprop}[Finite test without CM]\label{main:finite}
Let $p\ge5$, $s_0\in\Z_p$ and $z\in\Z_p$ with $z(1-z)$ a unit.
Write $(t)_k=\prod_{j=0}^{k-1}(t+j)$ and
\[
 h_k=\frac{(1/2)_k(s_0)_k(1-s_0)_k}{(k!)^3},\quad
 Y=\sum_{k<p}h_kz^k,\quad K=\theta Y,\quad B=\theta^2Y,\quad
 \theta=z\,d/dz .
\]
If $Y,K\in p\Z_p$, then $B\in\Z_p^\times$, $Y\in p^2\Z_p$ and
for all integers $r\ge2$
\[
 v_p(Y)\ge r
 \quad\Longleftrightarrow\quad
 K^2+\frac{2p^3 h_p z^p}{z-1}
     \sum_{k=0}^{p-1}\frac{h_k z^k}{p+k}\equiv0\pmod{p^r}.
\]
\end{mainprop}
This is a unit division in a known differential identity.
Section~\ref{sec:finite} gives the proof and the residue criterion.
Sections~\ref{sec:paired} and \ref{sec:other} treat two related
evaluations and the ordinary calculation. Section~\ref{sec:table}
explains the coverage of the fourteen evaluations.

\subsection{Which errors can a scalar sum detect?}
For any of the four levels and $p\ge5$, let $\bar x$ be a finite
value of the modular coordinate on a supersingular elliptic curve
with cyclic $N$-marking, with $\bar x(1-C\bar x)\ne0$.
By Theorem~\ref{th:fullreturn}, $\bar x\in\mathbb F_{p^2}$.
Let $x$ be any lift in the integers $\mathcal O$ of a finite
unramified extension, $\omega$ the Teichm\"uller lift, and
$\epsilon\in\{1,-1\}$ the lift of $(1-C\bar x)^{(p^2-1)/2}$.
For $a=2h+b$, $h\ge0$, $b\in\{0,1\}$, $m\ge1$, $0\le i\le2$, put
\[
 M_{i,a}(m)=\epsilon^{-h}p^{-a}\sum_{k<p^a m}k^ig_kx^k,\qquad
 c_{m,b}=m^3\omega^{p^b m}\lim_{t\to\infty}g_{p^t m},
\]
with $0^0=1$. The factorial limit exists and has valuation $v_p(g_m)$
by Lemma~\ref{lem:block}, since each successive quotient is $1$
modulo $p^{3+3t}$.

\begin{maintheorem}[The tail of the return]\label{main:tail}
The sequence $M_{i,2h+b}(m)$ has a limit $L_{i,b}(m)$.
There are $R_i\in\mathcal O\langle T\rangle$ depending only on
the level, $p,x,i$ such that at every height $a=2h+b$,
\[
 L_{i,b}(m)-M_{i,a}(m)=
 \epsilon^{-h-1}p^{2a+3-i}c_{m,b}R_i(p^a m).
\]
\end{maintheorem}
Theorem~\ref{t:parity15} gives the coefficients and the exact
eventual valuation of a single tail. To test for cancellation
between tails, choose finitely many triples $(i_\nu,b_\nu,m_\nu)$
as above and weights $w_\nu\in\mathcal O$. Write
\begin{align*}
 N_h&=\sum_\nu w_\nu M_{i_\nu,2h+b_\nu}(m_\nu),&
 L&=\sum_\nu w_\nu L_{i_\nu,b_\nu}(m_\nu),\\
 \lambda_j&=\epsilon p^{4+2j},&
 (EN)_h&=N_{h+1}.
\end{align*}
For $j\ge0$ combine the coefficients before testing for a zero,
\[
 a_j=\sum_\nu w_\nu p^{2b_\nu+3-i_\nu}
 c_{m_\nu,b_\nu}(p^{b_\nu}m_\nu)^j[T^j]R_{i_\nu}(T),
 \qquad J=\{j:a_j\ne0\}.
\]

\begin{maintheorem}[Recurrences of observed sums]\label{main:observed17}
For $Q\in\mathcal O[X]$, the sequence $Q(E)N$ vanishes eventually
if and only if $Q(1)L=0$ and $Q(\lambda_j)=0$ for every $j\in J$.
It then vanishes identically. A nonzero annihilator exists exactly
when $J$ is finite, in which case the unique monic one of least
degree is
\[
 (X-1)^{\mathbf 1_{\{L\ne0\}}}\prod_{j\in J}(X-\lambda_j).
\]
If $u=\min\{j:a_jQ(\lambda_j)\ne0\}$ exists and
$2h>v_p(a_uQ(\lambda_u))$, then
\[
 v_p\big((Q(E)N)_h-Q(1)L\big)
          =(4+2u)h+v_p(a_uQ(\lambda_u)).
\]
\end{maintheorem}
Section~\ref{s:observed17} proves this criterion and gives a
construction at arbitrary cutoffs. In Corollary~\ref{c:five17}
combining two cutoffs raises the exact valuation from $4h+3$ to
$6h+4$ for every $h\ge0$. Finiteness of the support cannot in
general be read off from a finite coefficient list.
\section*{Proof strategy and dependencies}
\begin{center}
\begin{tikzpicture}[every node/.style={align=center,font=\small},
box/.style={draw,rounded corners=1pt,text width=41mm,minimum height=12mm},
final/.style={box,thick,fill=black!6},external/.style={box,dashed,draw=citeblue},
arr/.style={-Stealth}]
\node[box] (d) at (0,0) {Factorial bounds\\ Lemmas \ref{lem:block}, \ref{lem:newton}};
\node[box] (f) at (0,-1.85) {Matrix and endpoint\\ Lemmas \ref{lem:column}, \ref{lem:eintegral}};
\node[box] (g) at (5,0) {CM frame\\ Theorem \ref{thm:regularcm}};
\node[box] (t) at (10,0) {Modular certificates\\ Section \ref{sec:catalogue}};
\node[final] (a) at (5,-1.85) {Exchange\\ Theorem \ref{main:exchange}};
\node[final] (b) at (10,-1.85) {Vanishing\\ Corollary \ref{main:class}};
\node[external] (e) at (0,-3.75) {Finite invariant\\ \cite{LS,FP}};
\node[final] (c) at (5,-3.75) {Unit test\\ Proposition \ref{main:finite}};
\node[external] (l) at (10,-3.75) {CM moments\\ \cite{CLDNS}};
\node[box] (p) at (7.5,-5.5) {Short evaluations\\ Sections \ref{sec:finite}, \ref{sec:paired}};
\node[box] (o) at (0,-5.5) {Ordinary locus\\ Section \ref{sec:other}};
\draw[arr] (d)--(f);\draw[arr] (d)--(g);\draw[arr] (g)--(a);
\draw[arr] (f)--(a);\draw[arr] (a)--(b);\draw[arr] (t)--(b);
\draw[arr] (e)--(c);\draw[arr] (c)--(p);\draw[arr] (l)--(p);
\draw[arr] (f.west)--++(-.23,0)|-(o.west);
\end{tikzpicture}
\end{center}
Dashed boxes mark external inputs and grey boxes denote the principal
statements. The CM proof uses modular-curve uniformization and good
reduction. The independent finite route uses the displayed invariant,
which we rederive. The ordinary calculation also uses the modular
coordinate of Section~\ref{sec:cmtransport}. Its scalar is not an input
to Theorem~\ref{main:exchange}.

\begin{center}
\begin{tikzpicture}[every node/.style={align=center,font=\small},
box/.style={draw,rounded corners=1pt,text width=41mm,minimum height=11mm},
arr/.style={-Stealth}]
\node[box] (a) at (0,0) {Wronskian\\Lemma \ref{lem:pairedwr}};
\node[box] (b) at (5,0) {One input\\Proposition \ref{prop:cover1}};
\node[box] (c) at (10,0) {Seven weights\\Corollary \ref{cor:cover7}};
\node[box] (d) at (0,-1.65) {Finite cover\\Lemma \ref{lem:aperyblock}};
\node[box] (e) at (5,-1.65) {Proposition \ref{prop:paired}\\Lemma \ref{lem:aperycontract}};
\node[box] (g) at (10,-1.65) {Period at $1/54$\\Corollary \ref{cor:apery54}};
\draw[arr](a)--(b);\draw[arr](b)--(c);\draw[arr](d)--(b);
\draw[arr](c)--(g);\draw[arr](e)--(g);
\end{tikzpicture}
\end{center}
The exact denominator proposition has a separate hypothesis on
weighted endpoints. Its seven applications use Theorem~\ref{thm:regularcm}
at regular primes and Lemma~\ref{lem:branchweak} at the branch.

\subsection*{The return and its scalar consequences}
\begin{center}
\begin{tikzpicture}[every node/.style={align=center,font=\small},
box/.style={draw,rounded corners=1pt,text width=41mm,minimum height=12mm},
final/.style={box,thick,fill=black!6},external/.style={box,dashed,draw=citeblue},
arr/.style={-Stealth}]
\node[box] (a) at (0,0) {Integral matrix\\Lemma \ref{lem:column}};
\node[box] (b) at (5,0) {Signed return\\Theorem \ref{th:fullreturn}};
\node[external] (c) at (10,0) {Endomorphisms\\\cite{Voight}};
\node[box] (d) at (0,-1.75) {Factorial limit\\Lemma \ref{lem:block}};
\node[final] (e) at (5,-1.75) {Common tail\\Theorems \ref{main:tail}, \ref{t:parity15}};
\node[box] (f) at (10,-1.75) {One cutoff\\Corollary \ref{c:filter16}};
\node[final] (g) at (5,-3.5) {Observed sums\\Theorem \ref{main:observed17}};
\node[box] (h) at (10,-3.5) {Several cutoffs\\Corollary \ref{c:cutoffs17}};
\draw[arr](a)--(b);\draw[arr](c)--(b);\draw[arr](b)--(e);
\draw[arr](d)--(e);\draw[arr](e)--(f);\draw[arr](e)--(g);\draw[arr](g)--(h);
\end{tikzpicture}
\end{center}
The sign comes from the supersingular correspondence, independently
of the CM catalogue. The same tail at all cutoffs makes it possible
to cancel any prescribed initial set of coefficients by taking
finite differences in the cutoff. This construction is separate
from applying a polynomial in the height shift.

\subsection*{The endpoint and the comparison problem}
\begin{center}
\begin{tikzpicture}[every node/.style={align=center,font=\small},
box/.style={draw,rounded corners=1pt,text width=41mm,minimum height=12mm},
arr/.style={-Stealth}]
\node[box] (a) at (0,0) {Analytic tests\\Theorem \ref{th:dual12}};
\node[box] (b) at (5,0) {Right inverse\\Lemma \ref{lem:inverse12}};
\node[box] (c) at (10,0) {Branch transport\\Section \ref{sec:branch}};
\node[box] (d) at (0,-1.75) {Extended digit\\Lemma \ref{lem:inh}};
\node[box] (e) at (5,-1.75) {Moving lifts\\Theorem \ref{th:open12}};
\node[box] (f) at (10,-1.75) {Changing the target\\Proposition \ref{prop:four12}};
\node[box] (g) at (0,-3.5) {Relative class\\Theorem \ref{th:relative}};
\node[box] (h) at (5,-3.5) {Direct computation\\Proposition \ref{p:direct17}};
\node[box] (i) at (10,-3.5) {Composition\\Proposition \ref{prop:compose13}};
\draw[arr](a)--(e);\draw[arr](b)--(e);\draw[arr](c)--(e);
\draw[arr](e)--(f);\draw[arr](d)--(g);\draw[arr](f)--(h);\draw[arr](f)--(i);
\end{tikzpicture}
\end{center}
For the extended system the additive column also enters the
Eisenstein identity of Proposition~\ref{prop:trace} and the
cyclic cancellation of Theorem~\ref{thm:loop}.
Theorem~\ref{th:relative} computes the relative class of a specified
connection. To use it in formula~(40) of the comparison paper one
must identify the geometric extension, its normalization and the
representative at the marked point. The regular CM multiplier
\eqref{eq:cmrow}, used there to fix a scalar, is proved here
without a regulator identity.

\section{A full digit and its exact primitive}\label{sec:digit}

This section works before any modular specialization. We reconstruct the
factorial transfer of \cite{SPdigit,SPmult} in two independent arguments.
Keeping the quotient in the division, even after identifying the
remainder, is the step that permits estimates at a carry.

\subsection{Growth of the factorial interpolation}

Let $v=v_p$, normalized by $v(p)=1$, with $p\ge5$. Use the constants
$C,\alpha$ and integers $g_j$ from the introduction. Put
\[
 H(X)=(X+1/2)(X+\alpha)(X+1-\alpha),\qquad R(x)=1-Cx .
\]
Cancellation of factorials gives
$j^3g_j=C H(j-1)g_{j-1}$ for $j\ge1$.
Write $g_j=\prod_d((dj)!)^{\epsilon_d}$ with
$\sum d\epsilon_d=0$. For instance the nonzero entries for level one
are $\epsilon_6=1,\epsilon_3=-1,\epsilon_1=-3$.

\begin{lemma}\label{lem:block}
There is a series $\Phi\in1+p^3 X^3\Z_p\langle X\rangle$ such that
$\Phi(n)=g_{pn}/g_n$ for every integer $n\ge0$. Its coefficients of
degree $j>0$ have valuations at least
$\max(3,j/2,\min(j,p-2))$. Here angle brackets mean that coefficients
tend to zero $p$-adically.
\end{lemma}
\begin{proof}
Set $h_s=\sum_{i=1}^{p-1}i^{-s}$ and
\[
 L(X)=\sum_{s\ge1}(-1)^{s-1}p^s h_sX^s/s
     =\log\prod_{i=1}^{p-1}(1+pX/i).
\]
Let $P_s(0)=0$ and $P_s(X+1)-P_s(X)=X^s$. Expanding $X^s$ in
integral falling factorials and summing them replaces the term of
degree $i$ by the falling factorial of degree $i+1$ divided by $i+1$.
Thus the $s$th summand of
$B(X)=\sum_{s\ge1}(-1)^{s-1}p^s h_sP_s(X)/s$ has degree at most $s+1$
and valuation at least
\[
 d_s=s+v(h_s)-v(s)-\lfloor\log_p(s+1)\rfloor .
\]
Summing powers in $\mathbb F_p^\times$ gives $v(h_s)\ge1$ unless
$p-1\mid s$. Pairing $i$ and $p-i$ gives
$2h_1\equiv-p h_2\bmod p^2$, so $v(h_1)\ge2$.
It follows that $d_s\ge3$ and $d_s\ge (s+1)/2+1/4$.
Indeed for $1\le s\le7$ the respective lower bounds
$3,3,3,3,4,5,6$ suffice, using $5\mid h_5$ at $p=5$.
For $s\ge8$ use $s-2\log_5(s+1)$ and monotonicity of the difference.
Also $d_s\ge\min(s+1,p-2)$ by the same harmonic sum for $s<p-1$,
by direct substitution for $s=p-1,p$, and by
$s-2\lfloor\log_p(s+1)\rfloor\ge p-2$ for $s>p$.

Consequently $B$ converges, and
\[
 \exp B(n)=\frac{(pn)!}{p^n n!((p-1)!)^n}.
\]
The substitution $i\mapsto p-i$ gives $L(-1-X)=L(X)$.
Thus $-B(-X)$ has the same forward difference and initial value as
$B$. Equality on the nonnegative integers gives equality of series.
Now $B_*=\sum_d\epsilon_d B(dX)$ is odd with zero linear term.
Set $\Phi=\exp B_*$. Balance cancels all auxiliary factorials. In a
term of $B_*^a/a!$ the loss $v(a!)\le(a-1)/(p-1)$ is absorbed by the
$a/4$ margin. The bound $\min(j,p-2)$ follows by subadditivity for
$a<p$ and from $3a-v(a!)\ge p-2$ for $a\ge p$. This also proves the
claimed divisibility and the absence of terms in degrees one and two.
\end{proof}

\subsection{A stronger Newton estimate}\label{sec:newton}
We will need sharper bounds in large degree. For an integer $j\ge0$
define the nondecreasing weight
\[
 \mathcal W_p(j)=\min_{a\ge j}\big\{a-v_p(a!)\big\}.
\]
The minimum exists by Legendre's formula. We abbreviate this
function to $\mathcal W$ within the proof. It satisfies
\[
 \mathcal W(i+j)\le\mathcal W(i)+\mathcal W(j),\qquad
 \frac{p-2}{p-1}j\le\mathcal W(j)\le j .
\]
For the first inequality take minimizing indices $a,b$ and use
the integrality of $\binom{a+b}a$. The second follows by bounding
$v_p(a!)$ above by $a/(p-1)$ and trying $a=j$ for the upper
bound. In particular $\mathcal W(j)=j$ for $0\le j<p$,
using $v_p(a!)\le(a-1)/(p-1)$ for $a\ge1$ and rounding up.
Its increments are zero or one by subadditivity with $i=1$.

\begin{lemma}[Newton bound]\label{lem:newton}
Suppose $a_n=\prod_d((dn)!)^{\epsilon_d}$ with finitely many
integer exponents, $\sum d\epsilon_d=0$, and
$\sum_{p\nmid d} d\epsilon_d=0$. The factorial interpolation
$\Phi(n)=a_{pn}/a_n$ satisfies
\[
                v_p([X^j]\Phi)\ge\mathcal W_p(j).
\]
The same bound holds for principal-unit exponentials $\lambda^X$
with $\lambda\in1+p\mathcal O$, and is preserved under products.
\end{lemma}
\begin{proof}
Strip off multiples of $p$ from the factorials. Then
\[
 \Phi(n+1)=B(pn)\Phi(n),\qquad
 B(Y)=\prod_d\prod_{\substack{1\le j\le dp\\p\nmid j}}
                         (dY+j)^{\epsilon_d}.
\]
Work in the localization of $\mathbb Z_p[Y]$ at the polynomials
with unit constant. Modulo $p$, one full group of nonzero
residues in the inner product gives $Y^{p-1}-1$ for $p\nmid d$
and $-1$ for $p\mid d$. There are $d$ such groups.
The two balances imply $B\equiv1$. With $B_0=1$ iterate
\[
 B_{a+1}(Y)=\frac{B(Y)B_a(Y+p)-B_a(Y)}p.
\]
Reduction modulo $p$ makes translation by $p$ the identity,
so each term lies in the localization. If
$\Delta u(n)=u(n+1)-u(n)$, induction gives
$\Delta^a\Phi(n)=p^a\Phi(n) B_a(pn)$. Thus the Newton polynomial
$\Delta^a\Phi(0)\binom Xa$ has coefficients of valuation at least
$a-v_p(a!)$. These polynomials sum in the coefficient norm to a
restricted series agreeing with $\Phi$ on all nonnegative integers
by binomial inversion. The two series agree by the identity
principle. The exponential bound is $j-v_p(j!)$ directly.
Subadditivity proves the product assertion.
\end{proof}

For all four sequences in the introduction every active $d$ is
a $p$-unit. In particular both balances hold. The argument also
has a useful refinement. Let $P$ satisfy the weight $\mathcal W_p$
and let $B(X)=\sum b_jX^j$ satisfy $v_p(b_j)\ge j$ and
$b_0\in p\mathcal O$. Then
\begin{equation}\label{eq:newtonweighted}
 v_p([X^j](PB))\ge1+\mathcal W_p(j-1)\qquad(j\ge1).
\end{equation}
Indeed the constant of $B$ gives $1+\mathcal W_p(j)$
and each positive index $i\le j$ gives
$i+\mathcal W_p(j-i)\ge1+\mathcal W_p(j-1)$.

\subsection{An integral division}

Take two arguments $f,g$ in a $p$-adically complete, flat integral
coefficient ring with $f^p=g\lambda$, $\lambda\in1+p\mathcal O$.
Here and below the symbol $\mathcal O$ can denote the coefficient ring
in use. At a cusp the equation for $\lambda$ is interpreted after
cancelling the common power of a uniformizer. Define
\[
 A_r(Y)=\prod_{j=0}^{r-1}\frac{C H(Y+j)}{(Y+j+1)^3},\qquad
 \mathcal C_i(X)=\Phi(X)\lambda^X
       \sum_{r=0}^{p-1}(pX+r)^i A_r(pX) f^r .
\]
An empty product is one, and powers with exponent $X$ use the
exponential and logarithm. The recurrence gives
\[
 g_n g^n\mathcal C_i(n)=\sum_{r=0}^{p-1}(pn+r)^i g_{pn+r}f^{pn+r}.
\]
For $r<p$ every denominator expanded in $pX$ is a unit at zero.
Since $v([X^j]\lambda^X)\ge j-v(j!)$, the coefficient of degree
$j$ of each $\mathcal C_i$ has valuation at least
$\max(j/2,\min(j,p-2))$. In particular the reductions modulo $p^3$
have degree at most two. For $A,b$ integral write
$\mathcal C=A\mathcal C_0+b\mathcal C_1$. If $\mathcal C(0)\in p\mathcal O$,
all coefficients of degree at least four belong to $p^4\mathcal O$.
Indeed the factors other than $\Phi$ have this property by
$j-v(j!)\ge4$ for $j\ge4$, and the factor multiplying the positive
degrees of $\Phi$ is then zero modulo $p$ in every degree.

For $R(g)$ a unit define
\[
 K_g Q=X^3 Q(X)-C g H(X)Q(X+1).
\]
On polynomials $K_g X^h$ has degree $h+3$ with leading coefficient
$R(g)$. Descending elimination gives a unique decomposition
$Z=K_g Q+\operatorname{rem}_g Z$ with remainder of degree at most two.
The operations are integral and extend by continuity to restricted
series. Uniqueness follows also by reducing modulo every power of $p$.
We identify the remainder with its coefficient row in ascending order.
In reducing $X^j$ the pole order at $R(g)=0$ is at most $(j-2)_+$,
where $u_+=\max(u,0)$. This last estimate will allow continuation to
an outer annulus.

\begin{proposition}[Exact endpoint]\label{prop:exact}
Let $F(f,g)$ have rows $\operatorname{rem}_g\mathcal C_i$ for
$i=0,1,2$. Suppose
$(A,b,0)F=\gamma(A',b',0)$ with all weight coefficients integral
and $\gamma\in p\mathcal O$. Put $S_n(f;A,b)=\sum_{j<n}(A+bj)g_j f^j$.
Then for a restricted integral function $u$ constant modulo $p$,
\begin{equation}\label{eq:primitive}
 S_{pn}(f;A,b)-\gamma S_n(g;A',b')
       =p^3n^3g_n g^n u(n).
\end{equation}
The coefficient of $X^i$ in $u$, for $i>0$, has valuation at least
$\mathcal W_p(i+2)-2$.
\end{proposition}
\begin{proof}
Write $\mathcal C-\gamma(A'+b'X)=K_g Q$.
Modulo $p^3$ the left side has degree at most two, so both sides
vanish and $Q$ is zero by uniqueness at this precision. In particular
$\mathcal C(0)\in p\mathcal O$. Modulo $p^4$ the left side has degree
at most three, so the quotient is constant. For a sharp estimate, remove $\Phi\lambda^X$ from
$\mathcal C$. The remaining finite sum has constant term
$\mathcal C(0)$ and coefficient valuation at least $j$ in
degree $j>0$, as its denominators are units in $pX$.
By \eqref{eq:newtonweighted} each coefficient in degree
$j\ge i+3$ has valuation at least $1+\mathcal W_p(i+2)$.
Only these degrees can contribute to $[X^i]Q$. Multiplying by $g_jg^j$ at $X=j$ and using the
recurrence gives the difference between successive values of
$j^3g_jg^jQ(j)$, with the initial term zero and a minus sign at the
upper endpoint. Take $u=-Q/p^3$.
\end{proof}

\subsection{Why this particular matrix is horizontal}

Let $\theta=x\,d/dx$, $H(X)=X^3+\sum_{j<3}H_jX^j$. For the column
of jets $(y,\theta y,\theta^2 y)^{\mathsf t}$ of a solution of
$\theta^3y=CxH(\theta)y$, the companion matrix $A(x)$ has first
two rows $(0,1,0),(0,0,1)$ and last row $Cx(H_0,H_1,H_2)/R(x)$.
Write $D$ for a continuous derivation in the arguments and
$\ell_f=D\log f,\ell_g=D\log g$, assuming the logarithmic derivatives
exist. We have $D\log\lambda=p\ell_f-\ell_g$ in the cancellation
charts in use here, and $R(f)$ is a unit since
$R(f)^p\equiv R(g)\bmod p$. We claim
\begin{equation}\label{eq:horizontal}
 DF=\ell_f A(f)F-\ell_g F A(g).
\end{equation}
For any $P$ we have
\[
 D\operatorname{rem}_g P=\operatorname{rem}_g(DP+\ell_g XP)
                  -\ell_g(\operatorname{rem}_gP)A(g).
\]
For degrees zero through two this is the companion recurrence. On
$K_g Q$ it follows by expanding
$(D+\ell_g X)K_gQ=K_g((D+\ell_g X)Q)$.
Now $(D+\ell_g X)\mathcal C_i=\ell_f\mathcal C_{i+1}$.
In the last row the additional relation is
\[
 \mathcal C_3-Cf\bigl(\mathcal C_3+\sum_{j<3}H_j\mathcal C_j\bigr)
             =p^3K_g(\Phi(X)\lambda^X).
\]
To check it, cancel consecutive terms of the digit by the factorial
recurrence. At $X=n$ the two remaining terms have indices $pn$ and
$p(n+1)$ and the asserted values by Lemma~\ref{lem:block}.
This gives the series identity by uniqueness, or by taking successive
limits at $n=p^a$ after removing each lower coefficient. Reduction proves
\eqref{eq:horizontal}. At a simultaneous cusp with $\lambda(0)=1$
only $r=0$ contributes and reduction is modulo $X^3$. Thus
$F(0)=\operatorname{diag}(1,p,p^2)$ by Lemma~\ref{lem:block}.
This determines a horizontal matrix by its cusp normalization in the
applications below, without an identification with a second realization.

\section{Exact CM rows from cyclic self-isogenies}\label{sec:cmtransport}

The factorial calculation leaves a concrete question. Which linear combination of
the first two rows of the block matrix is carried to its Frobenius conjugate
with a known scalar? We give an answer for every CM point of four modular
curves at the primes specified below. Its inputs are a differential equation,
a prime-to-$p$ correspondence and the expansion at one cusp. In particular,
there is no comparison of a digit matrix with a crystalline realization to check.

We follow Z.-H.~Sun,
\emph{Ramanujan-type supercongruences involving
$\binom{2k}k\binom{3k}k\binom{6k}{3k}$},
\href{https://hexagonmath.org/2612.10570v1}{Hexagon 2612.10570v1},
Sections~2--8. We use his change of frame, common-value lift and determinant
argument. His six examples are at level one. See also his
\href{https://hexagonmath.org/2612.10579v1}{Hexagon 2612.10579v1},
especially Appendix~D, for a distinct-eigenvalue calculation at level two.
Allowing the self-isogeny to vary lets us choose a separable degree at the
prime under consideration, even for a fixed order of complex multiplication.
The second argument of the block matrix will move under Frobenius,
which accommodates nonrational parameters.

For clarity about the assumptions in earlier work, the row proved
here is the input for the regular part of
\cite[Theorem~28.1]{Joint}. Its branch analogue is proved in
Section~\ref{sec:branch}. In particular the two sextic congruences
used as inputs in \cite[Theorem~D]{TF} need not be postulated.
Section~\ref{sec:cover} gives an independent proof for the seven
specific weights. For \cite[Theorem~F]{TF}, we use the finite cubic
argument of Section~\ref{sec:paired}. The fourth digit of \cite[Proposition~28.15]{Joint} and the
following identity (28.14) are treated in
Proposition~\ref{prop:cubic11} and Corollary~\ref{cor:alt11}.
The comparison with the four
recent preprints and a result-by-result account are in
Section~\ref{sec:consequences}.

\subsection{The parameter and the CM weight}

We use $N$ for the modular level in this section. Fix one row of the table
and write $R(x)=1-Cx$.
\[
\begin{array}{c|c|c|c|c}
 N& C&\alpha& g_n& k_\infty\\ \hline
 1&1728&1/6&(6n)!/((3n)!(n!)^3)&3\\
 2&256&1/4&(4n)!/(n!)^4&4\\
 3&108&1/3&(2n)!(3n)!/(n!)^5&6\\
 4&64&1/2&\binom{2n}{n}^{3}&\infty
\end{array}
\]
For $z$ in the upper half-plane put $q=\exp(2\pi i z)$ and
$\partial=(2\pi i)^{-1}d/dz$. Let $j$ be the modular invariant with
leading term $q^{-1}$ and let $\eta$ denote the Dedekind eta function.
For $N=1$ set $x(z)=1/j(z)$. For $N>1$ set
\[
 c_N=N^{6/(N-1)},\qquad
 t_N(z)=\left(\frac{\eta(z)}{\eta(Nz)}\right)^{24/(N-1)},\qquad
 x(z)=\frac{t_N(z)}{(t_N(z)+c_N)^2}.
\]
In all cases $x=q+O(q^2)$. Define
\begin{equation}
 \ell=\partial\log x,\qquad G=\frac{\ell}{\sqrt{R(x)}},
 \qquad e(z)=\frac{1/(2\pi\operatorname{Im}z)-\partial\log G(z)}
                 {\ell(z)} .                                      \label{eq:cmweight}
\end{equation}
The square root has constant term $1$ at the cusp. Locally away from the
branch values either branch gives the same logarithmic derivative.
For $N>1$ we have $\sqrt{R}=(t_N-c_N)/(t_N+c_N)$ near infinity and
$G=-\partial\log t_N$. At level one, $G^2=E_4$ by
$\ell=E_6/E_4$ and $R=E_6^2/E_4^3$, where $E_4,E_6$ are normalized
Eisenstein series. The transformation law for $G$ is that of a form of
weight two up to a locally constant sign. Thus $e(z)$ is invariant under
$\Gamma_0(N)$ and the Fricke involution when present. Indeed for a
real determinant-one representative $\gamma$ with bottom row $(c,d)$,
both $1/(2\pi\operatorname{Im}z)$ and $\partial\log G$ acquire the
same additive term $c(cz+d)/(\pi i)$ after subtracting their respective
weight-two transforms. The denominator transforms with weight two.

Fix an imaginary quadratic $\tau$ with $w=x(\tau)$ finite, nonzero
and $R(w)\ne0$. Write $K_0=\mathbb Q(\tau)$ and let $D_{K_0}<0$ denote
its field discriminant. Fix a $p$-adic place of the algebraic numbers.
Suppose that
\begin{equation}
 p>3,\quad w\text{ lies in a finite unramified extension of }\mathbb Q_p,
 \quad v_p(w)=v_p(R(w))=0 .                                  \label{eq:cmgood}
\end{equation}
On the maximal unramified extension write $\sigma$ for arithmetic Frobenius.
All extensions needed in the argument are finite. Write $\mathcal O$ for
the integers of a sufficiently large such extension. The matrix $F_w$
is the factorial matrix in the basis $(y,\theta y,\theta^2y)$, with
$\theta=x\,d/dx$ and the arguments $(w,\sigma w)$.

\begin{theorem}[CM transfer at a regular reduction]\label{thm:regularcm}
The number $e=e(\tau)$ is algebraic. Under \eqref{eq:cmgood}, both $e$ and
$\sqrt{D_{K_0}}$ belong to an unramified extension. Put
\[
 \varepsilon=\frac{\sigma\sqrt{D_{K_0}}}{\sqrt{D_{K_0}}},\qquad
 \delta_w=\frac{\sigma\sqrt{R(w)}}{\sqrt{R(w)}} .
\]
Then
\begin{equation}
 (e,1,0)F_w=p\varepsilon\delta_w(\sigma e,1,0).                 \label{eq:cmrow}
\end{equation}
For $b\ne0$ such that $A=be$ and $b$ belong to $\mathcal O$, put
$S_n=\sum_{0\le j<n}(A+bj)g_jw^j$. For every $n\ge1$,
\begin{equation}
 S_{pn}-p\varepsilon\delta_w\frac{b}{\sigma b}\,\sigma(S_n)
     \ \in\ p^3n^3g_n\mathcal O .                              \label{eq:cmall}
\end{equation}
If $w,A,b$ are rational, the multiplier of $pS_n$ is
$\big(\frac{D_{K_0} R(w)}{p}\big)$, with the Legendre symbol applied to a
$p$-adic unit. For $n=mp^{r-1}$ the difference has valuation at least
$3r+3v_p(m)+v_p(g_n)$.
\end{theorem}

At a rational parameter the twist from $\sqrt R$ can change the CM
character. At a nonrational parameter the shorter sum naturally occurs
at the conjugate point. Omitting either operation would change the assertion.
We prove the theorem in several steps, beginning with the geometry of
the base curve.

\subsection{Uniformization and the differential equation}

We recall the classical modular-curve facts used below. For the
Hauptmodul and the cusp and elliptic data see R.~S.~Maier,
\href{https://arxiv.org/abs/math/0611041}{\emph{On rationally parametrized
modular equations}}, Tables~1--2, with his parameter $c_N^2/t_N$.
For the good integral model of $X_0(L)$ at $p\nmid L$, we use the
Deligne--Rapoport modular curve \cite{DR}, as reviewed by J.~Parson,
\href{https://math.stanford.edu/~conrad/vigregroup/vigre03/moduli.pdf}
{\emph{Moduli of elliptic curves}}, Sections~7.2--7.3.
At $p>3$ it is smooth and proper with geometrically integral special
fibre. The cusps form a finite \'etale divisor and $q$ is the parameter
at the standard cusp of width one. We spell out the consequences relevant
to the possible branch points.

For $N=2,3,4$, $t_N$ has a simple pole at the standard cusp and a simple
zero at the cusp $0$. Fricke sends it to $c_N^2/t_N$, by the eta
transformation law. Thus $x$ is a coordinate on the Fricke quotient.
The point $t_N=c_N$ is represented by $i/\sqrt N$, as is seen from
positivity of the eta product there. Its underlying elliptic curve has
no extra automorphisms. The point $t_N=-c_N$ is the unique elliptic point
of order two for $N=2$, the unique elliptic point of order three for
$N=3$, and the remaining cusp for $N=4$. Indeed in each case the
exceptional point is fixed by Fricke and differs from $i/\sqrt N$.
Consequently the inverse parameter has a cusp at $0$, order two at
$1/C$ and order $k_\infty$ at infinity, where infinite order denotes a
cusp. At $N=1$ these are the usual three values of $1/j$.

Here is a verification of the particular differential equation needed for
transport. Define rational functions
\[
 a(x)=\frac{Cx}{2R(x)},\qquad b_0(x)=\frac{C\alpha(1-\alpha)x}{4R(x)}.
\]
Locally the function $y=\sqrt{G}$ satisfies
\begin{equation}
 \theta^2 y=a\theta y+b_0y.                                      \label{eq:cmsecond}
\end{equation}
To see this, write the equation as $y''+P y'+Qy=0$ with
$P=(1-a)/x$, $Q=-b_0/x^2$ and ordinary derivatives in $x$. Its
exponents at the three marked values are $(0,0)$, $(0,1/2)$ and
$(\alpha/2,(1-\alpha)/2)$, respectively. The Schwarzian derivative
$\{u,x\}=u'''/u'-3(u''/u')^2/2$ of a ratio of independent solutions
is $2Q-P'-P^2/2$, by differentiating that ratio. At a regular singular
point of exponent difference $d$ its double-pole coefficient is
$(1-d^2)/2$. The local inverse $z=z(x)$ has a single-valued Schwarzian
because changes of branch act by fractional linear transformations.
At each elliptic value it is a fractional linear transform of a local
parameter to the power $1/k$, and at a cusp of the logarithm of a local
parameter. This gives the same double-pole coefficients, including in
the coordinate $1/x$ at infinity. The difference of the two Schwarzians
times $dx^2$ is therefore a quadratic differential with at most three
simple poles on $\mathbb P^1$. Its divisor bound has degree $-4+3<0$,
so it vanishes. Equality of Schwarzians permits the choice of solutions
$y_0,y_1$ with $y_1/y_0=z$. Their Wronskian is a nonzero constant times
$1/(x\sqrt R)$, by $W'=-PW$. Since $dz/dx=1/(2\pi i x\ell)$, we get
$y_0^2$ proportional to $\ell/\sqrt R$. This proves \eqref{eq:cmsecond}.

The symmetric square gives
$\theta^3G=Cx(\theta+1/2)(\theta+\alpha)(\theta+1-\alpha)G$.
The initial value $G(0)=1$ in the $x$-coordinate and the coefficient
recurrence identify its cusp expansion with $\sum g_nx^n$.
Put $v=(\partial\log G)/(2\ell)$. Differentiation gives
\begin{equation}
 \partial\log\ell=\ell(2v-a),\qquad
 \partial v=\ell(b_0+av-v^2).                                  \label{eq:cmriccati}
\end{equation}
These identities specify the correspondence matrix by rational
functions without evaluating a divergent period at a $p$-adic unit.

\subsection{Choosing the correspondence and its integral neighbourhood}

Let $E=\mathbb C/(\mathbb Z+\mathbb Z\tau)$ with its standard cyclic
subgroup of order $N$, generated by $1/N$, and write
$\operatorname{End}(E)=\mathbb Z+\mathbb Z\omega$.
Choose $\beta=1+Np u\omega$ for a positive integer $u$ large enough that
$m=\beta\bar\beta>1$ and $\operatorname{Tr}(\beta)\ne0$.
Then $m\equiv1\pmod{Np}$ and $\beta$ acts trivially on $E[N]$.
Its kernel is cyclic. Otherwise it contains $E[l]$ for a prime $l$,
so $\beta$ factors through $[l]$ and lies in $l\operatorname{End}(E)$,
contrary to its first coordinate $1$. This works for nonmaximal orders.

We obtain a point $P$ of $X_0(Nm)$ over which the two projections to
$X_0(N)$ agree, one forgetting the $m$-subgroup and the other taking
the quotient by it. The corresponding functions in the complex
coordinate $z$ are $x_1=x(z)$ and $x_2=x(mz)$. The point is algebraic
since its first projection is a CM point and the map is finite.
In particular $x_1(P)=x_2(P)=w$. Choose a representative $z_0$ of $P$.
Then $mz_0=\gamma z_0$ with
$\gamma=\left(\begin{smallmatrix}a_1&b_1\\c_1&d_1\end{smallmatrix}\right)
\in\Gamma_0(N)$. The cyclic quotient followed by the identification
acts on the lattice by $m(c_1z_0+d_1)$, equal to $\beta$ up to a sign.
In fact the quotient map with kernel generated by $1/m$ multiplies the coordinate by
$m$, and the identification multiplies it by $c_1z_0+d_1$.
The marked pair has only the automorphisms $\pm1$ by the branch
description above.

We detail why no additional finite set of good primes arises here.
For $N>1$, the divisor of $t_N$ on the smooth integral model has
horizontal part $[0]-[\infty]$. Its vertical part is zero since the
special fibre is integral and the expansion $q^{-1}(1+O(q))$ has
integral coefficients with leading coefficient $1$. The two sections
are disjoint, so $t_N$ defines a morphism to $\mathbb P^1$ also over
$\mathbb Z_p$. On each fibre it has degree one, hence it is an isomorphism
by finiteness and normality. For $N=1$ use $j$ itself. At either
projection of the reduction of $P$, the conditions on $w,R(w)$ rule
out every marked value above. Indeed, for $N>1$ one has
$R=(t_N-c_N)^2/(t_N+c_N)^2$ and $c_N$ is a unit.
There are no extra elliptic points in reduction. In characteristic
$p>3$ extra automorphisms are possible only at $j=0,1728$, and the
cyclic subgroups stable under those automorphisms lift to characteristic
zero by using the standard curves with these invariants and their
finite \'etale $N$-torsion. Both projections are therefore \'etale at
the reduction of $P$. For the first this follows from unique lifting
of the prime-to-$p$ subgroup through a nilpotent thickening, with the
residual automorphisms $\pm1$ acting trivially on the subgroup. The
dual isogeny gives the second. Since $x$ is also \'etale there, $x_1$
and $x_2$ are local \'etale coordinates. Hensel lifting at the residue
point using $x_1=w$ shows that $P$ is defined over an unramified extension.

Take $\mathcal O$ large enough for $P$ and the square roots of the
units $R(w)$. Let $\mathcal R$ be the $p$-adic completion of the
semilocal ring on $X_0(Nm)_{\mathcal O}$ at the reductions of $P$ and
the cusp infinity. Put $t=x_1$. The map
$\mathcal R\to\mathcal O[[t]]$ by cusp expansion is injective. Modulo
$p$ we first localize on the integral special fibre and then complete
the local ring of the smooth cusp, both injective operations. Division
by $p$ and separatedness give the assertion for the completion.
This completion retains a single integral special fibre after
localization. Completing separately at the two maximal ideals
would lose the injectivity into the cusp expansion.
The derivation $D=t\,d/dt$ acts on this ring by \'etaleness. We have
$x_2=t^m u_2$ with $u_2$ a unit and $u_2(0)=1$. At the cusp this follows
from $x(q^m)=q^m+O(q^{2m})$ and $x(q)=q+O(q^2)$ in the completed
local ring, and then by faithful flatness in the local ring itself.
At $P$ it follows from $w$ being a unit. The logarithmic derivatives
$\ell_i=D\log x_i$ are units since their values at the cusp are $1,m$
and both projections are \'etale at the other point.

Define an endomorphism $\varphi$ semilinear over $\sigma$ by lifting the
absolute Frobenius of the special fibre with
\[
 \varphi(t)=T=t^p\left(1+\left(\frac{\sigma w}{w^p}-1\right)\frac{t}{w}\right).
\]
Indeed $T\equiv t^p\pmod p$. Giving the target the
$\mathcal O[t]$-algebra structure via $\sigma,T$, formal \'etaleness
of the semilocal ring over the parameter ring gives the lift uniquely
modulo $p^j$ successively, and passage to the limit gives $\varphi$.
For $v_0\in\mathcal R$,
\[
 (\varphi v_0)(P)=\sigma(v_0(P)),\quad
 (\varphi v_0)(0)=\sigma(v_0(0)),\quad
 D\varphi(v_0)=(D\log T)\varphi(Dv_0).
\]
The first two equalities follow by uniqueness of lifting and the values
$T(w)=\sigma w$, $T(0)=0$. For the last equality the two relative
derivations agree on $t$ and on the coefficient ring, which suffices
by \'etaleness. In particular $x_i^p/\varphi(x_i)\in1+p\mathcal R$,
using $x_2=t^m u_2$. This supplies precisely the two pairs of arguments
needed by the factorial calculation.

\subsection{A common frame and the horizontal correspondence}

We now pass from the companion basis to a frame with constant quadratic
form. Write $A(x)$ for the companion matrix of the third-order equation
in the basis $(y,\theta y,\theta^2y)$, reserving $A$ without an argument
for the constant weight. Define
\[
 E(x)=\begin{pmatrix}
 1&0&0\\0&1/2&0\\-b_0&-a/2&1/2
 \end{pmatrix},\qquad
 B(x)=\begin{pmatrix}
 -a&2&0\\ b_0&0&1\\0&2b_0&a
 \end{pmatrix},\qquad \Pi=\operatorname{diag}(1,p,p^2).
\]
For a solution $y$ of \eqref{eq:cmsecond}, the matrix $E$ sends
the jet of $y^2$ to $(y^2,y\theta y,(\theta y)^2)^{\mathsf t}$.
Polarization supplies three independent solutions by taking products
of two basis elements. Thus $(\theta E+EA)E^{-1}=B+aI$.

For $(f,g)=(x_i,\varphi x_i)$ the block calculation supplies $F(f,g)$
with constant value $\Pi$ and $DF=\ell_f A(f)F-\ell_g FA(g)$, where
$\ell_f=D\log f$, $\ell_g=D\log g$. Define
\[
 \delta=R(f)^{(p-1)/2}
  \left(\frac{R(g)}{R(f)^p}\right)^{1/2},\qquad
 U_i=\delta^{-1} E(f)F(f,g) E(g)^{-1}.
\]
The parenthesized square root is in $1+p\mathcal R$. We have
$\delta^2=R(g)/R(f)$, $D\log\delta=\ell_fa(f)-\ell_ga(g)$, and
$\delta(P)=\delta_w$ since the two square roots of the same unit
are distinguished modulo $p$. It follows that
\begin{equation}
 DU_i=\ell_f B(f)U_i-\ell_g U_i B(g),\qquad U_i(0)=\Pi .
 \label{eq:cmU}
\end{equation}
The constants agree because $E(0)$ is diagonal. Since $F(f,g)$
specializes using the values $w,\sigma w$ alone, both matrices have the
same value $L=\delta_w^{-1}E(w)F_wE(\sigma w)^{-1}$ at $P$.

A solution to $DY=B_1Y-YB_2$ over $\operatorname{Frac}(\mathcal O)[[t]]$
with prescribed constant term is unique if $B_1(0)$ and $B_2(0)$ are nilpotent.
Indeed a first differing coefficient at $t^n$ with $n>0$ would be an
eigenvector of a difference of commuting nilpotents with eigenvalue
$n$. The trace of $B$ is zero, so \eqref{eq:cmU} gives constant determinant.
The quadratic form $Q(v)=v_0 v_2-v_1^2$ has symmetric matrix $H_Q$ satisfying
$B^{\mathsf t}H_Q+H_Q B=0$. The derivative of $U_i^{\mathsf t}H_Q U_i$ is
\[
 -\ell_g(B(g)^{\mathsf t} U_i^{\mathsf t}H_Q U_i+
 U_i^{\mathsf t}H_Q U_i B(g)).
\]
The constant $p^2H_Q$ solves that equation
and agrees at zero, so uniqueness and injectivity give
\begin{equation}
 \det L=p^3,\qquad Q(Lv)=p^2Q(v).                         \label{eq:cmform}
\end{equation}

The correspondence itself is represented by
\[
 K=\ell_1/\ell_2,\qquad
 h=\frac{\ell_2a(x_2)-\ell_1a(x_1)-D\log K}{2\ell_2},\qquad
 M=\frac1K\begin{pmatrix}1&0&0\\h&K&0\\h^2&2hK&K^2\end{pmatrix}.
\]
All entries belong to $\mathcal R$, and $M(0)=\operatorname{diag}(m,1,1/m)$.
Put $v_1=v(z)$ and $v_2=v(mz)$ as in \eqref{eq:cmriccati}.
The ratio $K$ is unchanged on replacing $D$ by $\partial$. Subtracting
the two logarithmic derivatives in \eqref{eq:cmriccati} gives
$h=v_2-Kv_1$. Its derivative, after using
$D\log K=\ell_2a(x_2)-\ell_1a(x_1)-2\ell_2h$, is
\[
 Dh=\ell_2(b_0(x_2)+a(x_2)h-h^2)-\ell_1 K b_0(x_1).
\]
Substitution into the entries of $M$ yields
$DM=\ell_2 B(x_2)M-\ell_1 MB(x_1)$. The latter identity involves
only rational functions and thus holds over the integral neighbourhood.
From this identity, \eqref{eq:cmU} and the chain rule for $\varphi$,
both $MU_1$ and $U_2\varphi(M)$ solve
\[
 DY=\ell_2 B(x_2)Y-(D\log\varphi(x_1))Y B(\varphi(x_1)).
\]
Their constant terms coincide because $M(0)$ commutes with $\Pi$.
Uniqueness and injectivity give equality, and specialization gives
\begin{equation}
 M(P)L=L\sigma(M(P)).                                     \label{eq:cmcommute}
\end{equation}
The identity has been obtained on the same ring at the cusp and the CM point.
The constant normalization therefore survives specialization.
In particular, the two arguments of $F$ agree after specialization
even though their functions on the semilocal curve generally
differ. The coefficient recursion of Section~\ref{sec:digit}
commutes with this evaluation by uniform convergence modulo
each power of $p$.

\subsection{Computing the eigenrow, including the nonsplit case}

Write $d_*=c_1z_0+d_1$, using the bottom row of $\gamma$ above.
The equality $mz_0=\gamma z_0$ implies $m|d_*|^2=1$ by imaginary parts.
The weight-two law for $\ell$ gives
\[
 \kappa=K(P)=\frac1{m d_*^2}=\frac{\overline{d_*}}{d_*}
          =\frac{\bar\beta}{\beta}.
\]
This ratio is neither $1$ nor $-1$, by the choice of $\beta$.
It generates $K_0$ because it has norm one and is nonrational.
The logarithmic derivative of $G$ transforms as in \eqref{eq:cmweight},
so
\[
 v_2(P)=v_1(P)+\frac{c_1}{2\pi i d_*\ell(z_0)},\qquad
 \kappa-1=\frac{-2i c_1\operatorname{Im}(z_0)}{d_*}.
\]
Here $v_i(P)$ means evaluation on the chosen complex representative.
We conclude
\[
 c_*:=\frac{h(P)}{\kappa-1}
   =-v(z_0)+\frac1{4\pi\operatorname{Im}(z_0)\ell(z_0)}
   =\frac{e(\tau)}{2}.
\]
In particular $e$ is algebraic since $h,K$ and $P$ are, independently
of any $p$-adic assumption. Under \eqref{eq:cmgood} the coordinates
$h(P),K(P)$ are unramified, so the same is true of $e$ and
$\sqrt{D_{K_0}}$. This proves $p\nmid D_{K_0}$ and
$\sigma(\kappa)=\kappa^{\varepsilon}$. The division by $\kappa-1$
has taken place in characteristic zero, without a unit assumption.

For $s$ in the coefficient field set
\[
 V(s)=\begin{pmatrix}1&0&0\\s&1&0\\s^2&2s&1\end{pmatrix},
 \qquad J=V(c_*)L V(\sigma c_*)^{-1}.
\]
Direct multiplication shows
$V(c_*)M(P)V(c_*)^{-1}=\operatorname{diag}(\kappa^{-1},1,\kappa)$.
Equation~\eqref{eq:cmcommute} becomes
\[
 \operatorname{diag}(\kappa^{-1},1,\kappa)J
  =J\operatorname{diag}(\kappa^{-\varepsilon},1,\kappa^{\varepsilon}).
\]
Since the eigenvalues are distinct over the field, $J$ is diagonal if
$\varepsilon=1$ and anti-diagonal if $\varepsilon=-1$. The matrices
$V(s)$ preserve $Q$ and have determinant one. The product of the two
outer entries of $J$ is $p^2$ by the coefficient of $v_0v_2$ in
\eqref{eq:cmform}. Its determinant is $p^3$, hence the middle entry
is $\varepsilon p$. The middle row of $V(c_*)E(w)$ is
$(c_*,1/2,0)$. Substitution of $L$ now gives \eqref{eq:cmrow}.

Multiplying by $b$ gives a row with integral coefficients and conjugate
row multiplier $p\varepsilon\delta_w b/\sigma b$.
The factor after $p$ is a unit since Frobenius preserves valuation.
The factorial boundary division therefore gives \eqref{eq:cmall}, with
the shorter sum evaluated at $\sigma w$. For rational data the two
quadratic signs reduce by Euler's criterion to the stated Legendre
symbol, and $v_p(p^3n^3)=3r+3v_p(m)$ when $n=mp^{r-1}$. This
completes the proof of Theorem~\ref{thm:regularcm}.\hfill$\square$

\subsection{What determines a comparison in this frame}

It is useful to isolate how much information is needed to identify
a different construction of Frobenius with the matrix just used.
The cusp normalization matters even when both constructions have the
same eigenvalues, pairing and determinant.

\begin{proposition}[Comparison by a common cusp value]\label{prop:cuspcompare}
Suppose that $Y_1,Y_2$ are matrices over $\mathcal R[1/p]$ satisfying
the two equations \eqref{eq:cmU} with the initial condition omitted.
Assume that their cusp values coincide with a matrix $Y_0$ acting as
the identity on the kernel of $N_0=B(0)$. If
\[
       M(0)Y_0=Y_0 M(0),
\]
then $Y_i=U_i$ on the whole semilocal chart. It is sufficient for the
commutation condition that the two matrices respect the correspondence
$MY_1=Y_2\varphi(M)$.
\end{proposition}

\begin{proof}
At the cusp the logarithmic derivatives have ratio $1:p$ for
source and Frobenius target, even if the source coordinate vanishes
to order greater than one. The constant part of the differential
equation gives $N_0Y_0=pY_0N_0$. Since $N_0\Pi=p\Pi N_0$, the
matrix $Y_0\Pi^{-1}$ commutes with $N_0$. The vectors
$e_3,N_0e_3,N_0^2 e_3$, where $e_3=(0,0,1)^{\mathsf t}$, form a
basis. A commuting matrix is determined by its image of $e_3$,
hence is a polynomial in $N_0$ of degree at most two. Its constant
term is one by the action on the kernel. We get
\[
        Y_0=(I+a_1 N_0+a_2 N_0^2)\Pi .
\]
Conjugating by $\operatorname{diag}(m,1,1/m)$ scales $N_0$ by $m$
and fixes $\Pi$. Thus $(m-1)a_1=(m^2-1)a_2=0$. Because $m>1$
in characteristic zero we have $Y_0=\Pi$. Power-series uniqueness
and the cusp injection now give the assertion. Evaluating the full
correspondence at zero gives the stated sufficient condition.
\end{proof}

Without the correspondence the similitude identity alone would
impose only $2a_2=a_1^2$. Indeed the change of $Q$ under
$I+a_1N_0+a_2N_0^2$ is $(2a_2-a_1^2)v_2^2$. The determinant
is independent of both parameters. In particular, assigning the
three slopes at the cusp cannot supply the comparison. For a
crystalline interpretation one must still exhibit the realization
in this frame, with the indicated direction of Frobenius, a common
regular cusp value normalized on the kernel and the action of the
prime-to-$p$ correspondence. The proposition gives equality whenever
these data are available. The proof of \eqref{eq:cmall} constructs
the required horizontal transport directly and invokes no such
identification or comparison of integral lattices.

\subsection{Scope of the argument}

For the level-one points in Sun's six examples the construction removes
the need to keep one prescribed degree prime to $p$. It does not by itself
settle reductions with $R(w)\equiv0\pmod p$. At those reductions the
coordinate $x$ is ramified and the leading coefficient of the polynomial
division in the factorial argument ceases to be a unit. Even an exact
identity in a regularized geometric frame would still require a separate
integral argument for the boundary term. These two issues explain the
scope of \eqref{eq:cmgood}.

\section{Independent algebraic certificates for the catalogue}\label{sec:catalogue}

We now remove a possible numerical dependency. The parameters and
linear weights below are those of Cohen and Guillera \cite{CG},
with the scale absorbed into $M$. Their formula uses $J_N=1/(Cx)$
and the negative of our $e$ as the constant subtracted from the
summation index. We give a separate way to prove the exact CM field
and weight needed here. It uses two homogeneous terms of an integral
modular equation. It does not require the complex value of any series.

\subsection{How a tangent and a second derivative determine the row}

Use $X=1/x$, a coordinate on the quotient in
Section~\ref{sec:cmtransport}. For a prime $m_0\nmid N$, take
\[
 \mathcal P(X(z),Y)=(Y-X(m_0z))
             \prod_{j=0}^{m_0-1}\bigl(Y-X((z+j)/m_0)\bigr).
\]
The coefficients are polynomials in $X$. Indeed, the factors run over
all cyclic subgroups of order $m_0$, with the marked level transported
to the quotient. The Fricke involution commutes with this unordered
correspondence by quotienting out the two coprime subgroups in either
order. The only poles are above $X=\infty$, since over the cusps
$0,\infty$ the same set is preserved by the correspondence and its
dual. At level four the remaining cusp has denominator of exact
$2$-valuation one, which a prime-to-level correspondence preserves.
Thus the coefficients are functions on a projective line regular
away from infinity. Their degrees are at most $m_0+1$ by their pole
orders at the standard cusp.

At a rational $M\ne0,C$ expand
\[
       \mathcal P(M+t,M+vt)=\sum_{d\ge0}t^d B_d(v).
\]
Suppose $B_0=B_1=0$ and $B_2$ has a simple nonreal quadratic root $v$.
Choose a complex uniformizing point $z_0$ above $M$. The maps are
unramified in the upper half-plane coordinate at the two equal
values, by the three marked values of the quotient. Thus the
displayed product is locally a product of analytic graphs $Y(X)$.
The simple tangent $v$ comes from one of the factors and
\[
               Y'(M)=v,\qquad Y''(M)=-2 B_3(v)/B_2'(v).
\]
The second identity follows by substitution to order three.

The target has the form $\rho z$ with $\rho$ affine of positive
slope $l$, and $\rho z_0=\gamma z_0$ for an element of the modular
group enlarged by Fricke when present. This group acts by rational
fractional linear transformations up to scalar. The nonreal slope
rules out the identity transformation for $\gamma^{-1}\rho$.
Thus $z_0$ is imaginary quadratic. For a real determinant-one
representative with lower row $(c,d)$ we have
$v=l(cz_0+d)^2$, by differentiation of the modular function and
equality of the two values. This belongs to $\Q(z_0)$ also in the
Fricke coset. Hence $\Q(v)=\Q(z_0)$.

The calculation of $h(P)/(K(P)-1)$ in
Section~\ref{sec:cmtransport} applies with $mz$ replaced by $\rho z$.
Indeed only $l|cz_0+d|^2=1$ and the transformation law of $G$ are
used. Take the derivation $d/dX$ in the ratio of logarithmic
derivatives. Then $\ell_1=-1/X$, $\ell_2=-Y'/Y$,
$K=Y/(XY')$, so at $X=M$
\[
 \ell_2(K-1)=(v-1)/M,\qquad
 \frac{d}{dX}\log K=(v-1)/M-Y''(M)/v.
\]
Consequently
\begin{equation}\label{eq:tangent}
 e(z_0)=-1-\frac{C}{2(M-C)}
             -\frac{2M B_3(v)}{v(v-1)B_2'(v)} .
\end{equation}
In particular this is an equality test over a quadratic field.
The auxiliary prime $m_0$ is used only for this complex calculation.
The degree $m$ in the local proof is chosen independently, so $p=m_0$
is permitted.

\subsection{Exact reconstruction and finite verification}

For reproducibility we specify the truncation in \texttt{exactcm.py}.
Write $m=m_0$ locally and $X=q^{-1}u(q)$ with $u(0)=1$. At level
one use $u=E_4^3/\prod_{n\ge1}(1-q^n)^{24}$ and at the other levels
use $X=t_N+2c_N+c_N^2/t_N$. The power sums of the $m$ translated
branches for $1\le i\le m$ are
\[
       T_i=m\sum_{r\in\mathbb Z}[q^{mr+i}]u(q)^i\,q^r .
\]
Only $T_m$ has a negative term, namely $m q^{-1}$. If the product
of the $m$ translated factors has descending coefficients $E_j$
with $E_0=1$, Newton's identity gives
$jE_j=-\sum_{i=1}^jT_i E_{j-i}$. Up to $j=m-1$ all coefficients
are regular, and $E_m$ has sole principal term $-q^{-1}$.
Thus the regular parts through power $m$ require only $u$ through
power $m^2+m$. Multiplying by $Y-X(q^m)$ gives the nonpositive
terms of each coefficient, since $m\ge2$ and the translated
coefficients have at most a simple pole. Subtracting the corresponding
powers of $X$ from highest pole down to the constant determines the
polynomial exactly. The program checks successively the exact Newton
divisions, symmetry of the resulting polynomial, the order two at
$(M,M)$, and the following two tests for a simple quadratic factor
$H_2$ of $B_2$:
\[
 \frac{\operatorname{disc}H_2}{D}\in\Q^{\times2},\qquad
 \Big(\frac{A}{b}+1+\frac{C}{2(M-C)}\Big)v(v-1)B_2'(v)
                  +2M B_3(v)\equiv0\pmod{H_2}.
\]
Here $D$ is a negative representative of $s/(1-C/M)$ modulo
squares. One may use $D=sM(M-C)$, as multiplying by the
square $(M-C)^2$ preserves the class. Both tests pass in each row.
For example, at CG~39, $m_0=11$ and the monic quadratic is
$v^2-14v/11+1$. Its discriminant is $-288/121$ and \eqref{eq:tangent}
gives $3/10$. This certificate identifies the CM data without
rounding complex approximations. The monic factors for all rows are
in \texttt{exactcm.csv}.

\subsection{The catalogue and the first residue}

The following table uses the row numbers of \cite{CG}. The last
column lists all primes $p\ge5$ dividing $M-C$, by trial division.
A dash means
there is no branch prime in range. The signs $s$ are signed
squarefree representatives of $D(1-C/M)$ and every prime divisor
of $s$ above three divides $M$ in the same row.
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{rrrrrrrl}
\toprule CG & $N$ & $M$ & $A$ & $b$ & $s$ & $m_0$ & Branch primes\\\midrule\endhead
\bottomrule\endfoot
$1$ & $1$ & $-3375$ & $8$ & $63$ & $-15$ & $2$ & $7$\\
$2$ & $1$ & $-32768$ & $15$ & $154$ & $-2$ & $3$ & $7,11$\\
$3$ & $1$ & $-884736$ & $25$ & $342$ & $-6$ & $5$ & $19$\\
$4$ & $1$ & $-12288000$ & $31$ & $506$ & $-30$ & $7$ & $11,23$\\
$5$ & $1$ & $-884736000$ & $263$ & $5418$ & $-15$ & $11$ & $7,43$\\
$6$ & $1$ & $-147197952000$ & $10177$ & $261702$ & $-330$ & $17$ & $7,31,67$\\
$7$ & $1$ & $-262537412640768000$ & $13591409$ & $545140134$ & $-10005$ & $41$ & $7,11,19,127,163$\\
$8$ & $1$ & $8000$ & $3$ & $28$ & $-5$ & $3$ & $7$\\
$9$ & $1$ & $54000$ & $1$ & $11$ & $-15$ & $7$ & $11$\\
$10$ & $1$ & $287496$ & $5$ & $63$ & $-33$ & $5$ & $7$\\
$11$ & $1$ & $16581375$ & $8$ & $133$ & $-255$ & $11$ & $7,19$\\
$12$ & $2$ & $-1024$ & $3$ & $20$ & $-1$ & $29$ & $5$\\
$13$ & $2$ & $-3969$ & $8$ & $65$ & $-7$ & $11$ & $5,13$\\
$14$ & $2$ & $-12288$ & $3$ & $28$ & $-3$ & $13$ & $7$\\
$15$ & $2$ & $-82944$ & $23$ & $260$ & $-1$ & $17$ & $5,13$\\
$16$ & $2$ & $-6635520$ & $41$ & $644$ & $-5$ & $29$ & $7,23$\\
$17$ & $2$ & $-199148544$ & $1123$ & $21460$ & $-1$ & $41$ & $5,29,37$\\
$18$ & $2$ & $648$ & $1$ & $7$ & $-1$ & $5$ & $7$\\
$19$ & $2$ & $2304$ & $1$ & $8$ & $-3$ & $7$ & $\text{--}$\\
$20$ & $2$ & $20736$ & $1$ & $10$ & $-2$ & $11$ & $5$\\
$21$ & $2$ & $614656$ & $3$ & $40$ & $-3$ & $19$ & $5$\\
$22$ & $2$ & $2509056$ & $19$ & $280$ & $-11$ & $23$ & $5,7$\\
$23$ & $2$ & $24591257856$ & $1103$ & $26390$ & $-2$ & $59$ & $5,7,13,29$\\
$24$ & $3$ & $-192$ & $1$ & $5$ & $-3$ & $7$ & $5$\\
$25$ & $3$ & $-1728$ & $7$ & $51$ & $-3$ & $13$ & $17$\\
$26$ & $3$ & $-8640$ & $1$ & $9$ & $-15$ & $19$ & $\text{--}$\\
$27$ & $3$ & $-110592$ & $53$ & $615$ & $-3$ & $31$ & $5,41$\\
$28$ & $3$ & $-326592$ & $13$ & $165$ & $-7$ & $37$ & $5,11$\\
$29$ & $3$ & $-27000000$ & $827$ & $14151$ & $-3$ & $67$ & $53,89$\\
$30$ & $3$ & $216$ & $1$ & $6$ & $-3$ & $7$ & $\text{--}$\\
$31$ & $3$ & $1458$ & $2$ & $15$ & $-1$ & $13$ & $5$\\
$32$ & $3$ & $3375$ & $4$ & $33$ & $-3$ & $19$ & $11$\\
$33$ & $4$ & $-64$ & $1$ & $4$ & $-1$ & $17$ & $\text{--}$\\
$34$ & $4$ & $-512$ & $1$ & $6$ & $-2$ & $17$ & $\text{--}$\\
$35$ & $4$ & $256$ & $1$ & $6$ & $-1$ & $13$ & $\text{--}$\\
$36$ & $4$ & $4096$ & $5$ & $42$ & $-1$ & $29$ & $7$\\
$37$ & $2$ & $-144$ & $1$ & $5$ & $-3$ & $7$ & $5$\\
$38$ & $2$ & $81$ & $8$ & $35$ & $1$ & $11$ & $5,7$\\
$39$ & $3$ & $8$ & $3$ & $10$ & $1$ & $11$ & $5$\\
$40$ & $3$ & $64$ & $3$ & $11$ & $1$ & $5$ & $11$\\
$41$ & $3$ & $-27$ & $4$ & $15$ & $-3$ & $19$ & $5$\\
$42$ & $4$ & $-8$ & $1$ & $3$ & $-1$ & $5$ & $\text{--}$\\
$43$ & $4$ & $1$ & $8$ & $21$ & $1$ & $11$ & $7$\\
$44$ & $4$ & $16$ & $1$ & $3$ & $1$ & $7$ & $\text{--}$\\
\end{longtable}

\endgroup

\section{Two outer coordinates at an inert point}\label{sec:exchange}
Write $Z_n(w)=(L_n(1),L_n(X),L_n(X^2))^{\mathsf t}$.
All congruences of series are coefficientwise.

\begin{lemma}[Whole column]\label{lem:column}
Suppose $f^p/g\in1+p\mathcal O$, $f,g$ are units and $1-Cg$ is a unit
in a finite extension of $\Q_p$, $p\ge5$. With the matrix of
Proposition~\ref{prop:exact} one has
\[
 Z_{pn}(f)=F(f,g) Z_n(g)+p^3 n^3g_n g^n \mathbf U(n).
\]
The column $\mathbf U$ is restricted integral and constant modulo $p$.
Column $j$ of $F$ belongs to $p^j\mathcal O^3$ for $0\le j\le2$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:newton} every $\mathcal C_i$ has coefficient
valuation at least $\mathcal W_p(m)$ in degree $m$. Each
digit denominator has unit constant and the substitution $pX$ supplies
one power per degree, including in the moment factor.
Since $\mathcal W_p(4)=4$ and the weight is nondecreasing,
only the cubic term can require division modulo $p^4$.
Its coefficient is in $p^3\mathcal O$ and the leading divisor is a
unit. Thus the quotient is zero modulo $p^3$ and constant modulo $p^4$.
The three low coefficients of the remainder have the asserted
divisibilities. Multiplying the division by $g_jg^j$ at $X=j$,
then summing through $n-1$, gives the displayed column with
$\mathbf U$ equal to the negative quotient column divided by $p^3$.
\end{proof}

\begin{lemma}[Integrality and field of the weight]\label{lem:eintegral}
At every point satisfying \eqref{eq:cmgood} the weight $e$ belongs to
the ring of integers of $\Q_p(w)$. In particular $w\in\Q_p$ implies
$e\in\Z_p$.
\end{lemma}
\begin{proof}
Write $F=F_w$, $\delta=\delta_w$, $a=a(w)$ and
$\Delta=e^2-4b_0(w)$. The argument of
Theorem~\ref{thm:regularcm} up to \eqref{eq:cmrow} takes place over
an unramified field. In particular it divides by $\kappa-1$ in the
field and does not need an integral weight. In that field we have
\[
 TF=\delta J\sigma(T),\qquad
 T=V(e/2)E(w)=
 \begin{pmatrix}1&0&0\\ e/2&1/2&0\\
 \Delta/4&(e-a)/2&1/2\end{pmatrix}.
\]
Use indices $0,1,2$. Lemma~\ref{lem:column} gives $v_p(F_{ij})\ge j$
independently of $T$. Both $a$ and $b_0(w)$ are integral.
If $v_p(e)=-t<0$, then
\[
 v_p(e-a)=-t,\qquad
 v_p(H_*)=-2t,\qquad
 H_*=e(e-a)-\Delta/2=e^2/2-ea+2b_0(w).
\]

In the inert case the first row gives $F_{02}=\delta J_{02}/2\ne0$
and $F_{01}=F_{02}\sigma(e-a)$. The other two rows give
\[
 F_{12}=-eF_{02},\quad F_{11}=-p\delta-eF_{01},\quad
 F_{22}=H_* F_{02},\quad F_{21}=H_*F_{01}+p\delta(e-a).
\]
Thus $v_p(F_{02})\ge2+2t$ and $v_p(F_{01})\ge2+t$.
The two summands of $F_{21}$ have valuations at least $2-t$
and exactly $1-t$, respectively, contradicting $v_p(F_{21})\ge1$.
In the split case $F_{01}=F_{02}=F_{12}=0$ and
\[
 F_{22}=\delta J_{22},\qquad
 F_{21}=F_{22}\sigma(e-a)-p\delta(e-a).
\]
Again the valuation of $F_{21}$ would be $1-t$. This proves
integrality in both cases.

For the field assertion let $K=\Q_p(w)$. It is unramified and
stable under $\sigma$. Both $F$ and $\delta$ are defined over $K$
by the factorial construction and the principal square root in
Section~\ref{sec:cmtransport}. In the inert case the ratio
$F_{01}/F_{02}$ gives $\sigma(e-a)\in K$. In the split case
$F_{00}F_{22}=\delta^2p^2$, so $F_{00}$ is a unit. The identity
$eF_{00}+F_{10}=p\delta\sigma(e)$ has at most one solution in
the unramified field, since a nonzero difference of solutions
would have equal valuation to $p$ times its conjugate. Every
automorphism over $K$ commutes with $\sigma$ and preserves the
identity, hence fixes $e$. This proves the assertion.
\end{proof}

\subsection{Exchange before reduction}
Take a regular CM point as in Theorem~\ref{thm:regularcm}, initially
allowing unramified data. Integrality now follows from Lemma~\ref{lem:eintegral}. Identify a polynomial of
degree at most two with its coefficient row, in increasing order. Put
\[
 T=V(e/2)E(w)=
 \begin{pmatrix}
 1&0&0\\ e/2&1/2&0\\
 \Delta/4&(e-a)/2&1/2
 \end{pmatrix}.
\]
Here $V$ is the lower triangular matrix of
Section~\ref{sec:cmtransport}. Below $V(n)$ denotes
a scalar error function. The last row is precisely $P/2$. The proof
there gives $TF_w=\delta_w J\sigma(T)$. In particular $J$ is integral
because both $T$ and its inverse are integral. At an inert prime
$J$ is antidiagonal and $J_{02}J_{20}=p^2$.
The last entry in the first row of $F_w$ is $\delta_w J_{02}/2$.
By Lemma~\ref{lem:column} its valuation is at least two, so that
\[
 v_p(J_{02})=2,\qquad v_p(J_{20})=0.
\]
This gives the exact row equations
\[
 1\cdot F_w=(\delta_w J_{02}/2)\,\sigma(P),\qquad
 P F_w=2\delta_w J_{20}\cdot1,\qquad
 (X+e)F_w=-p\delta_w (X+\sigma e).
\]
Here $1$ denotes the row of the constant polynomial. At split primes
$J$ is diagonal with the same product of its outer diagonal entries.
Now $(F_w)_{22}=\delta_wJ_{22}$, so $J_{00}$ is a unit and
$(F_w)_{00}=\delta_wJ_{00}$.

\begin{proof}[Proof of Theorem~\ref{main:exchange}]
For $w\in\Q_p$ we have $e\in\Z_p$ by Lemma~\ref{lem:eintegral}, hence $\sigma(T)=T$, $\delta_w^2=1$ and
$u=\delta_w J_{02}/(2p^2)$ lies in $\Z_p^\times$ by the formula for
$(F_w)_{02}$. Apply Lemma~\ref{lem:column} to the first two row
equations. The two error functions are the projections by $1,P$.
Substitute the second identity into the first at length $pn$. As
$g_{pn}/g_n=\Phi(n)$ one obtains
\[
 W(X)=uV(X)+p\,\Phi(X)(w^{p-1})^X U(pX).
\]
This is restricted and its reduction is constant. The coefficient
$w^{p-1}$ belongs to $1+p\Z_p$ because $w$ is a rational unit.
Since $w^n$ is a unit, the valuation assertion follows. This proves
Theorem~\ref{main:exchange}.
\end{proof}

\begin{corollary}[All three error scales]\label{cor:scales}
Under the hypotheses of Theorem~\ref{main:exchange}, set
$D_n(f)=L_{p^2 n}(f)-p^2 L_n(f)$. For
$f=1,X+e,P$, respectively, put $a_f=5,4,3$. Then
\[
 \frac{D_n(f)}{p^{a_f} n^3g_n w^n}
       \equiv\frac{D_1(f)}{p^{a_f}g_1w}\pmod p,
 \qquad n\ge1,
\]
and both sides are integral. For any fixed positive $n$, $j\ge0$,
\[
 S_{p^{2j}n}-p^{2j}S_n
 \ \in\ p^{2j+3+3v_p(n)+v_p(g_n)}\Z_p .
\]
\end{corollary}
\begin{proof}
For $P$ the second application in reverse order gives the normalized
error $u^{-1}U(X)+p^3\Phi(X)(w^{p-1})^XV(pX)$.
For $X+e$ let $Y$ be the projection of $\mathbf U$ by this polynomial.
The normalized error is
$-\delta_wY(X)+p^2\Phi(X)(w^{p-1})^XY(pX)$.
All three reductions are constant. In the telescoping sum for the
second claim, the term with $0\le k<j$ is
$p^{2(j-1-k)}D_{p^{2k}n}(1)$, of valuation at least
$2j+3+4k+3v_p(n)+v_p(g_n)$ by Lemma~\ref{lem:block}.
The assertion includes $j=0$ by the empty sum.
\end{proof}

In particular $p^{-2j} S_{p^{2j}n}$ converges in $\Z_p$ with
tail valuation at least $3+4j+3v_p(n)+v_p(g_n)$.
If $W(1)$ is a unit the bound is exact, since the subsequent terms
have strictly greater valuation. For $n=1$ the limit is a unit.
For $n=p$ and $\Delta=0$, the odd subsequence has its first possible
digit determined by $S_p$, which may itself vanish modulo $p^4$.
The argument makes no nonvanishing assertion at that precision.

The two-step result here concerns the raw factorial sums and
two specified moment rows. For earlier inert two-step estimates
on three binomial transforms see \cite{TF}. The sequences and
the normalized endpoint in Corollary~\ref{cor:scales} differ.

\subsection{The conjugate endpoint and return to the same fibre}
At a moving point put $a=Cw/(2R(w))$,
$\Delta=e^2-C\sigma_0w/R(w)$, with $P$ defined as before.
Here $S_n=S_n(w)$ is unweighted.

\begin{corollary}[Unramified endpoints]\label{cor:orbit}
Assume \eqref{eq:cmgood} and $\varepsilon=-1$. Put $K=\Q_p(w)$,
$u=(F_w)_{02}/p^2$ and $v=\delta_w^2/u$. Then $u,v$ are units in
$K$. For some $W_*\in\mathcal O_K\langle X\rangle$ constant modulo $p$,
\[
 S_{p^2n}-p^2u\,\sigma(v)\,\sigma^2(S_n)
   =p^5 n^3g_n(\sigma^2w)^n W_*(n)\qquad(n\ge1).
\]
If $f=[K:\Q_p]$ is odd then
\[
 S_{p^{2f}n}-p^{2f}S_n
 \in p^{2f+3} n^3g_n\mathcal O_K.
\]
The quotient in this last assertion by $p^{2f+3}n^3g_n w^n$
is again constant modulo $p$ as $n$ varies.
\end{corollary}
\begin{proof}
By the row equations and Lemma~\ref{lem:column} the two steps
have main terms $p^2u\,\sigma(L_n(P))$ and
$v\,\sigma(S_n)$ with errors $p^3n^3g_n(\sigma w)^n U(n)$
and $p^3n^3g_n(\sigma w)^n V(n)$. Their coefficients lie in $K$
by Lemma~\ref{lem:eintegral} and $\delta_w^2=\sigma R(w)/R(w)$.
Substitution gives
\[
 W_*(X)=u\,\sigma(V)(X)+p\,\Phi(X)
       \left((\sigma w)^p/\sigma^2 w\right)^X U(pX).
\]
The base of the exponential is a principal unit. Set $c=u\sigma(v)$.
In $f$ iterations the coefficient of $p^{2f} S_n$ equals
$\prod_{j=0}^{f-1}\sigma^{2j}(c)$. For odd $f$ this is the norm
of $c$, equal to the norm of $\delta_w^2$, hence one. An error
at argument $p^{2k}n$ is multiplied by $p^{2(f-1-k)}$ times a
unit and conjugated by $\sigma^{2(f-1-k)}$. Its valuation is at
least $2f+3+4k+3v_p(n)+v_p(g_n)$ by Lemma~\ref{lem:block}.
Only $k=0$ survives after normalization and reduction. Its
exponential factor is $w^n$ after conjugation. For even
$f$ a product over an orbit of $\sigma^2$ is not automatically
a full norm. Theorem~\ref{th:fullreturn} supplies a different argument on supersingular discs.
\end{proof}

\subsection{A prior quartic CM comparison at regular places}
We give an alternative argument for the regular part of
\cite[Corollary~3.4]{Fricke}. The branch disc is treated separately in Corollary~\ref{cor:qbranch}.

\begin{corollary}\label{cor:fricke}
Let $p\ge5$ and let $u$ be algebraic over $\Q$ and integral in a
finite unramified extension of $\Q_p$, with $u(1-u)(2u-1)$ a unit.
Suppose $E_u:Y^2=X(X^2+X+u/4)$ has complex multiplication by an
order in $K_0$. Write $b=2u-1$, $w=u(1-u)/64$ and $\omega=dX/Y$.
Define $\alpha_u$ by requiring
$\alpha_u\omega+2b\nabla_{\theta}\omega$ to lie on the complementary
CM eigenline, where $\theta=w\,d/dw$. Then $\alpha_u=be$ is
integral. With $g_k=(4k)!/(k!)^4$, $T(n)=L_n(\alpha_u+bX)$ and
$\varepsilon$ as in Theorem~\ref{thm:regularcm},
\[
 T(pn)-p\varepsilon\,\sigma T(n)
     =p^3n^3g_n(\sigma w)^n J_*(n)
\]
for a restricted integral series $J_*$ constant modulo $p$.
In particular the valuation is exactly $3+3v_p(n)+v_p(g_n)$ for
every $n$ if and only if it is three at $n=1$.
\end{corollary}
\begin{proof}
Set $t=64u/(1-u)$ so $w=t/(t+64)^2$. At level two take a
complex lift $\tau$ with $t_2(\tau)=t$. It is imaginary quadratic
since $j(E_u)=(t+256)^3/t^2=j(\tau)$. We include the normalization
calculation of \cite[Lemma~3.2]{Fricke} to identify the weight.
Here $G=2E_2(2\tau)-E_2(\tau)$,
$\ell=bG$ and $E_4=(4-3u)G^2$. For the last identity both sides
are holomorphic weight four forms on $\Gamma_0(2)$ and agree
through the coefficient of $q$. Indeed $(t+256)G^2/(t+64)$ is
regular at $t=-64$ because $G=-\partial\log t$ vanishes at that
elliptic point and $t+64$ has order two there. The valence bound
is one.

Locally the period pair of $\omega$ may be written
$\Omega(1,\tau)$. Choose a flat frame at a nearby nonelliptic point
using equality of the two $j$-invariants. Over a small disc in
the $\tau$-plane the ratio continues by the identity theorem,
also across an elliptic value. The lattice invariant of weight
four is proportional both to $4-3u$ and to $E_4/\Omega^4$ with
fixed nonzero constants. Thus $\Omega^2$ is proportional to $G$,
first away from the zeros and then by continuation. Differentiating
gives for $(be\,\omega+2b\nabla_\theta\omega)/\Omega$ the pair
\[
  (be+\partial\log G/G)(1,\tau)
        +\frac{1}{\pi iG}(0,1)
      =\frac{(1,\bar\tau)}{2\pi\operatorname{Im}(\tau)G}.
\]
The conjugate pair spans the other CM line. The derivative has
a nonzero component transverse to the holomorphic line,
so the specified coefficient is unique. This proves $\alpha_u=be$.
By Lemma~\ref{lem:eintegral} it is integral. Finally $R(w)=b^2$
so $\delta_w=\sigma b/b$. The twist cancels in \eqref{eq:cmrow}
after multiplication by $b$, and Proposition~\ref{prop:exact}
gives the formula. Since $g_1=24$ is a unit, the valuation criterion
is equivalent to $J_*(1)$ being a unit.
\end{proof}

\section{Return on an entire supersingular disc}\label{sec:fullreturn}
We remove the odd-degree restriction. A lift need not be CM.
Let $Z_n(x)$ denote the three monomial moments at $x$ starting
with the unweighted sum. A regular supersingular residue $\bar x$
is the value of the modular coordinate of Section~\ref{sec:cmtransport}
on a supersingular elliptic curve with cyclic $N$-marking, with
$\bar x(1-C\bar x)\ne0$ finite. The two markings over this
coordinate when $N>1$ are related by an isogeny, so the condition
is independent of the choice.

\begin{theorem}[Two steps on the supersingular tube]\label{th:fullreturn}
Let $p\ge5$. A regular supersingular residue lies in
$\mathbb F_{p^2}$. Put $\epsilon_2=(1-C\bar x)^{(p^2-1)/2}$
interpreted as a sign in characteristic zero. Choose any lifts
$x,y$ of $\bar x,\bar x^p$ to the integers of a finite unramified
extension. Then
\begin{equation}\label{eq:ssprod}
 F(x,y)F(y,x)=\epsilon_2p^2I_3.
\end{equation}
For $i=0,1,2$ there are integral restricted series $D_i$ constant
modulo $p$ such that for every $n\ge1$,
\begin{equation}\label{eq:ssrow}
 (Z_{p^2n}(x)-\epsilon_2p^2 Z_n(x))_i
       =p^{5-i}n^3g_n x^n D_i(n).
\end{equation}
For $N>1$ or $\bar x\in\mathbb F_p$ the sign is positive.
\end{theorem}

\subsection{Two independent arguments of the matrix}
In the trace-free system of Section~\ref{sec:cmtransport} write
$U(x,y)=\delta(x,y)^{-1}E(x)F(x,y)E(y)^{-1}$.
On the product of the two closed discs of radius $|p|$ the ratio
$x^p/y$ lies in $1+p\mathcal O\langle X_1,X_2\rangle$ after
writing the arguments as their centres plus $pX_i$. The division of
Section~\ref{sec:digit} works over this ring and gives analytic
entries. Equation~\eqref{eq:cmU} holds separately in both arguments.
Let $T(a,b)$ transport $dY=B(t)Y\,dt/t$ from $b$ to $a$ on one
disc. Its Taylor coefficient of order $j$ has valuation at least
$-v_p(j!)$ by iterated differentiation of integral rational entries
away from poles. This proves convergence. Uniqueness gives
\[
 U(a',b')=T(a',a)U(a,b)T(b,b').
\]
Thus $H(x)=U(x,y)U(y,x)$ is independent of $y$ and changes by
conjugation in $x$. The analogous formula holds for $F$ with
system $A$. The similitude and determinant of $U$ are $p^2,p^3$
by the same cusp calculation as \eqref{eq:cmform}, first for
$y=x^p$ and then by transport, which preserves $Q$ and determinant.

Consider a cyclic correspondence of degree prime to $Np$ with
both projections regular, and the matrix $M$ of
Section~\ref{sec:cmtransport}. Take $P,P'$ over the integers of a
common finite unramified extension. If $P'$ lifts the Frobenius image
of the reduction of $P$, then
\[
 M(P)U(x_1(P),x_1(P'))=U(x_2(P),x_2(P'))M(P').
\]
Indeed the same cusp proof applies without coincidence of the
projections. Use the semilocal ring over $\Z_p$ at the closed point
and cusp, with lift $t\mapsto t^p$ for $t=x_1$. Evaluation of
the lifted functions is at the unique point above the Frobenius
residue with first coordinate $t(P)^p$, by \'etaleness.
The argument uses only the differential equations and the cusp
values. Any other $P'$ in the same residual disc follows by
horizontal transport of $M$ in both projections. All changes
are by multiples of $p$ over unramified charts. More precisely,
if $P'_0$ is the lift just constructed, the transported matrix is
\[
  M(P')=T(x_2(P'),x_2(P'_0))M(P'_0)T(x_1(P'_0),x_1(P')).
\]
This follows by differentiating in the common target parameter
and comparing the value at $P'_0$. Inserting this expression
in the correspondence identity cancels the intermediate
transports by composition. Over the unramified ring the
arguments of each such Taylor matrix differ by a multiple of
$p$. The extension to the open product is given separately in
Theorem~\ref{th:open12}.

\subsection{The commutant in a supersingular fibre}
We use the supersingular endomorphism theorem and local maximal
orders as in \cite[Chapters 42 and 13]{Voight}.
For a supersingular curve $E_0$ over $\overline{\mathbb F}_p$,
$\operatorname{End}(E_0)$ is a maximal order of rank four in
the quaternion algebra ramified at $p$ and infinity.
Its reduction by the local radical at $p$ is $\mathbb F_{p^2}$
with conjugation acting as the $p$-power map. Indeed the local
order is the sum of the unramified quadratic integer ring and its
multiple by a uniformizer squaring to $p$, which conjugates that
ring by Frobenius. Differentiating endomorphisms at the origin
realizes an embedding of this residue field. The unital ring
map kills $p$ and the radical modulo $p$, whose square is zero,
and is injective on the remaining field. The reduced norm is the
degree since quaternion conjugation on endomorphisms is the dual
isogeny. Thus if the derivative is $\lambda$, the trace and norm
reduce to $\lambda+\lambda^p$ and $\lambda^{p+1}$, respectively.

The endomorphism $[p]$ is purely inseparable of degree $p^2$.
It factors as the second relative Frobenius followed by an
isomorphism $E_0^{(p^2)}\to E_0$. Indeed its image on the function
field contains all $p^2$-th powers, which have index $p^2$.
The isomorphism takes every prime-to-$p$ cyclic subgroup after
the second Frobenius back to itself since $[p]$ preserves the
subgroup. Thus the marked point and every further prime-to-$p$
cyclic marking are fixed on the coarse curve by Frobenius squared.
This proves the assertion on $\bar x$, also for $t_N$ if $N>1$.
Twice applying the preceding correspondence identity and returning
to $P$ gives
\[
 M(P)H(x_1(P))=H(x_2(P))M(P)
\]
for each residual self-correspondence. The return lift need not
be the second conjugate in characteristic zero.

Choose an integral basis of the endomorphism ring starting with
$1$, possible since the scalar subring is saturated.
Some further basis element $\omega$ has derivative outside
$\mathbb F_p$. Take $\beta=1+Nk\omega$ such that its derivative
$\lambda$ is outside $\mathbb F_p$ and has nonzero field trace.
Only zero and at most one more residue of $k$ are forbidden.
Its norm $m>1$ can be taken prime to $Np$. Its kernel is cyclic
since a noncyclic kernel would contain all points of some prime
order, forcing divisibility contrary to primitivity. It preserves
the marking.

The derivative of the second projection relative to the first
in the common parameter at this marked fixed point is
$\lambda^2/m$. Indeed an infinitesimal deformation is identified
with its Kodaira--Spencer map from invariant forms to
$H^1(\mathcal O)$, evaluated on the tangent vector. Pullback by
the isogeny on the two lines is $\lambda$ and $m/\lambda$ by
the trace pairing. Naturality gives
$(m/\lambda)\,dx_2=\lambda\,dx_1$ in the common coordinate.
Indeed, for a tangent vector $v$ in the marked correspondence,
evaluate the two Kodaira--Spencer maps on $dx_i(v)$ and apply
functoriality to the invariant differential of the target.
Pullback after applying Kodaira--Spencer multiplies by
$m/\lambda$, whereas applying it after pullback multiplies by
$\lambda$. The fixed marked identification makes the two base
units of Kodaira--Spencer equal and nonzero. A simultaneous
change of sign of the identification cancels.
The tangent identification follows from
$H^1(T_E)=H^1(\mathcal O_E)\otimes\operatorname{Lie}E$ by
contraction with invariant forms, or by pulling back the extension
of differentials over the dual numbers. Prime-to-$p$ markings
lift uniquely. Thus $K$ in $M$ reduces to $\lambda^{p-1}$,
neither $1$ nor $-1$.

The equation $x_2=x_1$ has a simple root in the marked disc and
lifts uniquely by Hensel's lemma. Denote the common value by $a$.
The fixed lift is algebraic since the two projections are distinct
rational functions on a curve over $\Q$. The two marked lifts
coincide by \'etaleness in the same residue disc. It is a CM
point since a nontrivial cyclic self-isogeny cannot be scalar.
For $c=h/(K-1)$ at this lift, $c$ is integral and $V(c)MV(c)^{-1}$
is diagonal with distinct entries. Therefore $V(c)H(a)V(c)^{-1}$
is diagonal. The CM field is inert at $p$ because the characteristic
polynomial reduces to the irreducible quadratic with roots
$\lambda,\lambda^p$, up to simultaneous negation.
Indeed one may lift a fine auxiliary prime-to-$p$ marking to
obtain a smooth elliptic scheme after unramified extension.
The lifted isogeny then specializes to $\pm\beta$ since the
regular marked reduction has only the two scalar automorphisms.
The characteristic polynomial is preserved on the Tate module
at any auxiliary prime different from $p$, by unique lifting of
prime-to-$p$ torsion. This also proves injectivity of specialization
of endomorphisms, since a nonzero endomorphism cannot kill
arbitrarily large torsion groups.

Choose a second primitive endomorphism outside the rational span
of reductions of endomorphisms of the lift. This is possible by
rank four versus rank two. Take $1+Np k'\omega'$ with $\omega'$ outside that span in the same
basis starting with $1$, and $k'$ sufficiently large and nonzero.
Its first coordinate is one, so the kernel is again cyclic. Its degree
is again prime to $Np$. Lift the kernel at the same source $a$ and
call the target coordinate $a'$. Necessarily $a'\ne a$. Otherwise
the two marked curves would again coincide by \'etaleness. The
resulting endomorphism would reduce to the selected one up to
sign, since the regular marked reduction has only the automorphisms
$\pm1$. Write $M'$ for this second matrix. The diagonal matrix
just obtained commutes with
\[
                   V(c)T(a,a')M'V(c)^{-1}.
\]
Its commuting partner has a nonzero $(0,1)$ entry. Indeed set
$t=a-a'$. The first row of $T(a,a')$ is
$(1,0,0)+t(-Ca'/(2R(a')),2,0)/a'$ up to terms of valuation
strictly greater than $v_p(t)$ by the Taylor bound since
$v_p(t)\ge1$. Right multiplication by the two integral lower
triangular matrices leaves the middle coefficient $2t/a'$
unchanged to that precision, and the first row of $V(c)$ is
$(1,0,0)$. Hence the first two diagonal entries coincide.
In detail, for $j\ge2$ the Taylor error satisfies
$jv_p(t)-v_p(j!)>v_p(t)$. Thus if the diagonal entries are
$d_0,d_1,d_2$, the commutator in position $(0,1)$ forces
$d_0=d_1$ in characteristic zero. The similitude gives
$d_0d_2=d_1^2=p^4$, and $d_0d_1d_2=p^6$ then forces
$d_1=p^2$ and $d_0=d_2=p^2$. Transport gives $H(x)=p^2I$ throughout the disc.
Finally $\delta(x,y)\delta(y,x)$ squares to one and reduces to
$\epsilon_2$. For $N>1$, $R$ is the square of
$(t_N-c_N)/(t_N+c_N)$ over $\mathbb F_{p^2}$. For a rational
residue every nonzero member of $\mathbb F_p$ is a square in
$\mathbb F_{p^2}$. This proves \eqref{eq:ssprod}.

\subsection{Precision on all lifts}
By Lemma~\ref{lem:column},
$F(y,x)=G\operatorname{diag}(1,p,p^2)$ where $G$ is integral.
Its determinant is a unit by the determinant identity for $U$,
since the changes of frame have unit determinant up to units
on this open. Hence \eqref{eq:ssprod} gives
\[
 F(x,y)=\epsilon_2\operatorname{diag}(p^2,p,1)G^{-1}.
\]
This proves the row estimates directly, without CM conditions on
the lifts. In Lemma~\ref{lem:column} denote the
error column for arguments $a_1,a_2$ by $\mathbf U_{a_1,a_2}$.
Two applications give the error after division by $p^3n^3g_nx^n$
as
\[
 F(x,y)\mathbf U_{y,x}(n)
    +p^3\Phi(n)(y^p/x)^n\mathbf U_{x,y}(pn).
\]
Dividing coordinate $i$ by $p^{2-i}$ preserves integrality and
constant reduction. This proves Theorem~\ref{th:fullreturn}.
The three bounds persist under integral lower triangular
changes of moment rows.

\begin{corollary}[All unramified degrees]\label{cor:even}
For $x$ as in Theorem~\ref{th:fullreturn} and every $r\ge1$,
\[
 (Z_{p^{2r}n}(x)-\epsilon_2^r p^{2r}Z_n(x))_i
     \in p^{2r+3-i}n^3g_n\mathcal O .
\]
The quotient by this factor times $x^n$ is constant modulo $p$.
When $f=[\Q_p(x):\Q_p]$ is even take $2r=f$. For odd $f$ the
residue is rational and one can take $2r=2f$.
\end{corollary}
\begin{proof}
Telescope \eqref{eq:ssrow}. The term with starting argument
$p^{2k}n$ gains $4k$ powers over the claimed bound by
Lemma~\ref{lem:block}. Only $k=0$ survives after reduction.
For regular inert CM points the reduction is supersingular.
Otherwise the action on the rational \'etale $p$-adic Tate module
of the reduction would embed the quadratic unramified completion
of the CM field into $\Q_p$, since this module has dimension one.
Here we use potential good reduction at integral $j$ and extension
of endomorphisms over good reduction.
\end{proof}

\section{The rational obstruction and its prime divisors}\label{sec:zeros}
For a rational regular inert row Theorem~\ref{main:exchange} at $n=1$
gives the equivalence
\[
 S_p/p^2\equiv u\Delta/2\pmod p,\qquad
 p^3\mid S_p \ \Longleftrightarrow\ p\mid\Delta.
\]
Here divisibility is in $\Z_p$. Exact vanishing of $(F_w)_{00}$ is
equivalent to $\Delta=0$ in characteristic zero. At a split prime
$S_p$ is a unit by the last assertion before the proof of
Theorem~\ref{main:exchange} and Lemma~\ref{lem:column}. In the
unramified nonrational setting the first expression uses $\sigma\Delta$
and the unit $\delta_w J_{02}/(2p^2)$. The valuation criterion persists
because $\sigma$ preserves valuation. Here the second target moves with Frobenius. Theorem~\ref{th:fullreturn}
instead uses the original point as the second target.

\begin{table}[ht]
\caption{All isolated regular zeros in the other 43 rows. Each prime
listed acts on the row to its left.}\label{tab:finite}
\centering
\begin{tabular}{rlrlrl}
\toprule Row&Primes&Row&Primes&Row&Primes\\\midrule
1&47&11&8713&25&83\\
2&13&17&31531&26&11\\
5&73, 1163&21&71&27&7, 59\\
7&101, 63801427103&23&23&29&727\\
&&&&41&7\\\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Corollary~\ref{main:class}]
The modular-polynomial test of Section~\ref{sec:catalogue} supplies
the square classes and weights. For each $d=1/\alpha$ take
\[
 U=A^2d^2(M-C)-b^2 C(d-1),\qquad V=b^2d^2(M-C).
\]
Reduce $U/V$ by the greatest common divisor. The numerator is zero
only in row 31. The complete integer test, including the nonzero
factorizations, is recorded in \texttt{obstruction.csv}. To reproduce
Table~\ref{tab:finite}, take each positive prime factor $q$ of the
absolute reduced numerator by trial division. Retain it precisely when
\[
 q\ge5,\qquad q\nmid bM(M-C),\qquad D^{(q-1)/2}\equiv-1\pmod q .
\]
For a square class representative use the signed squarefree part of
$sM(M-C)$, or any representative of its square class. For every row
all prime factors above three of $bD$ divide $M(M-C)$, as is checked
by the same divisions. Thus no regular prime is lost. For example the
numerator at row 7 is $43\cdot101\cdot63801427103$. The factor $43$
is split. The large prime is certified by division through its square
root and Euler's criterion, without a sum of that length.

For each prime $p\ge5$ dividing $M-C$ set $t_0=1$ and compute
\[
 t_j=t_{j-1}\frac{C H(j-1)}{Mj^3}\pmod{p^4},\quad 1\le j<p.
\]
All denominators are units because $p\nmid C$. Summing gives the
following complete sublist divisible by $p^3$ among the 59 pairs.
The fourth column of \texttt{boundary.csv} records every sum.
\[
\begin{array}{c|rrrrrr}
(i,p)&(4,23)&(8,7)&(17,5)&(23,13)&(31,5)&(38,5)\\\hline
 S_p\bmod p^4 &146004&1372&125&13182&0&0
\end{array}
\]
For CG31, $D=-48$ and $\Delta=(2/15)^2-24/1350=0$.
Quadratic reciprocity gives the inert class $2\bmod3$ away from
$2,3$. The prime $5$ is the only branch prime here. The even and
odd height assertions now follow from Corollary~\ref{cor:scales}
with $n=1$ and $n=p$, respectively, since $g_1=12$ at level three.
This proves Corollary~\ref{main:class}.
\end{proof}

For example $\Delta=752/11907$ in row 1. The isolated prime $47$
annihilates the third digit, although the rational obstruction is
nonzero. This explains why dividing an individual congruence by
a coefficient divisible by $47$ requires an additional digit.
Li and Sun \cite[\S11.8]{LS} explicitly show that the resulting
normalized identity fails. Their fourth-digit residue is
$28\cdot47^3$ modulo $47^4$, as also found in our direct sum.

\section{A finite invariant and a second proof at 1458}\label{sec:finite}
\begin{proof}[Proof of Proposition~\ref{main:finite}]
Use the notation of the proposition and set $\sigma=s_0(1-s_0)$.
The coefficients are integral since $(t)_k/k!=(-1)^k\binom{-t}k$
is integral by continuity for $t\in\Z_p$. We follow
\cite[(3.5)]{LS} and \cite[Proposition 3.1]{FP}. Writing
$E=(1-z^{-1})(2YB-K^2)+YK+\sigma Y^2$, the coefficient ratio gives
\[
 (z-1)\theta^3Y+z\big(3B/2+(\sigma+1/2)K+\sigma Y/2\big)
 =p^3h_p z^p .
\]
Apply $\theta+1$ to $E$ and use
$\theta(2YB-K^2)=2Y\theta^3Y$. The result is $2p^3h_pz^{p-1}Y$.
Dividing the coefficient of degree $j$ by $j+1$ over $\Q_p$
and then evaluating at the unit $z$ gives
\[
 Y\left(2B+\frac{z}{z-1}(K+\sigma Y)\right)
  =K^2+\frac{2p^3h_p z^p}{z-1}
         \sum_{k<p}\frac{h_k z^k}{p+k}.
\]
The reductions of $Y$ and $K$ vanish at the given nonsingular
point. As a polynomial modulo $p$, $Y$ has degree less than $p$
and constant coefficient one. At our point $\bar z$ its zero has
multiplicity $m\ge2$, since $\bar z\ne0$. For $m\ge3$ the first
differential equation would have a nonzero term of order $m-3$
on the left, with leading coefficient multiplied by
$(\bar z-1)\bar z^3m(m-1)(m-2)$. The right side reduces to zero.
Thus $m=2$, and $B$ is a unit. The parenthesis on the left of
the last identity reduces to $2B$. On the right $K^2$ is divisible
by $p^2$ and among the denominators $p+k$ only $p$ is a nonunit.
This gives $Y\in p^2\Z_p$ and proves the equivalence, including
the case of exact zero.
\end{proof}

Dividing the identity by $p^2$ and reducing leaves
\begin{equation}\label{eq:defect}
 2B\,Y/p^2\equiv (K/p)^2-\frac{2h_p z^p}{1-z}\pmod p.
\end{equation}
Consequently $Y/p^2$ modulo $p$ is determined by $K$ modulo $p^2$,
$B$ modulo $p$ and the boundary. If $s_0=1/d$ with $d=2,3,4,6$,
then $2h_p\equiv \sigma\pmod p$ by the multinomial formula
$g_p\equiv g_1\bmod p$ and Fermat's theorem.
For arbitrary $s_0$ the same replacement need not hold.

\begin{corollary}[A useful all-precision test]\label{cor:gain}
Suppose $z$ is as above, $Y\equiv K\equiv0\bmod p$
and $h_p$ is a unit. Define
\[
 D_p=\frac{2h_p z^p}{1-z}\left(1+\sum_{k=1}^{p-1}
                         \frac{p h_k z^k}{p+k}\right).
\]
If its residue is a nonsquare, then $v_p(Y)=2$.
Otherwise let $d_0$ be either square root in $\Z_p^\times$. Then
\[
 v_p(Y)=2+\max\{v_p(K/p-d_0),v_p(K/p+d_0)\}.
\]
\end{corollary}
\begin{proof}
The parenthesis is a principal unit. The exact identity gives
$v_p(Y)=2+v_p((K/p)^2-D_p)$. In the square case Hensel lifting
is possible since $p$ is odd, and the difference of the two
linear factors is a unit. This proves the assertion.
\end{proof}

\subsection{An independent application}
Use $s_0=1/3$, $z=2/27$ and $p>5$ with $p\equiv2\bmod3$.
We use the two lower-precision congruences proved in
\cite[Lemma 9.1]{LS}, obtained there from CM at discriminant $-48$.
In our notation these give $Y\equiv0$ and
$15K+2Y\equiv2(-1)^{(p-1)/2}p$ modulo $p^2$. These are exactly the
inputs required here. In particular $K\equiv0\bmod p$, and
$1-z=25/27$ is a unit. The difference on the right in
\eqref{eq:defect} is
\[
 \frac4{225}-\frac{(2/9)(2/27)}{1-2/27}=0.
\]
The residues $1,89,110,50,0$ at $p=5$ sum to $0\bmod125$.
This recovers \cite[Corollary 9.2]{LS} by their cancellation.
Its independence is from the transfer proof, not from the cited
CM input. The stronger assertions about arbitrary cutoffs above
are not inferred from these two scalar congruences.

\section{Two evaluations from one translated cubic}\label{sec:paired}

The evaluations below are known. Theorem~F of \cite{TF} uses a comparison
with crystalline Frobenius and treats the two bases together for $p\ne11$.
Li and Sun \cite[Corollaries 8.3, 8.4 and 8.6]{LS} give proofs without that
comparison. In particular their quartic formula includes $11$.
We retain the common cubic of \cite[\S9.2]{TF} and compute its two
coefficients by polynomial translation. This replaces the crystalline
input of \cite[\S9.1]{TF} for these two evaluations. Our only arithmetic
lifting input is a weighted congruence modulo $p^2$ from
\cite[Theorem 1]{CLDNS}. We include the intermediate computations to
distinguish this application from the comparison for an entire matrix.

Throughout this section let $p>3$ be prime, $p\equiv3\pmod4$, and set
\[
 h=(p-1)/2,\quad l=(p-3)/4,\quad K=\binom{2l}{l},
 \qquad \chi=\left(\frac{33}{p}\right).
\]
For $d=4,6$ put
\[
 g_{4,k}=\frac{(4k)!}{(k!)^4},\qquad
 g_{6,k}=\frac{(6k)!}{(3k)!(k!)^3},\qquad
 (b_4,b_6)=(648,66^3).
\]
Use a row only when $p\nmid b_d$. Define
\[
 S_d=\sum_{k=0}^{p-1}g_{d,k}b_d^{-k},\qquad
 T_d=\sum_{k=0}^{p-2}\frac{g_{d,k}b_d^{-k}}{k+1}.
\]
The cutoff in $T_d$ is part of its definition.

\begin{proposition}[The two bases]\label{prop:paired}
For every prime in the stated range,
\[
 S_4\equiv-\frac{5p^2}{36K^2}\pmod{p^3},\qquad
 T_4\equiv-6K^2\pmod p.
\]
If in addition $p\ne11$, then
\[
 \chi S_6\equiv\frac{65p^2}{1452K^2}\pmod{p^3},\qquad
 \chi T_6\equiv-\frac{726}{5}K^2\pmod p.
\]
\end{proposition}

\subsection{A coefficient computation in characteristic \texorpdfstring{$p$}{p}}

For a monic cubic $f$ over a field of characteristic $p$ write
\[
 A(f)=[X^{p-1}]f(X)^h,\qquad B(f)=[X^{p-2}]f(X)^h .
\]
Translation to $f(X+c)$ sends the pair to $(A,B-cA)$.
Indeed, degrees $p,\ldots,3h$ are below $2p-2$, so the corresponding
coefficients in positions $p-2,p-1$ vanish by expanding
$(X+c)^{p+j}=(X^p+c^p)(X+c)^j$. The degree $p-1$ contributes
$(p-1)cA=-cA$ in position $p-2$.

\begin{lemma}[Two adjacent coefficients]\label{lem:pcubic}
Put $f_0=X^3-11X-14$. For $\lambda\ne0$ let
$f_\lambda(X)=\lambda^3 f_0(X/\lambda)$. Then
\[
 A(f_\lambda)=0,\qquad
 B(f_\lambda)=2(-1)^{l+1}\lambda^{h+1}\binom{h}{l}.
\]
\end{lemma}
\begin{proof}
Scaling multiplies the coefficients by $\lambda^h,\lambda^{h+1}$
respectively. Since $f_0(X-2)=X(X^2-6X+1)$, first compute
the coefficients in degrees $h$ and $h-1$ of $(1-6X+X^2)^h$.
Define $P_j(x)$ by
\[
 (1-2xY+Y^2)^{-1/2}=\sum_{j\ge0}P_j(x)Y^j .
\]
Through degree $h$ the exponent can be replaced by $h$ modulo $p$
because all factorial denominators in the binomial expansion are units.
The desired coefficients are therefore $P_h(3)$ and $P_{h-1}(3)$.
We use the identities
\begin{align*}
 P_h(x)&=2^{-h}[Z^h]\big((x+Z)^2-1\big)^h,\\
 (x^2-1)P'_h(x)&=h\big(xP_h(x)-P_{h-1}(x)\big).
\end{align*}
For the first identity, expand the generating series as
\[
 \sum_{j\ge0}4^{-j}\binom{2j}{j}
 (x^2-1)^jY^{2j}(1-xY)^{-2j-1}.
\]
Its coefficient of $Y^h$ has the additional factor
$\binom{h}{2j}x^{h-2j}$, as does the trinomial expansion on the right.
For the second, the generating series $G$ satisfies
$(x^2-1)G_x=(x-Y)YG_Y-YG$ by differentiation.

Write $H(Z)=(Z+2)(Z+4)$. The first identity at $x=3$ gives
$2^hP_h(3)=A(ZH(Z))$. Translation by $-2$ changes $ZH(Z)$ into
$X^3-4X$, whose $h$th power is odd. Thus $P_h(3)=0$ and the
coefficient one place lower is unchanged by translation. Differentiation
with respect to $x$ in the first identity gives
\[
 2^hP'_h(3)=(h+1)[Z^{h+1}]H(Z)^h
           =\frac{h+1}{8}B(X^3-4X).
\]
Here $Z^2H(8/Z)=8H(Z)$ gives the coefficient reversal.
The last coefficient is $(-4)^{l+1}\binom{h}{l}$ by expansion of
$X^h(X^2-4)^h$. Since $h+1=-h$ in the field, the second identity
gives $P_{h-1}(3)=2^{-h}(-4)^{l+1}\binom{h}{l}$, which is the
stated value. The original translation of $f_0$ preserves this
coefficient as $A(f_0)=0$.
\end{proof}

\subsection{The second moments}

Set $N_4=256$, $N_6=1728$, $a=1/d$, $\sigma=a(1-a)$,
$z_d=N_d/b_d$ and
\[
 F(z)=\sum_{k=0}^{p-1}c_k z^k,\qquad
 c_k=\frac{g_{d,k}}{N_d^k}
 =\frac{(1/2)_k(a)_k(1-a)_k}{(k!)^3},\qquad
 M_i=(\theta^i F)(z_d),\quad \theta=z\frac{d}{dz}.
\]
The rising factorial equality follows by taking successive ratios.
In particular $M_0=S_d$. In this subsection exclude $p=7$.
Set $z=4\tau(1-\tau)$ and $t=1-2\tau$. At $z=z_d$ take
$t=7/9$ for $d=4$ and $t^2=1323/1331$ for $d=6$. At the latter
point either sheet is allowed. We may work over an algebraic closure
of the residue field for the coefficient computation.

Complete the square in the two models of \cite[\S2]{CLDNS} and
translate the variable to obtain $f=X^3+PX+Q$, where
\[
\begin{array}{c|cc|cc}
d &P&Q& z_d &\lambda\text{ at }z_d\\ \hline
4 &\tau/4-1/3& 2/27-\tau/12&32/81&-1/6\\
6 &-1/48&t/864&8/1331&-11t/252
\end{array}
\]
Indeed the cubics before translation are
$X^3+X^2+\tau X/4$ and $X^3+X^2/4-\tau/432$.
At the indicated points $P=-11\lambda^2$ and $Q=-14\lambda^3$,
so that Lemma~\ref{lem:pcubic} applies.

We record the polynomial identity used in \cite[\S9.3]{TF},
\begin{equation}\label{eq:pclausen}
 F(4\tau(1-\tau))=A(f)^2\qquad\text{in }\mathbb F_p[\tau].
\end{equation}
Before translation, the two expansions of $A$ are
\[
 \sum_{2j\le h}\binom{h}{2j}\binom{2j}{j}(\tau/4)^j,\qquad
 4^{-h}\sum_{3j\le h}\binom{h}{3j}\binom{3j}{j}(-4\tau/27)^j .
\]
Here $4^{-h}=1$ modulo $p$. With $h=-1/2$ modulo $p$,
successive coefficients have ratio
$(j+a)(j+1-a)/(j+1)^2$ up to the first zero. The last index
$\lfloor 2h/d\rfloor$ is the first $j$ for which $j+a$ or $j+1-a$
vanishes, since $p\equiv\pm1\bmod d$.
For clarity, over the rationals the Gauss series $Y(\tau)$ with
these ratios and constant one solves
$\tau(1-\tau)Y''+(1-2\tau)Y'-\sigma Y=0$.
Changing variables gives $\theta^2Y=r(\theta Y/2+\sigma Y/4)$
with $r=z/(1-z)$. For $V=Y^2$,
\[
 \theta^2V=2(\theta Y)^2+\tfrac r2\theta V+\tfrac{r\sigma}2 V,
 \qquad
 \theta^3 V=r\big(\tfrac32\theta^2 V+(\sigma+\tfrac12)\theta V+
                       \tfrac{\sigma}2 V\big),
\]
where the second equality uses $\theta r=r+r^2$. Thus
$[\smash{z^k}]V=c_k$ by the coefficient recurrence.
After substitution, comparison through degree $p-1$ in $\tau$
uses only $p$-integral coefficients. The degree of either reduction
is at most $2\lfloor 2h/d\rfloor$ by the same first zero. This proves
\eqref{eq:pclausen}.

For the derivative take $\theta=\tau(1-\tau)t^{-1}d/d\tau$.
In a neighbourhood where the cubic is smooth, solve
\[
 4Pu-6Qv=-\theta P,\qquad 6Qu+4P^2v/3=-\theta Q.
\]
The determinant is $4(4P^3+27Q^2)/3$. With
$L=-4Pv/3+2uX-2vX^2$, expanding gives
$-\theta f=2(u+vX)f+2fL'-f'L$, where primes denote $X$ derivatives.
Multiplying by $f^{h-1}/2$ gives
$\theta(f^h)=(u+vX)f^h+(Lf^h)'$ in characteristic $p$.
The derivative contributes zero to position $p-1$. Hence
$\theta A=uA+vB$. Substitution at $z=z_d$ yields
\[
 (u,v)=(-5/28,1/(2t))\quad(d=4),\qquad
 (u,v)=(-1/12,1/t)\quad(d=6).
\]
Together with \eqref{eq:pclausen} and the lemma, this proves
$M_0=M_1=0$ and $M_2=2(vB)^2$ modulo $p$. Since
$\binom{h}{l}/K=h/(l+1)\equiv-2$, and since
$\lambda^{p+1}=1/36$ in the quartic row and
$\lambda^{p+1}=(1/528)^{(p+1)/2}=\chi/528$ in the sextic row,
we obtain
\begin{equation}\label{eq:psecond}
 M_2\equiv
 \begin{cases}
 18K^2/49 & d=4,\\
 242\chi K^2/3969 & d=6
 \end{cases}
 \pmod p.
\end{equation}
Both are units in their respective ranges.

\subsection{The weighted input and the lift}

\begin{proof}[Proof of Proposition~\ref{prop:paired}]
Continue first with $p\ne7$. We verify the hypotheses of
\cite[Theorem 1]{CLDNS}. The Ramanujan series in
\cite[p.~7, rows 18 and 10]{CG} have normalized slopes $7$ and
$63/5$ at $z_4,z_6$ respectively. Indeed, dividing the polynomials
$7k+1$ and $63k+5$ by their constants gives these slopes, and the
arguments in the normalized series are $256/648$ and $1728/66^3$.
Both arguments are rational and strictly between zero and one.
The slopes and arguments are $p$-adic units in the indicated ranges.
The square-root fields of $1-z_d$ are $\Q$ and $\Q(\sqrt{33})$,
unramified at the relevant primes.

For the complex multiplication check we recall the degree-two map
of \cite[\S9.2]{TF}. On $y^2=x^3-x$ put $s=x-1$ and
\[
 U=s+3+2/s,\qquad V=(1-2/s^2)y .
\]
Since $y^2=s(s^2+3s+2)$, one obtains
$V^2=U(U^2-6U+1)=f_0(U-2)$. The map has degree two since $s$
satisfies a quadratic equation and its two roots $s,2/s$ give
the same image when $y$ is transformed to $-2y/s^2$. The point at
infinity maps to infinity, so this is an isogeny. The curve $y^2=x^3-x$
has multiplication by $i$ via $(x,y)\mapsto(-x,iy)$, and conjugating
by the isogeny in the rational endomorphism algebra supplies CM on
the target. Scaling by $\lambda$ and $\lambda^{3/2}$ over the algebraic
closure gives the two curves above. They have good reduction since
$4(-11)^3+27(-14)^2=-32$ and the scalings are units. Their Hasse
coefficients vanish by Lemma~\ref{lem:pcubic}, giving supersingular
reduction. The supersingular sign in \cite[Theorem 1]{CLDNS} now gives
\begin{equation}\label{eq:pweighted}
 M_0+7M_1\equiv-p\quad(d=4),\qquad
 5M_0+63M_1\equiv-5\chi p\quad(d=6)\pmod{p^2}.
\end{equation}
The second congruence is also \cite[(8.14)]{LS}.
No lifting of an endomorphism of the truncated series is assumed.

For the last digit we use the finite differential calculation of
\cite[Proposition 3.1]{FP}. Here are the details with its endpoint.
Before specialization define
\[
 E=(1-z^{-1})\big(2F\theta^2F-(\theta F)^2\big)
       +F\theta F+\sigma F^2.
\]
The apparent pole at zero is removable. The coefficient recurrence
$k^3c_k=(k-1/2)(k^2-k+\sigma)c_{k-1}$ gives
\[
 (z-1)\theta^3 F+z\big(\tfrac32\theta^2F+
        (\sigma+\tfrac12)\theta F+\tfrac{\sigma}2 F\big)
      =p^3c_pz^p.
\]
As $\theta(2F\theta^2F-(\theta F)^2)=2F\theta^3F$, multiplying
this equation by $2F/z$ yields
$(\theta+1)E=2p^3c_p z^{p-1}F$. Thus
\[
 E=2p^3c_p\sum_{k=0}^{p-1}\frac{c_k z^{p-1+k}}{p+k}
   \equiv 2p^2 c_p z^{p-1}\pmod{p^3}.
\]
The factorial multinomials at index $p$ reduce to those at index
one by the characteristic-$p$ power identity, and $N_d^p\equiv N_d$.
Hence $c_p\equiv c_1=\sigma/2$ and $E(z_d)\equiv\sigma p^2$
modulo $p^3$.

Since $M_0,M_1$ are multiples of $p$, reduction modulo $p^2$ gives
$2(1-z_d^{-1})M_0M_2\equiv0$. The factors $M_2$ and $1-z_d^{-1}$
are units, so $p^2\mid M_0$. Reduction modulo $p^3$ and
\eqref{eq:pweighted} now yield
\[
 \begin{aligned}M_0M_2&\equiv
 \frac12\left(M_1^2-\frac{\sigma z_d}{1-z_d}p^2\right)
 \\ &\equiv p^2\begin{cases}
 (1/49-6/49)/2=-5/98 & d=4,\\
 (25/3969-10/11907)/2=65/23814 & d=6
 \end{cases}
 \pmod{p^3}.\end{aligned}
\]
Only $M_2$ modulo $p$ is needed to divide. Substitution of
\eqref{eq:psecond} proves the two formulas for $S_d$.

For the reciprocal sums, divide the recurrence at $k+1$ by $k+1$
and use
\[
 \frac{(k+1/2)(k^2+k+\sigma)}{k+1}
 =k^2+\tfrac12 k+\sigma-\frac{\sigma}{2(k+1)}.
\]
Summing for $0\le k<p$ after multiplication by $z_d^{k+1}$ gives
\[
 M_2+p^2c_p z_d^p
 =z_d\left(M_2+\tfrac12 M_1+\sigma M_0
          -\tfrac{\sigma}2\big(T_d+c_{p-1}z_d^{p-1}/p\big)\right).
\]
The omitted summand has valuation two because
$v_p(c_{p-1})=3$ by the factorial formulas and $p> d$.
Consequently $T_d\equiv2(z_d-1)M_2/(\sigma z_d)$ modulo $p$.
In the two rows the multipliers are $-49/3$ and $-11907/5$.
This proves both reciprocal evaluations by \eqref{eq:psecond}.

At $p=7$ the regular calculation is unavailable. The successive
summands for $S_4$ and $S_6$ reduced modulo $343$ are respectively
\[
 (1,216,35,238,98,294,0),\qquad (1,13,7,224,294,196,0).
\]
They sum to $196$ and $49$ modulo $343$. Dividing the first six
entries in each list by $1,\ldots,6$ gives $4$ in both cases modulo
$7$, as required with $K=2$ and $\chi=-1$.
At $p=11$ only the quartic row is defined, and all its regular
calculations apply. Directly its entries modulo $1331$ are
\[
 (1,493,1035,1023,341,1100,1089,1089,121,0,0),
\]
giving $968$ modulo $1331$ and $T_4\equiv4\bmod11$.
\end{proof}

\section{A finite Wronskian on the cubic cover}\label{sec:cover}

We now address the other period in \cite[Theorems D and F]{TF}.
Those statements concern Z.-H.~Sun's Conjecture~4.29,
displays 3--9, and part of his Conjecture~4.20(ii), respectively,
in \emph{Congruences involving binomial coefficients and
Ap\'ery-like numbers} (2020). Theorem~D there uses congruences for
two consecutive sextic blocks. We obtain every weighted cutoff
from one weighted value, including at a double root, and handle
the two exceptional types of fibres in the tables directly.
Here $p\ge5$ is
arbitrary and $h=(p-1)/2$. Write
\[
 g_k=\frac{(6k)!}{(3k)!(k!)^3},\qquad D(x)=\sum_{k<p}g_kx^k,\quad
 \partial=x\,d/dx,
\]
where indices in finite sums start at zero. Define $J$ modulo $p$ by
\[
 pJ(x)\equiv \sum_{k<p}\left(\frac{g_{p+k}}{g_p}-g_k\right)x^k
 \pmod{p^2}.
\]
The ratio is taken before reduction. Even at $5$ the ratio is
integral, by the shifted product below.

\begin{lemma}[A second block from the first]\label{lem:pairedwr}
The polynomial $J$ is well defined and over $\mathbb F_p$ satisfies
\begin{equation}\label{eq:wronskian}
 D\partial J-J\partial D+D^2=D(1-1728x)^h.
\end{equation}
At any double zero $\xi\ne0$ of $D$ one has
$J(\xi)=0$ and $(\partial J)(\xi)=-(1-1728\xi)^h$.
\end{lemma}
\begin{proof}
For an indeterminate $u$ put
\[
 a_k(u)=1728^k\prod_{j=0}^{k-1}
 \frac{(u+j+1/6)(u+j+1/2)(u+j+5/6)}{(u+j+1)^3}.
\]
For $k<p$ the Taylor coefficients at zero are integral at $p$.
As $a_k(p)=g_{p+k}/g_p$ and $a_k(0)=g_k$, the coefficient of
$J$ is $a_k'(0)$ modulo $p$. In particular
$\deg D\le\lfloor p/6\rfloor$ and $\deg J\le h$ modulo $p$.
Indeed among the three numerator factors the first zero indices
are $\lfloor p/6\rfloor,h,p-1-\lfloor p/6\rfloor$.
One derivative cannot remove two factors of $p$.

Work temporarily over the rationals. With $w=1728x$ let
$\mathcal D=\sum_{k\ge0}a_k(0)x^k$ and
$\mathcal J=\sum_{k\ge0}a_k'(0)x^k$.
The operator
$\partial^3-w(\partial+1/6)(\partial+1/2)(\partial+5/6)$
applied to $x^u\sum_{k\ge0}a_k(u)x^k$ gives $u^3x^u$ by the
recurrence. Consequently $\mathcal D$ and
$\mathcal D\log x+\mathcal J$ are solutions.
Put $r=w/(1-w)$ and $\sigma=5/36$, and take the unique power series
$Y$ with constant one satisfying
$\partial^2Y=r(\partial Y/2+\sigma Y/4)$.
Uniqueness and existence follow by division by $k^2$ for $k>0$.
The square calculation preceding \eqref{eq:psecond} and polarization
show that $Y^2=\mathcal D$ and that $YV$ is another solution if
$V$ solves this second order equation. Set $V=YH$, with
$\partial H=(1-w)^{-1/2}/Y^2$ and $H-\log x$ of constant zero.
This defines $H$ by termwise integration. Differentiating gives
$\partial^2 H=(r/2-2\partial Y/Y)\partial H$, as required for $V$.
The difference $YV-\mathcal D\log x-\mathcal J$ solves the
third order equation and has constant zero, so the recurrence
forces it to vanish. Thus
\[
 \mathcal D^2+\mathcal D\partial\mathcal J-\mathcal J\partial\mathcal D
  = \mathcal D^2\partial H=\mathcal D(1-w)^{-1/2}.
\]
Reduce coefficients through degree $p-1$. The exponent $-1/2$
may be replaced by $h$, and the two degree bounds make the reduced
identity polynomial. At a double zero the linear term in
\eqref{eq:wronskian} forces $J(\xi)=0$. Dividing by $D$ there,
$J\partial D/D$ has value $2(\partial J)(\xi)$, giving the sign.
\end{proof}

\subsection{Two polynomials for an arbitrary number of blocks}
Let
\[
 W_n=\sum_{j=0}^{\lfloor n/3\rfloor}(-3)^{n-3j}
       \binom n{3j}\binom{3j}j\binom{2j}j,\quad
 q_n=\binom{2n}n W_n,\quad P_m(z)=\sum_{n<m}q_nz^n,\quad P=P_p.
\]
Write $\Theta=z\,d/dz$, $y=1+12z$, $x=z^3/y^3$, $v=z^p$,
$Y=1+12v$ and $\Delta=Y-y^p$. Here $Y$ and $\Delta$ are local
notation on the cubic cover. We retain the first polynomial of
\cite[Lemma~7.1]{TF}, reprove that identity including $p=5$,
and determine a second polynomial giving every cutoff.

\begin{lemma}[Transfer on the cubic cover]\label{lem:aperyblock}
For $p\ge5$ put, modulo $p^2$,
\[
 R=y^h\big((1+\Delta/2)D(x)+2p vJ(x)\big),\qquad
 T=y^h\big(\Delta D(x)+\tfrac p3 YJ(x)\big).
\]
Both are polynomials of degree below $p$, with $R=P$ and
$T\equiv0\bmod p$. For all $m\ge1$ one has
\[
 P_{pm}(z)\equiv P(z)P_m(v)+T(z)(\Theta P_m)(v)\pmod{p^2}.
\]
In particular $q_{pi+j}\equiv q_i(q_j+i[z^j]T)\bmod p^2$
for all $i\ge0$ and $0\le j<p$.
\end{lemma}
\begin{proof}
Let $\Phi=\sum_{n\ge0}q_nz^n$. The binomial series, summed first
at fixed $j$ in $W_n$, gives
$\Phi=y^{-1/2}\mathcal D(x)$. Indeed the summand in degree $3j+r$
is $g_j(-12)^r(3j+1/2)_r/r!$ after the factor $z^{3j+r}$
is removed. Define
\begin{align*}
 \mathcal L&=\Theta^3+6z(2\Theta+1)(3\Theta^2+3\Theta+1)
          +108z^2(\Theta+1)(2\Theta+1)(2\Theta+3),\\
 \mathcal M&=\partial^3-1728x(\partial+1/6)(\partial+1/2)(\partial+5/6).
\end{align*}
The chain rule gives
$\mathcal L(y^{-1/2}U(x))=27y^{-1/2}(\mathcal M U)(x)$.
To verify it, replace $\Theta$ on $U$ by $(3\partial-6z)/y$
and on scalar coefficients by $z\,d/dz$ at each multiplication.
The coefficients of $\partial^3,\partial^2,\partial,1$ after
conjugation are $27(1-1728x)$ and $-27\cdot1728x$ times
$3/2,23/36,5/72$, respectively. Thus $\mathcal L\Phi=0$.

One has $g_{pi}\equiv g_i\bmod p^2$ even at $p=5$. Indeed
after removing the multiples of $p$ in $(pm)!$, each block
of units contributes $(p-1)!$ modulo $p^2$ since the sum of
the nonzero reciprocals is zero modulo $p$. These factors
cancel by balance.
The Taylor expansion of $a_j(pi)$ in Lemma~\ref{lem:pairedwr}
therefore gives, in formal power series,
\[
 \mathcal D(x)\equiv D(x)\mathcal D(x^p)
          +pJ(x)(\partial\mathcal D)(x^p)\pmod{p^2}.
\]
With $x_*=v^3/Y^3$ one has $x^p\equiv x_*(1+3\Delta/Y)$
and $(Y/y)^{1/2}\equiv y^h(1+\Delta/(2Y))$ modulo $p^2$.
Using
\[
 Y^{-1/2}(\partial\mathcal D)(x_*)
  =\tfrac Y3(\Theta\Phi)(v)+2v\Phi(v)
\]
and collecting terms gives
\begin{equation}\label{eq:aperyinfinite}
 \Phi(z)\equiv R(z)\Phi(v)+T(z)(\Theta\Phi)(v)\pmod{p^2}.
\end{equation}

For $j>h$ both $g_j$ and $p[x^j]J$ vanish modulo $p^2$ for $j<p$.
For $h/3<j\le h$ one has $p[x^j]J\equiv6g_j\bmod p^2$.
In fact the ratio $a_j(p)/g_j$ is the product of $1+6p/k$
over the odd $k\le6j$, divided by $\prod_{k=1}^j(1+p/k)^3$.
For this range the only odd multiple of $p$ is $p$ and
$v_p(g_j)=1$. Consequently its contribution to $R$ is
$g_jz^{3j}y^{p+h-3j}$ modulo $p^2$, and
\[
 T-2R=y^h(pJ/3-2D)
\]
has degree at most $h$. The lower indices in $R$ have
$h-3j\ge0$, so $R,T$ have degree at most $p+h$.

We identify their first $p$ coefficients and rule out the upper
tail. Write $r_j(u)$ for the coefficient of $z^j$ in
\[
        y^{-1/2-u}\sum_{k\ge0} a_k(u/3)x^k .
\]
All Taylor coefficients in $u$ are integral at $p$ for $j<p$.
Set $r_{-1}=0$, $r_0=1$ and
\[
 B(n)=6(2n-1)(3n^2-3n+1),\quad
 C_2(n)=108(n-1)(2n-3)(2n-1).
\]
Applying $\mathcal L$ after multiplying by $z^u$ gives the
recurrence for $j>0$, $n=j+u$,
\begin{equation}\label{eq:aperyshift}
 n^3 r_j(u)+B(n)r_{j-1}(u)+C_2(n)r_{j-2}(u)
 =u^3[z^j]y^{-1/2-u}.
\end{equation}
Indeed $z^uy^{-u}=x^{u/3}$ and the initial term of the
shifted $\mathcal M$ equation is $(u/3)^3 x^{u/3}$.
In particular $r_j(0)=q_j$. By \eqref{eq:aperyinfinite}
$[z^j]R=q_j$ for $j<p$, and $[z^j]T=p r'_j(0)$ modulo $p^2$
in that range. For the last equality reduce modulo $z^p$,
using $\Delta\equiv-p\log y\bmod(p^2,z^p)$ and
$y^h\equiv y^{-1/2}\bmod(p,z^p)$.

We need $q_p\equiv q_1=-6\bmod p^2$. As in
\cite[Lemma~7.1]{TF}, $W_p$ is the coefficient of $(XYZ)^p$ in
$(X^3+Y^3+Z^3-3XYZ)^p$. Factor the cubic as the product of
$X+\omega^i Y+\omega^{-i} Z$ for $0\le i<3$ and a primitive
cube root $\omega$. Two mixed terms from the three $p$th powers
give a factor $p^2$, and just one mixed term cannot give the
desired monomial. The pure terms permute the three linear forms
under $\omega\mapsto\omega^p$, giving $-3$. Finally
$\binom{2p}p=2\prod_{j=1}^{p-1}(1+p/j)\equiv2\bmod p^2$.

In the recurrence at $n=p+1$, the extra term
$C_2(p+1)q_{p-1}$ vanishes modulo $p^2$ since $p\mid q_{p-1}$.
For $1\le j<p$, $(p+j)^3$ is a unit and the right side of
\eqref{eq:aperyshift} at $u=p$ vanishes modulo $p^2$. Induction
therefore gives
\[
 q_{p+j}\equiv q_1r_j(p)\equiv
 q_1([z^j]R+[z^j]T)\pmod{p^2}\qquad(0\le j<p).
\]
Comparing degree $p+j$ in \eqref{eq:aperyinfinite} forces
$[z^{p+j}]R=0$. The bound on $T-2R$ gives the same for $T$.
The asserted identities now follow by truncation.
\end{proof}

\subsection{Weighted transfer with a moving short argument}

Let $z$ belong to the integers $\mathcal O$ of a finite unramified
extension with arithmetic Frobenius $\sigma$, and let
$z,y,1-1728x$ be units. Take $A,C\in\mathcal O$, $A\ne0$, and put
\[
 a=3A/y,\qquad c=C-6Az/y,\qquad
 Q_m(z;A,C)=((C+A\Theta)P_m)(z).
\]
Coefficients are held fixed during differentiation. Let $\nu=1$ if
$D(x)$ is a unit and $\nu=-1$ at a double zero of its reduction.
These alternatives are exhaustive. Indeed
\eqref{eq:pclausen} in the sextic case is a polynomial identity
for $p\ge5$, since its proof uses only that $p>3$ and
$p\equiv\pm1\bmod6$. The simple-root test for its Gauss factor
is the second-order equation at a nonsingular point, and the map
$4\tau(1-\tau)$ is unramified there. Take any
$\epsilon\in\mathcal O$ reducing to $\nu(1-1728x)^h$.

\begin{proposition}[One weighted input]\label{prop:cover1}
The following two conditions are equivalent:
\begin{align*}
 (c+a\partial)D(x)&\equiv p\epsilon(a/\sigma a)\sigma c\pmod{p^2},\\
 Q_{pm}(z;A,C)&\equiv p y^h\epsilon(a/\sigma a)
          \sigma\big(Q_m(z;A,C)\big)\pmod{p^2}
                  \quad\text{for all }m\ge1 .
\end{align*}
In the second condition $m=1$ suffices.
\end{proposition}
\begin{proof}
Write $L=(c+a\partial)D$. At a unit of $D$ use
\eqref{eq:wronskian} to obtain
\[
 (c+a\partial)J\equiv a(\epsilon-D)+\lambda L\pmod p,
 \qquad \lambda=J/D .
\]
At a double zero this also holds with $\lambda=0$ by
Lemma~\ref{lem:pairedwr}. Since $\Theta x=3x/y$,
$\Theta\Delta=12p(v-zy^{p-1})$ and $12hz/y=(p-1)6z/y$,
differentiating $R$ gives
\[
 y^{-h}Q_p\equiv(1+\Delta/2+2pv\lambda)L+
                     2pv a\epsilon\pmod{p^2}.
\]
Indeed the extra coefficient of $6pAD$ is
$z/y+v-zy^{p-1}-v/y$, zero modulo $p$ since $y^p\equiv Y$.
The factor of $L$ is a principal unit, and
$\sigma C=\sigma c+2(\sigma z)(\sigma a)$ with $\sigma z\equiv v$.
Thus the first condition is equivalent to the second at $m=1$.

Under either of these conditions $L\equiv0\bmod p$. Applying
the same differentiation to $T$ gives
\[
 y^{-h}\big((C+A\Theta)T+pA R\big)
       \equiv p\epsilon Ya/3
       \equiv p\epsilon(a/\sigma a)\sigma A\pmod{p^2}.
\]
Here the coefficient of $pAD$ is
$12(v-zy^{p-1})-Y/y+1$, again zero modulo $p$. Apply
$C+A\Theta$ to Lemma~\ref{lem:aperyblock}. The remaining
second derivative has factor $pT$, and both coefficients of
$P_m(v),(\Theta P_m)(v)$ are divisible by $p$, so we may replace
$v$ by $\sigma z$. This proves the equivalence.
\end{proof}

\begin{corollary}[Every regular level-one CM point on the cover]\label{cor:aperyunif}
In the above domain suppose $x=1/j(\tau)$ for an imaginary
quadratic $\tau$. Let $e=e(\tau)$ be the CM weight in
\eqref{eq:cmweight}. For any integral $A\ne0$ take
\[
 C=\frac{3A}{y}(e+2z),\qquad \epsilon=\varepsilon\delta_x
\]
with the signs and twist of Theorem~\ref{thm:regularcm}.
Then the second congruence of Proposition~\ref{prop:cover1}
holds at all cutoffs.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:eintegral} makes $C$ integral and $c=ae$.
At split primes $D$ is a unit and at inert primes $D$ vanishes
modulo $p$ by the two outer rows of Section~\ref{sec:exchange}
at length one. Hence $\nu=\varepsilon$ and
$\delta_x\equiv(1-1728x)^h\bmod p$.
Apply \eqref{eq:cmall} at $n=1$ with coefficients $c,a$.
\end{proof}

\begin{corollary}[Seven weighted sums]\label{cor:cover7}
For primes $p>3$ with $p\nmid b$ and every integer $m\ge1$,
the following table gives
\[
 Q_{pm}(1/b;A,C)\equiv p\left(\frac{s}{p}\right)
                       Q_m(1/b;A,C)\pmod{p^2}.
\]
At $m=1$ this gives the full table of \cite[Theorem~D]{TF}
without the two assumed sextic block congruences.
The last three columns specify the input to the proof.
\[
\begin{array}{r|rrr|rrr}
 b&A&C&s&T&V&\text{row of \cite{CG}}\\\hline
 8&7&3&-2&28&3&8\\
 54&7&2&-3&63&5&10\\
 -44&14&3&-11&154&15&2\\
 -108&38&7&-3&342&25&3\\
 243&133&26&-3&133&8&11\\
 -972&602&85&-3&5418&263&5\\
 -5292&4154&481&-3&261702&10177&6
\end{array}
\]
\end{corollary}
\begin{proof}
First exclude primes dividing $5(b+12)((b+12)^3-1728)TV$.
Here $x=(b+12)^{-3}$. Direct substitution gives $a/c=T/V$.
The indicated rows of \cite[p.~7]{CG} give the Ramanujan slope
$T/V$ at $w=1728x$ and the CM parameter with $j=1/x$.
The model $Y^2+XY=X^3-\tau/432$, $4\tau(1-\tau)=w$,
has discriminant $w/1728$ and invariant $1728/w$.
The parameter $w$ is rational, $|w|<1$, both $w$ and $T/V$
are units, and the square-root extension for $1-w$ is unramified.
By \eqref{eq:pclausen}, which uses only $p>5$ in its sextic
polynomial calculation, the ordinary case corresponds to a unit
of $D$. At a supersingular point the Hasse polynomial is zero and
has a simple zero in $\tau$. Indeed its Gauss equation has
unit leading coefficient there, and any multiplicity $m$ from two
through its degree below $p$ would give a nonzero term of order
$m-2$ from the second derivative. Since $1-w$ is a unit, this
gives exactly a double zero of $D$. Thus \cite[Theorem 1]{CLDNS}
gives the single input of Proposition~\ref{prop:cover1} with the
stated $\epsilon$. To check the sign, $1-w$ has square class
$\Delta_{\rm CM} S$ with $\Delta_{\rm CM}$ the discriminant of the
imaginary quadratic field of that row and
\[
 (S_1,\ldots,S_7)=(-5,-33,-2,-6,-255,-15,-330)
\]
in table order, writing $S$ for the corresponding entry. This follows by factoring $1-1728/(b+12)^3$,
with field discriminants $-8,-4,-11,-19,-7,-43,-67$ respectively.
All primes dividing those discriminants were excluded.
By Deuring's CM reduction criterion at a prime of good reduction, $\nu=(\Delta_{\rm CM}/p)$.
Consequently $\epsilon=(S/p)$, and $Sy/s$ is a rational square
by substitution. Since $a,z$ are rational,
Proposition~\ref{prop:cover1} gives every cutoff. This route via
\cite{CLDNS} does not need Theorem~\ref{thm:regularcm}.
Alternatively Corollary~\ref{cor:aperyunif} applies directly by
the weight certificates of Section~\ref{sec:catalogue}.

For the exceptional pairs the triples $(p,R_0,R_1)$ below give
the two coefficients modulo $p^2$ needed for all cutoffs, with
$z=1/b$ and
\[
 R_0=((C+A\Theta)P)(z),\qquad
 R_1=((C+A\Theta)T+pAP)(z).
\]
\[
\begin{array}{r|l}
8&(5,10,15),(7,28,0)\\
54&(5,15,15),(7,14,0),(11,99,44)\\
-44&(5,15,20),(7,28,0)\\
-108&(5,15,10),(19,133,0)\\
243&(5,20,10),(7,35,0),(17,136,51),(19,133,0)\\
-972&(5,0,15),(7,7,0),(43,1806,0),(263,46814,49181)\\
-5292&(5,20,5),(11,33,44),(31,496,0),(67,804,0),\\
     & (10177,4895137,42275258)
\end{array}
\]
These are finite calculations. To reproduce each entry solve
\eqref{eq:aperyshift} for $1\le j<p$ in
$(\Z/p^2\Z)[u]/(u^2)$, starting with $r_{-1}=0,r_0=1$.
Use $q_j=r_j(0)$ and $t_j=p r'_j(0)$. The two sums have
summands $(C+Aj)q_j b^{-j}$ and
$((C+Aj)t_j+pAq_j)b^{-j}$, respectively. All divisions are by
units. The loop is supplied in \texttt{apery11.py}. In every
case $(R_0,R_1)=p(s/p)(C,A)$ modulo $p^2$. Apply $C+A\Theta$
to Lemma~\ref{lem:aperyblock}. The term containing $pT$ vanishes
modulo $p^2$ and $v\equiv z\bmod p$ at the specified argument,
so the table gives the result even if $y$ vanishes modulo $p$.
\end{proof}

\begin{corollary}[Exact finite test for analytic weights]\label{cor:aperyweights}
Let $\mathcal O$ be the integers of a finite unramified extension
with arithmetic Frobenius $\sigma$. Take any $z,\kappa\in\mathcal
O^\times$ and $f\in\mathcal O\langle X\rangle$. Put
\[
 U_m(z;f)=\sum_{j<m}f(j)q_jz^j,\quad t_j=[z^j]T,\quad
 H_0=U_p(z;f),\qquad
 H_1=\sum_{j<p}\big(f(j)t_j+pf'(j)q_j\big)z^j.
\]
There is no restriction on $y$ or the value of $1-1728x$ here.
Then
\[
 U_{pm}(z;f)\equiv p\kappa\,\sigma(U_m(z;f))\pmod{p^2}
       \qquad\text{for every }m\ge1
\]
holds if and only if
\begin{align*}
 H_0&\equiv p\kappa\,\sigma f(0)\pmod{p^2},\\
 H_1&\equiv p\kappa\,\sigma(f(1)-f(0))\pmod{p^2},\\
 f(j)&\equiv f(0)+j(f(1)-f(0))\pmod p
           \quad(0\le j\le h,\ p\nmid q_j).
\end{align*}
Thus for a weight affine modulo $p$ on this support, the first
two short lengths decide every length, even at branch reductions.
\end{corollary}
\begin{proof}
Since $f(pi+j)\equiv f(j)+pi f'(j)\bmod p^2$,
Lemma~\ref{lem:aperyblock} gives
\[
 U_{pm}(z;f)\equiv H_0 P_m(v)+H_1(\Theta P_m)(v)\pmod{p^2}.
\]
Take differences between consecutive short lengths, starting
with the empty sum. The $i$th block on the right equals
$q_iv^i(H_0+iH_1)$. The blocks $i=0,1$ force the first two
congruences since $q_1=-6$ is a unit, $p\mid H_1$ and
$v\equiv\sigma z\bmod p$. With both conditions in force, a
block with $p\mid q_i$ vanishes on both sides. For every other
block one may cancel $p$ and reduce modulo $p$, leaving precisely
the asserted affine condition at $i$. It suffices to consider
$i\bmod p$ since $f$ respects reduction and
$q_i\equiv q_{\lfloor i/p\rfloor}q_{i\bmod p}\bmod p$.
Finally $p\mid q_j$ for $h<j<p$. These implications reverse,
proving sufficiency.
\end{proof}

\subsection{A moving cubic contraction and two finite primitives}
We revisit only the homogeneous column of \cite[(26.7)]{Joint}.
The following Laurent polynomial identity allows the cubic
coefficient to vary. Its proof specializes the idea of
\cite[\S26.1]{Joint} without using the companion solution,
finite dilogarithms or the comparison in the subsequent sections.

\begin{lemma}\label{lem:aperycontract}
Let $N=p-1$ and let $c_0$ be an indeterminate over $\mathbb F_p$.
On polynomials in $X$ define a linear functional by
\[
 \mathcal M_0(X^k)=
 \begin{cases}
 c_0^j(3j)!/(j!)^3 & k=3j,\\
 0&3\nmid k ,
 \end{cases}\qquad 0\le k\le N.
\]
For an invertible indeterminate $a$ put
$\Delta_a=(X-a)^2-4c_0/a$. As a Laurent polynomial in $a$,
\[
 \mathcal M_0\big((4X-3a)\Delta_a^h-4X^p\big)=-3a^p.
\]
In particular, for $I(z)=\sum_{j=0}^h q_jz^j/(j+1)$
and $\eta=(-3/p)$, the following hold modulo $p$:
\begin{align*}
 I(-1/27)&=(7P(-1/27)+9\eta)/8,\qquad I(1/54)=2P(1/54),\\
 ((2+7\Theta)P)(-1/27)&=((2+7\Theta)P)(1/54)=0.
\end{align*}
\end{lemma}
\begin{proof}
The degree-$p$ terms within the functional cancel. In
characteristic zero set $\delta=t\,d/dt$, $D_a=a\,d/da$ and
\[
 U(t)=\sum_{j\ge0}\frac{c_0^j t^{3j}}{(j!)^3},\qquad
 V(t,a)=e^{-at}\sum_{j\ge0}\frac{c_0^jt^{2j}}{a^j(j!)^2}.
\]
The coefficient recurrences give
\[
 \delta^3U=27c_0t^3U,\qquad
 (\delta-D_a)^2(\delta+2D_a)V=-27c_0t^3V.
\]
Indeed the second multiplier at $t^{i+2j}a^{i-j}$ is $27ij^2$.
Write $F=[t^p]U(2D_a-3\delta)V$. All its coefficients are
integral at $p$, since the only denominator divisible by $p$
comes from $i=p,j=0$ and the multiplier there is $-p$.
Expanding the second operator gives
\[
 D_a^2F=-[t^p]\big((\delta^3U)V+U\delta^3V\big)\equiv0\pmod p .
\]
At complementary indices the sum of cubes is divisible by $p$,
and at index $p$ on $V$ the factor $p^3$ suffices. The exponents
$i-j$ in $F$ are between $-h$ and $p$ and congruent to $p$ modulo
three. In particular zero is absent. Hence modulo $p$ only the
term of degree $p$ remains, giving $F=-a^p$ by Wilson's theorem.

For the conversion to moments put
$m_j=[s^0](a+s+c_0/(as))^j$. Then
$V=\sum_{j\ge0}(-1)^jm_jt^j/j!$. Modulo $p$,
\[
 \Delta_a^h=[s^0](X-a-s-c_0/(as))^N
            =\sum_{j=0}^N m_j X^{N-j}.
\]
Indeed the even terms in the constant term use
$\binom N{2j}\binom{2j}j\equiv(-4)^j\binom hj$.
Put $H=\mathcal M_0(\Delta_a^h)$,
$K_0=\mathcal M_0(X\Delta_a^h-X^p)$.
Since $1/(k!(N-k)!)\equiv(-1)^{k+1}$,
$[t^N]UV=-H$ and $[t^p]U\delta V=K_0+a^p$, the last term
being $m_p$. The coefficient identity
$(2D_a-3\delta)V=(-3at-4\delta)V$ gives
$3aH-4K_0-4a^p=-a^p$, as desired.

For the specialization put $c_0=1$. Then
$\mathcal M_0((X-3)^j)=W_j$ by expansion. We supply the reversal
needed below. Dividing the recurrence for $q_j$ in
\eqref{eq:aperyshift} at $u=0$ by its central binomial factor
over $\Q$ gives
\[
 j^2W_j+(9j(j-1)+3)W_{j-1}+27(j-1)^2W_{j-2}=0\quad(j\ge1)
\]
with $W_{-1}=0$. We have $W_N=\eta$ modulo $p$. In fact
\[
 W_N\equiv\sum_{j=0}^{m}\frac{(3j)!}{27^j(j!)^3}
 =\sum_{j=0}^{m}\frac{(1/3)_j(2/3)_j}{(j!)^2}
 \equiv(-1)^m=\eta,\qquad m=\lfloor p/3\rfloor.
\]
The first step uses $\binom N{3j}\equiv(-1)^{3j}$. The two
parameters reduce to $-m,m+1$ in some order, so the sum equals
$[X^m](1+X)^m(1+X)^{-m-1}$. The sign follows by quadratic
reciprocity. Taking the recurrence at $p+1-j$ shows that
$27^jW_{N-j}$ satisfies the same recurrence modulo $p$ for
$1\le j\le N$, including the initial step since the coefficient
of $W_p$ is then zero. Thus $W_{N-j}=\eta 27^{-j}W_j$.

Take $(a,d)=(1,4),(4,-2)$, respectively. Then
$\Delta_a=(X-3)(X-3+d)$, $z=-d/108$. Expansion using the
reversal and $\binom hj\equiv(-4)^{-j}\binom{2j}j$ gives
\[
 H=\eta P(z),\qquad
 K_0=3H+\eta\,\tfrac d2(I(z)-2P(z))-3.
\]
For the second equality subtract $(X-3)^p$ from
$(X-3)\Delta_a^h$ before applying $\mathcal M_0$, use
$2\binom h{j+1}=(1/(j+1)-2)\binom hj$ in the field,
and add the constant $-3$ from $(X-3)^p-X^p$.
The two formulas for $I$ now follow from $3aH-4K_0=3a^p$.
For the derivatives first apply $D_a$ to this last Laurent
identity before specializing. This gives
\[
 0=3aH+\mathcal M_0\big((3a-4X)(a(X-a)-2/a)\Delta_a^{h-1}\big).
\]
The factor multiplying $\Delta_a^h$ inside the functional is
$-4+7/(X+1)$ and $-16-14/(X-5)$, respectively. Differentiating
the expansion of $\mathcal M_0((X-3)^h(X-3+d)^h)$ in $d$ gives
$\eta\Theta P(z)=-(d/2)\mathcal M_0(\Delta_a^h/(X-3+d))$.
Substitution gives the two derivative claims.
\end{proof}

\subsection{The third digit at one inert point}

\begin{corollary}[The remaining period]\label{cor:apery54}
For every prime $p>3$ with $p\equiv3\pmod4$, set
$\eta=(-3/p)$ and $K=\binom{(p-3)/2}{(p-3)/4}$. Then
\[
 P(1/54)\equiv-\eta\frac{p^2}{4K^2}\pmod{p^3}.
\]
This includes $p=11$, even though $S_6$ is undefined there.
\end{corollary}
\begin{proof}
At $7,11$ the recurrence above, carried out modulo $p^3$, gives
$147,121$ respectively. For the rest set $z_0=1/54$,
$y_0=11/9$. Lemma~\ref{lem:aperyblock} gives
$P\equiv y^h D(x)$ as a polynomial identity modulo $p$
after inverting $y$. At $z_0$, Proposition~\ref{prop:paired} and
Lemma~\ref{lem:pairedwr} give $D(x)\equiv0\bmod p^2$ and
$J(x)\equiv0\bmod p$, whence $P(z_0)\equiv0\bmod p^2$.
By Corollary~\ref{cor:cover7} and \eqref{eq:psecond} we have
\begin{align*}
 \Theta P(z_0)&\equiv 2\eta p/7\pmod{p^2},\\
 \Theta^2P(z_0)&\equiv \left(\frac{11}{p}\right)
    \frac{9}{y_0^2}\frac{242\chi K^2}{3969}
    =-\frac{18\eta}{49}K^2\pmod p .
\end{align*}
Here the first digit of the second derivative uses only the order-two
term, because both lower terms of the sextic jet vanish modulo $p$.

Use the quadratic form of \cite[proof of Theorem 26.1]{Joint} with its boundary
retained. Write $B=1+36z+432z^2$, $H=12z+324z^2$ and
\[
 \mathcal I=B(2P\Theta^2P-(\Theta P)^2)+(\Theta B)P\Theta P+HP^2.
\]
Differentiation gives $\Theta\mathcal I=2P\mathcal L P$, where
\[
 \mathcal L=\Theta^3+6z(2\Theta+1)(3\Theta^2+3\Theta+1)
          +108z^2(\Theta+1)(2\Theta+1)(2\Theta+3).
\]
The recurrence used in Corollary~\ref{cor:cover7} therefore gives
\[
 \mathcal L P=-p^3 q_p z^p+108p(4p^2-1)q_{p-1}z^{p+1}.
\]
In the first coefficient $q_p\equiv-6\bmod p$ by the defining sum
and the binomial power identity. In the second,
$\binom{2p-2}{p-1}/p\equiv-1\bmod p$ by cancelling the factor $p$.
Moreover $W_{p-1}\equiv\eta\bmod p$ as proved in
Lemma~\ref{lem:aperycontract}.

Integrate the two boundary monomials against $2P$ using
$\Theta^{-1}z^j=z^j/j$ for $j>0$. The constant of $\mathcal I$ is
zero. In the first product only $n=0$ contributes modulo $p^3$,
giving $12p^2 z^p$. In the second product $n=p-1$ has denominator
$2p$ and contributes $-108p^2 z^{2p}$ since
$q_{p-1}\equiv-\eta p\bmod p^2$. The other terms yield
$216\eta p^2 z^{p+1}\sum_{n=0}^{h}q_nz^n/(n+1)$ modulo $p^3$,
as $p\mid q_n$ for $h<n<p$.
At $z_0$ this last sum equals $2P(z_0)$ modulo $p$ by
Lemma~\ref{lem:aperycontract}, so it vanishes. Consequently
\[
 \mathcal I(z_0)\equiv p^2(12z_0-108z_0^2)=5p^2/27\pmod{p^3}.
\]
Substituting the two derivatives and $B(z_0)=49/27$ gives
\[
 2\frac{49}{27}\frac{-18\eta K^2}{49}P(z_0)
    \equiv \frac{5p^2}{27}+\frac{4p^2}{27}=\frac{p^2}{3}\pmod{p^3}.
\]
This proves the formula. In particular the comparison of the three
periods in \cite[Theorem F]{TF} follows wherever all three are defined.
The finite transformation and primitive used here have both
been proved above. This derivation uses no identification of the
digit operator with a crystalline realization.
\end{proof}

\section{Ordinary transport and exact denominators}\label{sec:other}

We give two applications to Section~28 of \cite{Joint}. The first
determines the scalar on the top row at an ordinary point, allowing
the short endpoint to move. The second propagates a weak endpoint
bound to an exact denominator. Neither argument needs the identification
of a crystalline realization with the factorial matrix.

\subsection{The top row on the ordinary locus}
Use the levels and data of Section~\ref{sec:cmtransport}. Explicitly,
the pairs $(C,\alpha)$ for $N=1,2,3,4$ are
$(1728,1/6),(256,1/4),(108,1/3),(64,1/2)$, respectively. Put
\[
 g_k=C^k\frac{(1/2)_k(\alpha)_k(1-\alpha)_k}{(k!)^3},
 \quad H_n(x)=\sum_{0\le k<n}g_k x^k,\quad R(x)=1-Cx ,
\]
where $(a)_k=\prod_{0\le i<k}(a+i)$. At level one take $x=1/j$.
At higher levels set
\[
 t=\left(\eta(z)/\eta(Nz)\right)^{24/(N-1)},\quad
 c=N^{6/(N-1)},\quad x=t/(t+c)^2,
\]
where $j$ and $\eta$ are the modular invariant and Dedekind function.
These functions have $x=q+O(q^2)$ for $q=\exp(2\pi i z)$.
The ordinary lift below is related to the excellent Frobenius
lifts studied by Beukers and Vlasenko \cite[Theorems~7.3 and 7.15]{obv}
and the modular method of Beukers \cite[Theorem~1.26]{obeu}.
We retain the endpoint factor $n^3g_n$ and a restricted analytic
quotient for arbitrary cutoffs.

Fix $p\ge5$. On the ordinary open of $Y_0(N)$ where $x$ and $R(x)$
are finite units, let $x^*$ be the value of $x$ on the quotient by
the canonical subgroup of order $p$, carrying the marked subgroup
to its image. Both functions are evaluated on the $p$-adic
completion of this open. We write
\[
 D=x\,d/dx,\qquad L=Dx^*/x^*,\qquad
 \delta=R(x)^{(p-1)/2}\left(R(x^*)/R(x)^p\right)^{1/2},
\]
taking the square root congruent to $1$ modulo $p$. The coordinate
$x$ is \'etale on this open by Section~\ref{sec:cmtransport}.

\begin{proposition}[An ordinary first row]\label{prop:ordinarytop}
Let $P$ be an integral point of this ordinary open over the integers
$\mathcal O$ of a finite extension of $\Q_p$. Write
$w=x(P)$, $w^*=x^*(P)$. Then $L(P)/p$ is a unit. There is a restricted
power series $u\in\mathcal O\langle X\rangle$, constant modulo
$p\mathcal O$, such that for every integer $n\ge1$,
\[
 H_{pn}(w)-\frac{p\delta(P)}{L(P)}H_n(w^*)
   =p^3 n^3 g_n(w^*)^n u(n).
\]
\end{proposition}

\begin{proof}
On an ordinary chart with an elliptic curve $E$, the connected part of
$E[p]$ modulo $p$ is the kernel of relative Frobenius. It is open
and closed, as it is the inverse image of the identity in the
\'etale quotient. Lift its idempotent uniquely in the finite
locally free algebra of $E[p]$ over the $p$-adically completed
chart. The lift gives a rank-$p$ subgroup. Indeed, under addition
on the product of two copies of this component the complementary
idempotent pulls back to zero modulo $p$, hence to zero by uniqueness.
Inversion and the identity work in the same way. Formation commutes
with base change between these complete charts. The elliptic quotient
by this finite locally free subgroup, together with the image of the
prime-to-$p$ marking, gives $x^*$. The construction descends from
charts with auxiliary level since it is invariant under changes of
that level. Modulo $p$ we obtain $x^*=x^p$. On the Tate curve the
subgroup is $\mu_p$ and the quotient has parameter $q^p$
\cite[Section~1.3]{okatz}. Thus $x^*(q)=x(q^p)$.

In the affine $j$ or $t$ coordinate, remove the cusps and the
exceptional values of $x$ and invert a lift of a polynomial cutting
out the supersingular points before completion. The completed ring
injects into the $p$-adic completion of $\Z_p((q))$.
Modulo $p$ this is expansion of rational functions on an integral
curve in a uniformizer at a smooth cusp. Injectivity lifts by
successive division by $p$ and separatedness.
Consequently it suffices to check integral identities there.
The two functions $x,x^*$ and $\lambda=x^p/x^*$ expand in
$\Z_p[[q]]$, the last with constant coefficient $1$ and
$\lambda\equiv1\pmod p$. Also $L$ is divisible by $p$,
since derivation kills $x^p$ in characteristic $p$.

Let $F=F(x,x^*)$ be the matrix in the companion basis of
Section~\ref{sec:digit}. In its cusp expansion the horizontal equation
of Section~\ref{sec:digit} has initial matrix
$\operatorname{diag}(1,p,p^2)$. Put
\[
 \ell(q)=q\frac{d}{dq}\log x(q),\qquad G(q)=\ell(q)/\sqrt{R(x(q))}.
\]
The square root has constant $1$. By the symmetric square in
Section~\ref{sec:cmtransport}, three solutions for the period near the cusp
are $G(q)Z^i/i!$ for $0\le i\le2$, where $Z$ stands for $\log q$
and $q\,dZ/dq=1$. Indeed the ratio of the two solutions before
taking the square is $z=Z/(2\pi i)$, and constant scalings of the
products are allowed. Let $V_i(q)$ be the column of the first three
jets, starting in order zero, with operator $D$ on each such solution.
Then
\[
                  F V_i(q^p)=p^i V_i(q).
\]
Here substitution takes place after forming the jets and sends
$Z$ to $pZ$. Both sides solve the same first-order system by
horizontality. In degree zero in $q$, the $j$th entry, indexed from
zero, equals $p^i Z^{i-j}/(i-j)!$ for $j\le i$, and zero otherwise.
For a first differing positive degree $m$ the coefficient would be
killed by $m+\partial_Z-J_0$, with $J_0$ the nilpotent companion
matrix at zero. This operator is invertible on columns of polynomials
of degree at most two since $\partial_Z$ and $J_0$ commute and are
nilpotent. The three columns form a basis
since their constant matrix is triangular with diagonal one.
Their first coordinates therefore give
\[
 F_{01}=F_{02}=0,\qquad
 F_{00}=G(q)/G(q^p)=p\delta/L
\]
as series over $\Q_p$, using $L=p\ell(q^p)/\ell(q)$. The square-root
sign in the quotient is determined by the constant term $1$.
Continue the integral equality $F_{00}(L/p)=\delta$ and the two
zeros by injectivity. The right side is a unit, proving the unit
assertion as well. For completeness we spell out the endpoint argument, the case
of rank three as in Lemma~\ref{lem:column}. Apply the division of
Section~\ref{sec:digit} with the long and short arguments $w,w^*$.
Its leading coefficient $R(w^*)$ is a unit and
$w^p/w^*$ belongs to $1+p\mathcal O$. In degree $j$ the zeroth
digit series has coefficient valuation at least $\mathcal W_p(j)$
by the Newton bound and the product estimate in that section.
All degrees $j\ge3$ are therefore divisible by $p^3$ and all
degrees $j\ge4$ by $p^4$, also at five. The remainder is the
constant $F_{00}(P)$ by the first-row formula. The quotient of
the division belongs to $p^3\mathcal O\langle X\rangle$ and its
positive degrees are divisible by $p^4$ since a term of degree
$j$ contributes to quotient degrees at most $j-3$. At each
$X=k$ multiply by $g_k(w^*)^k$ and sum over $0\le k<n$.
The two parts of the division operator telescope by
$k^3g_k=C(k-1/2)(k-1+\alpha)(k-\alpha)g_{k-1}$, leaving minus
the quotient at $n$ times $n^3g_n(w^*)^n$. This proves the assertion
with $u$ equal to the negative of the quotient divided by $p^3$.
\end{proof}

\subsection{Eleven singular moduli}
Now $N=1$. In the following table $D_0$ denotes an order
discriminant and $s$ the square class of $D_0(1-1728/M)$.
We use the coefficients $A,b$ for the weight $A+bk$. The column
$m$ specifies the auxiliary degree in Section~\ref{sec:catalogue}.
\[
\begin{array}{r|r|r|r|r|r|r}
 \mathrm{CG}&M&D_0&A&b&s&m\\ \hline
 1&-15^3&-7&8&63&-15&2\\
 2&-32^3&-11&15&154&-2&3\\
 3&-96^3&-19&25&342&-6&5\\
 4&-12288000&-27&31&506&-30&7\\
 5&-960^3&-43&263&5418&-15&11\\
 6&-5280^3&-67&10177&261702&-330&17\\
 7&-640320^3&-163&13591409&545140134&-10005&41\\
 8&20^3&-8&3&28&-5&3\\
 9&54000&-12&1&11&-15&7\\
 10&66^3&-16&5&63&-33&5\\
 11&255^3&-28&8&133&-255&11
\end{array}
\]
\begin{corollary}[Split dilations and inert residues]\label{cor:othersplit}
Take any row and $p\ge5$ with $p\nmid MD_0$. Put $w=1/M$,
$\chi=(s/p)$, using the Legendre symbol. If $(D_0/p)=1$,
choose an element $\pi$ of the order of discriminant $D_0$ with
norm $p$ that is a unit at the specified $p$-adic place. Then
\[
 H_{pn}(w)-\chi\pi^2 H_n(w)
    =p^3 n^3g_nw^n u(n)\qquad(n\ge1),
\]
with $u\in\Z_p\langle X\rangle$ constant modulo $p$. In particular,
writing $a=\pi+\bar\pi$, we have
\[
 H_p(w)\equiv\chi(a^2-2p-p^2/a^2)\pmod {p^3}.
\]
If $(D_0/p)=-1$, then $H_p(w)\equiv0\pmod {p^2}$.
\end{corollary}

\begin{proof}
The tangent factor in the certificate of Section~\ref{sec:catalogue} is
$v^2-(2+D_0/m)v+1$ for each listed row. A cyclic degree-$m$
self-isogeny gives a complex multiplier $\beta$ of norm $m$.
The tangent $v$ is $\beta/\bar\beta$ or its inverse by differentiation
of the modular parameter. Hence
$(\beta+\bar\beta)^2=m(2+v+1/v)=4m+D_0$.
Thus the curve has an action of the order of discriminant $D_0$,
which suffices here. The orders in the table have class number one.
For a finite check by reduction of primitive positive binary forms,
run $1\le h\le\sqrt{|D_0|/3}$ and $-h\le b'\le h$, retaining integral
$c'=(b'^2-D_0)/(4h)\ge h$ with $\gcd(h,b',c')=1$ and $b'\ge0$
in case of equality $|b'|=h$ or $h=c'$. This gives in every row
only $h=1$, $b'=D_0\bmod 2$ in $\{0,1\}$. A split prime away from
$D_0$ therefore has the required generator. The only units of these
orders are $\pm1$, so the choice at the indicated place does not
affect $\pi^2$.

No split prime in range divides $M-1728$. Indeed the pairs
$(\mathrm{CG},p)$ above the branch value with $p\nmid D_0$ are
\[
\begin{gathered}
 (2,7),(4,11),(4,23),(5,7),(6,7),(6,31),(7,7),\\
 (7,11),(7,19),(7,127),(8,7),(9,11),(10,7),(11,19),
\end{gathered}
\]
all inert by reduction of $D_0$ modulo $p$. At a split prime the
curve has good reduction after a finite extension. For example,
take a model $Y^2=X^3-3dX-2d$ with $d=M/(M-1728)$, for which
$d$ and $d-1$ are units. The degree-$p$ endomorphisms $\pi$ and
$\bar\pi$ extend over good reduction by the N\'eron mapping property.
Their degrees are preserved by constancy of the degree of a
pulled-back ample line bundle on the fibres. The first has invertible
differential, the second zero differential on the special fibre.
Thus there is an \'etale kernel of order $p$, proving ordinarity,
and the kernel of $\bar\pi$ reduces to the Frobenius kernel. It
equals the canonical subgroup since it factors through that lifted
open and closed component and has the same rank. Hence $w^*=w$.

For clarity, the logarithmic derivative in
Proposition~\ref{prop:ordinarytop} is that
of the selected branch of the degree-$p$ correspondence. The
first-order deformation of its subgroup in characteristic zero is
unique since $p$ is invertible there. Thus the derivative can be
computed on the complex uniformization with that same kernel.
Choose a basis of the lattice with kernel generated by $1/p$.
Then $pz_0=\gamma z_0$ for $\gamma\in\mathrm{SL}_2(\Z)$ with
bottom row $(c',d')$, and
$p(c'z_0+d')=\pm\bar\pi$. The quotient multiplies the lattice
coordinate by $p$ and the return isomorphism by $c'z_0+d'$.
As $x(pz_0)=x(z_0)$ and $x'(\gamma z_0)=(c'z_0+d')^2x'(z_0)$,
\[
 L(P)=p(c'z_0+d')^2=\bar\pi^2/p .
\]
All derivatives here are ratios of algebraic differentials on the
correspondence, so the equality respects the chosen place.
Also $\delta(P)=(R(w)/p)=\chi$ since $D_0$ is a square locally.
The proposition gives the asserted scalar $p^2\chi/\bar\pi^2$.
The coefficients lie in $\Z_p$ by the rational specialization of
the factorial division. Since $a$ is a unit and
$\pi^2=a^2-2p-p^2/\pi^2$, reduction gives the formula at $n=1$.

At an inert regular prime the entry $F_{02}$ belongs to $p^2\Z_p$
by the degree bound of Lemma~\ref{lem:column}. The antidiagonal
matrix in Section~\ref{sec:exchange} gives
\[
 F_{00}=2F_{02}\left(\frac{A^2}{4b^2}
                     -\frac{60}{M-1728}\right).
\]
Indeed the first row of $V(A/(2b))E(w)$ is $(1,0,0)$ and the
last row has first and last entries equal to the parenthesis and
$1/2$, respectively. The bracket is integral since the table gives
$p\nmid b$ off the branch and excluded primes. The rank-three
endpoint at $n=1$ gives the claim. At each of the fourteen branch
pairs above the residues $H_p(w)$ modulo $p^3$, in that order, are
\[
 294,968,0,196,147,5766,196,1210,5415,1661287,0,605,49,3249.
\]
Start with $t_0=1$, set
$t_k=t_{k-1}\cdot24(6k-5)(2k-1)(6k-1)/(Mk^3)$ and sum
$t_0,\ldots,t_{p-1}$ using unit denominators.
Each listed residue is divisible by $p^2$.
\end{proof}

For rows $3,5,6,7$ this recovers \cite[Corollary~28.3]{Joint}.
The single-cutoff values already follow independently from
Sun \cite[Theorem~4.9]{osun} at inert primes and
Sun--Ye \cite[Theorems~1.19--1.22]{osy} at split primes.
In Sun's half-length sums the additional indices $p/2<k<p$
have $v_p(g_k)\ge2$, since
$\lfloor6k/p\rfloor-\lfloor3k/p\rfloor\ge2$ there.
The distinction here is the ordinary formula for every cutoff.

\subsection{A denominator criterion for integral weights}

The level-one weighted sums of \cite[Theorem~28.1]{Joint}
are exactly rows $1$--$11$ in the displayed table, up to permutation.
At regular primes Theorem~\ref{thm:regularcm} gives
$W(pn)-p\chi W(n)\in p^3 n^3g_n\Z_p$ for
$W(n)=\sum_{k<n}(A+bk)g_kM^{-k}$ and $\chi=(s/p)$.
For the full precision at the branch see
Corollary~\ref{cor:b11all}. For the denominator we only need a weak
bound. We prove it directly at the branch and give a general
version of the carry argument of \cite[Theorem~28.5]{Joint}.

\begin{lemma}[A branch bound for analytic weights]\label{lem:branchweak}
Take one of the four signatures $d=2,3,4,6$, $p\ge5$, and
$w\in\Z_p^\times$ with $Cw\equiv1\bmod p$. Assume
$\sum_{k<p}g_k C^{-k}\equiv0\bmod p$. This holds exactly
when $\lfloor p/d\rfloor$ is odd. For any restricted series
$h\in\Z_p\langle X\rangle$ constant modulo $p$, write
$W_h(n)=\sum_{k<n}h(k)g_kw^k$ and $c(n)=v_p\binom{2n}n$.
For $n\ge1$,
\[
 v_p(W_h(n))\ \ge\ v_p(n)+c(n)+
 \begin{cases}
 0&d=2,\\ v_p(2n+1)&d=3,4,6 .
 \end{cases}
\]
Conversely, if $h(0)$ is a unit, the bound at $n=p$ alone forces
the parity condition.
\end{lemma}
\begin{proof}
Set $m=\lfloor p/d\rfloor$. Since $p\equiv\pm1\bmod d$,
the residues of $1/d,1-1/d$ are $-m,m+1$ in some order.
Put $y=(2+T+T^{-1})/4$. The constant term of $y^k$ is
$\binom{2k}k/4^k$. Thus the assumed sum reduces to the
constant term of the Legendre polynomial
\[
 P_m(1-2y)=\sum_{j=0}^m(-1)^j\binom mj\binom{m+j}j y^j
          =\frac1{m!}\left(\frac{d}{dy}\right)^m
                 \big(y^m(1-y)^m\big).
\]
The derivative identity follows by expansion. Under $T\mapsto-T$,
$y$ goes to $1-y$, multiplying the polynomial by $(-1)^m$.
The constant term therefore vanishes for odd $m$. For $m=2i$
it is $\binom{2i}i^2/16^i$, a unit. Indeed the generating series
$\sum_{m\ge0}P_m(1-2y)Z^m$ factors as
$(1+TZ)^{-1/2}(1+Z/T)^{-1/2}$. This follows by expanding
$((1-Z)^2+4yZ)^{-1/2}$ and comparing with the displayed binomial
formula. Taking the constant term requires equal indices from both
factors. Finally $W_h(p)$ modulo $p$ is $h(0)$ times this constant
term, giving the converse.

Use $A_r$ and $\Phi$ from Section~\ref{sec:digit}. Put
\[
 B_h(Y)=\sum_{r=0}^{p-1}h(Y+r)A_r(Y)w^r\in\Z_p[[Y]].
\]
Let $\rho_i\in\{1,\ldots,p-1\}$ represent $1/2,1/d,1-1/d$,
respectively, with repetitions, and let
$P_*(Y)=\prod_i\prod_{j=1}^{\rho_i-1}(Y+j)$.
Then $\deg P_*=3(p-1)/2$ and $P_*(0)$ is a unit. Since
$P_*(Y+1)/P_*(Y)\equiv H(Y)/(Y+1)^3\bmod p$, multiplying
the successive ratios gives $P_*(Y+r)/P_*(Y)\equiv A_r(Y)C^{-r}$.
Now $Cw\equiv1$ and $h(Y+r)\equiv h(0)$ give
\[
 P_*(Y)B_h(Y)\equiv h(0)\sum_{r=0}^{p-1}P_*(Y+r)\pmod p .
\]
The sum on the right is invariant under translation by one and
has degree at most $(p-1)/2$ since summation kills all powers of
$r$ below $p-1$. The first difference shows that such an invariant
of degree less than $p$ is constant. Its value is zero by the
hypothesis, taking $h=1$ and $Y=0$ in the identity. Therefore
$B_h\in p\Z_p[[Y]]$. The series
\[
 h_1(X)=\Phi(X)(w^{p-1})^X B_h(pX)/p
\]
is again restricted integral and constant modulo $p$, since the
coefficient of $X^j$ in $B_h(pX)/p$ is divisible by $p^j$,
$\Phi\equiv1\bmod p$ and $w^{p-1}\in1+p\Z_p$.
Splitting into digits gives $W_h(pl)=pW_{h_1}(l)$ exactly.

Write $d_*(n)$ for the asserted bound. For $Q=p^i$ with $i>0$,
the contribution to $c(n)$ is one if $n\bmod Q>Q/2$, zero
otherwise. The extra $v_p(2n+1)$ counts equality of the residue
with $(Q-1)/2$. For the factorial ratio $g_k$ the contribution
at $Q$ counts the three thresholds exceeded or reached by
$k\bmod Q$ in
\[
 (Q+1)/2,\quad \lfloor Q/d\rfloor+1,\quad Q-\lfloor Q/d\rfloor .
\]
Indeed each threshold is one plus the least nonnegative index
where the corresponding numerator progression is zero modulo $Q$,
and complete periods cancel the three factorial denominators.
This multiset formula uses $Q\equiv\pm1\bmod d$ and includes
a threshold $Q$ when $Q<d$. Thus $v_p(g_l)\ge c(l)$, and for
$d>2$ also $v_p(g_l)\ge c(l)+v_p(2l+1)$. At $pQ$ the contribution
for $pl+j$, $0\le j<p$, is at least that for $l$ at $Q$.
Indeed each threshold at $pQ$ is at most $p$ times the
corresponding threshold at $Q$.

Induct on $n$ simultaneously for every $h$. The case $n=1$ is
integrality. At an endpoint $pu$ with $0<u<n$ the digit identity
gives valuation at least $1+v_p(u)+c(u)$. For $n=pl+r$ and
$r=0$ this suffices. For $0<r<(p-1)/2$, also for equality if
$d=2$, one has $d_*(n)=c(l)$. Add terms starting from $pl$,
using the zero sum if $l=0$. Each term has the necessary valuation
from the powers $pQ$. In the remaining range
\[
 d_*(n)=1+c(l)+v_p(2l+1)=1+c(l+1)+v_p(l+1),
\]
by the carry test and the ratio of consecutive central binomials.
Subtract the terms from $pl+r$ through $p(l+1)-1$ from the upper
endpoint, where $l+1<n$. At $p$ each term gains at least one.
For $d>2$ the higher powers give the remaining $c(l)+v_p(2l+1)$.
For $d=2$ the term $v_p(2l+1)$ needs care. At each $Q$ for
which $l\bmod Q=(Q-1)/2$, the condition $j\ge(p+1)/2$ forces
$(pl+j)\bmod pQ\ge(pQ+1)/2$. These additional powers supply the
missing contribution. This closes the induction.
\end{proof}

\begin{proposition}[An exact denominator]\label{prop:otherden}
Let $M\ne0$ be an integer divisible by $24$ and let $f(k)$
be any sequence of integers. Take
$g_k=(6k)!/((3k)!(k!)^3)$, $B_n=\binom{2n}{n}$,
$W(n)=\sum_{k<n}f(k)g_kM^{-k}$. Assume that for each prime
$p\ge5$ away from $M$ and each $l\ge1$,
\[
 v_p(W(pl))\ge 1+v_p(l)+v_p(B_l).
\]
For $n\ge2$ the reduced positive denominator of
\[
                     \frac{M^{n-1}W(n)}{2n(2n+1)B_n}
\]
is three if $2n+1$ is a power of three and $3\nmid f(n-1)$,
and one otherwise. In particular, for $f(k)=A+bk$ this gives the
power-of-three rule for each of rows $3,4,5,6,7,9,10$ above.
\end{proposition}

\begin{proof}
For odd $p$ write $c(n)=v_p(B_n)$ and
$d(n)=v_p(n)+c(n)+v_p(2n+1)$. Each $Q=p^i$, $i\ge1$, contributes
one to $d(n)$ if $n\bmod Q$ is zero or at least $(Q-1)/2$, and
zero otherwise. It contributes to $v_p(g_k)$ the number
\[
 D_Q(k)=\lfloor6t/Q\rfloor-\lfloor3t/Q\rfloor,
 \qquad t=k\bmod Q.
\]
This is nondecreasing in $t$ since $\lfloor2u\rfloor-\lfloor u\rfloor$
is nondecreasing. It is at least one for $t\ge Q/6$ and at least
two for $t\ge2Q/3$. In particular $v_p(g_k)\ge c(k)+v_p(2k+1)$.

Suppose $p\nmid M$ and write $n=pl+r$, $0\le r<p$.
For $r=0$ use the hypothesis since $d(pl)=1+v_p(l)+c(l)$.
For $0<r<(p-1)/2$ one has $d(n)=c(l)$ by the digit test above.
Start at $W(pl)$, using $W(0)=0$, and add the terms of indices
$pl+j$, $0\le j<r$. Each has valuation at least $v_p(g_l)$
since $D_{pQ}(pl+j)\ge D_Q(l)$. For $r\ge(p-1)/2$ the digit test gives
\[
 d(n)=1+c(l)+v_p(2l+1)=1+c(l+1)+v_p(l+1),
\]
using $(l+1)B_{l+1}=2(2l+1)B_l$. Start at $W(p(l+1))$ and subtract
the terms with $r\le j<p$. Each gains a further digit from $D_p$,
so the valuation is at least $d(n)$.

At $p=2$ put $j=n-1-k$ and use binary digit sums $s_2$.
The denominator has valuation $2+s_2(n-1)$ and $g_k$ has valuation
$3s_2(k)$. As $k+j\ge1$,
$2+s_2(n-1)\le2+s_2(k)+s_2(j)\le3s_2(k)+3j$.
The factor $M^j$ supplies the last term.

For odd $p\mid M$, if $Q\ge3j+5$ contributes to $d(n)$, then
$k\bmod Q\ge(Q-3)/2-j\ge Q/6$. When $j\ge1$, at most $j$
powers are smaller since $3^{j+1}\ge3j+5$. Thus $M^j$ covers
all smaller powers. For $j=0$ the only possible loss is at
$Q=3$ with $n\equiv1\pmod3$. Put $e=v_3(2n+1)\ge1$ so that
$n$ ends in $e$ ternary ones. If $2n+1=3^e$, then $d(n)=e$
and $D_Q(n-1)=1$ for $9\le Q\le3^e$, zero otherwise. Exactly
one digit is lost if and only if $f(n-1)$ is a unit, since all
earlier summands are already divisible by $3^e$.

Otherwise let $h\ge e$ be the first position of a nonzero digit
$a$ above those ones, starting at position zero. For $Q=3^{h+1}$
one has $n\bmod Q=aQ/3+(3^e-1)/2$. If $a=2$ then $D_Q(n-1)\ge2$.
If $a=1$, maximality of $e$ gives $h>e$, so $Q$ contributes
nothing to $d(n)$ but $D_Q(n-1)\ge1$. In each case the spare
digit repairs the loss at three.

In the seven indicated rows, $24\mid M$ and $3\nmid A$, and the
exceptional indices have $n-1\equiv0\pmod3$. At regular primes
use strong induction on $n$ for $v_p(W(n))\ge d(n)$. It holds
at one. At $n=pl$ the regular weighted congruence and
$v_p(g_l)\ge c(l)$ prove the bound from the assertion at $l$.
For $r>0$ the two endpoint estimates used above follow from the
same congruence and the induction hypotheses at $l$ or $l+1$
respectively, with $l+1<n$ in the upper half.

For the eleven rows, each prime in the last column of the catalogue
divides the corresponding $b$ and belongs to
$\{7,11,19,23,31,43,67,127,163\}$. Each is $3\bmod4$, hence
$\lfloor p/6\rfloor$ is odd. Apply Lemma~\ref{lem:branchweak}
to $h(X)=A+bX$ to obtain the endpoint hypothesis also at
every branch prime in the seven rows. This proves the application
without continuation through a branch point.
\end{proof}

\section{Full precision at the branch and exact valuations}\label{sec:branch}

The previous weak bound used one digit and analytic weights. To
recover the multiplier we now work in a square-root coordinate.
The regular calculation of Section~\ref{sec:cmtransport} uses the
frame and determinant method of Z.-H.~Sun. Here we carry the
correspondence across a branch disc and prove an exact criterion
for every extra digit in the rational catalogue. We give the
continuation in detail.
The estimate on every coefficient and the classification below use a
second bound on the loss in descending division.

Keep $w=x(\tau)$, $K_0$, $D_{K_0}$ and $e=e(\tau)$ of
Section~\ref{sec:cmtransport}. Suppose $p\ge5$ and
\[
 a_*=1/C,\qquad 1\le v_p(R(w))<\infty,\qquad T_*^2=R(w).
\]
In particular $w$ is a unit. Take a finite Galois extension of $\Q_p$
containing all the algebraic data, with integer ring $\mathcal O$,
and let $\sigma$ be any lift of arithmetic Frobenius. For $A=be$,
$b\ne0$, $A,b\in\mathcal O$ put
\[
 \chi=\frac{\sigma(\sqrt{D_{K_0}}T_*)}{\sqrt{D_{K_0}}T_*},
 \quad \gamma=p\chi\frac b{\sigma b},\qquad
 W(n)=\sum_{k=0}^{n-1}(A+bk)g_kw^k .
\]
Here $v_p(\gamma)=1$. The sign of the choice of $T_*$ is immaterial.
Algebraicity of $e$ follows from the characteristic-zero calculation
with $\kappa$ in Section~\ref{sec:cmtransport}.

\begin{theorem}[The branch endpoint]\label{thm:algbranch}
There is a restricted series $u\in\mathcal O\langle X\rangle$
such that for every $n\ge1$
\begin{equation}\label{eq:branchend}
 W(pn)-\gamma\sigma(W(n))=p^3n^3g_n(\sigma w)^n u(n).
\end{equation}
We have $b\in p\mathcal O$ and
$v_p([X^i]u)\ge\lfloor i/2\rfloor$ for all $i\ge0$.
For $p\ge7$ the reduction of $u$ modulo $p\mathcal O$ is constant.
\end{theorem}
This also covers ramified algebraic points of the indicated depth.
For fractional depth below one see Theorem~\ref{th:open12},
which gives local analyticity and a finite test for integrality.

\subsection{Local continuation in two variables}

Write $x(T)=a_*(1-T^2)$ in the local coordinate $T$.
For parameters $a,b,c$, write $ {}_2F_1(a,b;c;z)$ for the series
with coefficient $(a)_n(b)_n/((c)_n n!)$, with $(a)_n$ the rising
factorial. A basis of \eqref{eq:cmsecond} in the $T$ coordinate is
\[
 u_0={}_2F_1(\alpha/2,(1-\alpha)/2;1/2;T^2),\qquad
 u_1=T\,{}_2F_1((1+\alpha)/2,1-\alpha/2;3/2;T^2).
\]
Indeed $T\theta=-(1-T^2)\partial_T/2$ and
$(T\theta)^2u=\alpha(1-\alpha)(1-T^2)u/4$, giving the two
recurrences with initial data $(1,0),(0,1)$ for $(u,u')$.
For each parameter here, the number of multiples of $p^a$
among $n$ successive shifted factors differs from $n/p^a$ by at
most one. Their numerators have size $O(n+1)$, so the valuation
of each hypergeometric coefficient is bounded below by
$-O(\log(n+2))$. Both series converge on the open unit disc.
Their Wronskian for $T\theta$ is the nonzero constant $-1/2$.

Write $J_y(x)=(y,\theta y,\theta^2 y)^{\mathsf t}$ and form
$\mathcal V(T)$ with columns the jets of $u_0^2,u_0u_1,u_1^2$.
It and its inverse are meromorphic with poles only possible at zero.
Indeed the symmetric square in the $T\theta$ frame is invertible,
and the matrix taking the jets to this frame is
$\operatorname{diag}(1,T,T^2)E(x(T))$. In particular $u_0^2,u_1^2$
are analytic functions of $x$ on $|x-a_*|<1$ with independent
value and first $\theta$-derivative at $a_*$, since their initial
terms are $1+O(T^2)$ and $T^2+O(T^4)$.

Initially put $S=T^p+pZ$ on
\[
 0<v_p(T)<1/(8p),\qquad |Z|\le1 .
\]
The quotient $\lambda=x(T)^p/x(S)$ differs from one by a function
of norm at most $p^{-1}$ on closed subannuli. This follows by
expanding $(1-T^2)^p$ and using $|1-S^2|=1$.
Reduction of degree $j$ loses at most $2p v_p(T)(j-2)_+$
by Section~\ref{sec:digit}. The coefficient bound $j/2$ therefore
gives normal convergence. The identities of that section hold on
this annulus by the same termwise calculation, with the loss absorbed
by the positive margin. By \eqref{eq:horizontal} the two partial
derivatives of $\mathcal V(T)^{-1}F(x(T),x(S))\mathcal V(S)$ are zero. The coordinates
$(T,Z)$ give independent derivations over the field since $p\ne0$.
Uniqueness of Laurent coefficients in $T$ and Taylor coefficients in
$Z$ makes this matrix a single constant $L_0$ on the annulus. Hence
\[
 F^*(T,S)=\mathcal V(T)L_0\mathcal V(S)^{-1},\qquad
 U^*(T,S)=\frac{T}{S}E(x(T))F^*(T,S)E(x(S))^{-1}
\]
continue both matrices to the product of open discs meromorphically.
Indeed the square root in $U$ is $S/T$ here, since $S/T^p$ is
within distance less than one of $1$. These formulas fix the
normalization before CM specialization.

\subsection{Continuing the correspondence}

Choose $\beta=1+2Npu\omega$ with nonzero trace as in Section~\ref{sec:cmtransport}, taking the auxiliary integer $u$ positive and sufficiently large. Thus the norm $m$
is odd and the two-torsion marking is preserved. For $N>1$ work
on $X_0(Nm)$ and put $T_i=(t_{N,i}-c_N)/(t_{N,i}+c_N)$ at the
projections. The reduction $t_{N,i}=c_N$ has no extra marked
automorphisms by the lifting argument of Section~\ref{sec:cmtransport}
and $c_N\not\equiv-c_N$. Thus both $T_i$ are local coordinates in the
residue disc. The global function $t=2(1-T_1)/C$ is an \'etale
coordinate at the reduction and at infinity, with expansion $q+O(q^2)$.

For $N=1$ order the nonzero points of order two. The two upper
half-plane projections are $z,mz$ on the curve for
$\Gamma(2)\cap\Gamma_0(m)$, where $m$ is odd. This marking is
unchanged by $\beta$ at the chosen point $P$. To see the integral
chart explicitly, write $z=2z'$. Conjugation of the matrices sends
$\Gamma_0(4m)$ on $z'$ to $\Gamma(2)\cap\Gamma_0(m)$ on $z$,
by doubling the upper right entry and halving the lower left.
Use $X_0(4m)$ and its two projections to $X_0(4)$ over the good
model of \cite{DR}. The Legendre parameter satisfies
\[
 \lambda_L(2z')=\frac{16}{t_4(z')+16}.
\]
Indeed both sides are Hauptmoduln. The left side is a coordinate
because an elliptic curve with ordered two-torsion is determined
by the cross ratio of its four branch points. Its expansion
$16q'-128(q')^2+O((q')^3)$ for $q'=\exp(2\pi i z')$ follows from
the Legendre formula for $j$ below and the choice of leading sign.
These two terms and the zero constant determine the fractional
linear function of $t_4=(q')^{-1}-8+O(q')$ uniquely.
Writing $\lambda=\lambda_L$ at each projection gives
\[
 j=\frac{256(1-\lambda+\lambda^2)^3}{\lambda^2(1-\lambda)^2},
 \qquad
 R=\frac{(\lambda+1)^2(\lambda-2)^2(2\lambda-1)^2}
           {4(1-\lambda+\lambda^2)^3}.
\]
Each projection therefore has $\lambda$ reducing to $-1,2$ or $1/2$,
distinct for $p>3$. There are no extra marked automorphisms on the
smooth locus of $X_0(4)$ by the lifting argument in
Section~\ref{sec:cmtransport}. Both projections are \'etale at this
reduction. The square root of the unit denominator exists locally
after an unramified extension, so $T_i=\sqrt{R(x_i)}$ gives a local
coordinate on each disc. Take $t=\lambda_L(z)/16$, a unit at the
residue point and an \'etale coordinate there and at infinity.
The expansions of $x_1,x_2$ begin with $t^2,t^{2m}$. In the
complex calculation of $\kappa$ the common factor two from
$z=2z'$ cancels in ratios.

In both settings the projections agree at $P$ as marked points.
Use the same local square root on the base disc for both, so
$T_1(P)=T_2(P)=T_*$, and use the conjugate choice on the target
disc. The unramified ring used to construct the chart need only
contain lifts of the residue fields and the unit square roots.
The point $P$ itself may be ramified. The next argument uses
two expansions of a single semilocal ring, not a product of two
separate local completions.

Take the semilocal ring of the good curve at the two closed points
given by the reduction of $P$ and the cusp. In its $p$-adic
completion, with an added restricted parameter $Y$, lift the absolute
Frobenius semilinearly by
\[
 t'=\varphi(t)=t^p(1+pYt).
\]
Both $t$-charts are \'etale, so the lift exists and is unique
by successive nilpotent lifting over the polynomial variable
$Y$ at finite precision. This operation precedes any localization
at the branch parameter. The derivation $D=t\,d/dt$ fixes $Y$.
The units $x_i/t^{d_i}$ have cusp value one,
with $(d_1,d_2)=(1,m)$ or $(2,2m)$, so
$x_i^p/\varphi(x_i)\equiv1\bmod p$ after cancellation.

Now invert $R(x_i)$ and $\ell_i=D\log x_i$ in the underlying
semilocal ring and complete $p$-adically. All four cusp values
are units. The Frobenius images are units in this new completion
by reduction modulo $p$. The resulting cusp expansion is injective
by reduction to the integral special fibre followed by separatedness,
also coefficientwise in $Y$. Use the same $U_i$, correspondence
matrix $M$ and form $Q$ as in Section~\ref{sec:cmtransport}.
The only change in the cusp calculation is the common factor
$d_1$ in the logarithmic derivatives. Their initial ratio is still
$1/m$. The nilpotent uniqueness argument with the same constants
therefore gives
\begin{equation}\label{eq:continue}
 M U_1=U_2\varphi(M),\qquad Q(U_i v)=p^2 Q(v),\qquad
 \det U_i=p^3 .
\end{equation}

Here is justification for reading these identities on an actual
annulus. Complete the unlocalized chart at the closed residue point
and use $T=T_1$ as parameter over a finite unramified extension.
The coordinate $T_2$ has constant term in $p\mathcal O$ and linear
term a unit. Thus $|T_2|=|T|$ sufficiently near the outer edge.
All local expansions in $t$ and $t'$ are centred at unramified lifts of the corresponding conjugate residue values. The target parameters $S_i=T_i^\sigma(t')$ satisfy
$S_i\equiv T_i^p\bmod p$ in the integral completed chart. This is
the absolute Frobenius condition on the formal residue disc, using
conjugate coefficients for the target.

More explicitly, the identities map modulo $p^a$ to Laurent series in
$T$ with coefficients polynomial in $Y$ and finitely many negative
powers at each precision. Each denominator just inverted reduces to
a power of $T$ times a unit, since $\ell_i/T_i$ is a unit at the
centre by differentiation of $x_i=(1-T_i^2)/C$.
Its Laurent inverse is obtained by geometric expansion in the
terms divisible by $p$ after factoring off that power and unit.
In fact a denominator $T^a U+pW$ of order $a$ modulo $p$ has
\[
 (T^a U+pW)^{-n}=T^{-an}U^{-n}
 \sum_{k\ge0}(-1)^k\binom{n+k-1}{k}
             \left(\frac{pW}{T^aU}\right)^k,\qquad n\ge1,
\]
where $U,U^{-1},W$ are integral on the open disc. Here
$a=1,2$ or $p,2p$ for the Frobenius images. At $v_p(T)=\rho$
the displayed terms have valuation at least
$-an\rho+k(1-a\rho)$. In degree $j$ of $F$ the growing part of
$an$ is at most $2p(j-2)_+$, against gain $j/2$. Thus
$0<\rho<1/(8p)$ works for all terms, with uniform convergence
on closed subannuli.
The ratio $S_i/T_i^p$ selects the same binomial root as at formal
precision. Thus these Laurent expansions converge on a common outer
annulus and their coefficients agree with the formal limits modulo
each $p^a$. Equality at every formal precision implies equality of
these convergent series. We do not require arbitrary functions on a
completed localization to extend to an annulus.

Replace $U_i$ in \eqref{eq:continue} by
$U^*(T_i(t),T_i^\sigma(t'))$ and $\varphi(M)$ by $M^\sigma(t')$.
For each fixed $t$ in this annulus varying $Y$ gives a disc of
target values since $pt^{p+1}\ne0$. Clear the finitely many pole
factors in both variables. The identity theorem for power series,
first in $t'$ and then in $t$, extends the equalities across the
product of the two open residue discs. We can now take the independent
points $P,\sigma P$, even when $\sigma T_*-T_*^p$ is not divisible
by $p$. All denominators are nonzero there in characteristic zero.
Both matrices have the same value $L=U^*(T_*,\sigma T_*)$. Hence
\eqref{eq:cmform} and \eqref{eq:cmcommute} hold at these points.
The computation with $\kappa$ applies without unramifiedness.
Indeed $\sigma\kappa$ is either $\kappa$ or $\kappa^{-1}$ and
$\delta=\sigma T_*/T_*$ in the continued frame. Multiplication
of the resulting row by $b$ gives
\begin{equation}\label{eq:branchrow}
 (A,b,0)F^*(T_*,\sigma T_*)=\gamma(\sigma A,\sigma b,0).
\end{equation}
This identity is in the coefficient field. Its proof required no
substitution into a series with denominator $R(\sigma w)$.

\subsection{Two tests at the centre}

For $c\in1+p\mathcal O$ use the series $c^X=\exp(X\log c)$.
Put
\begin{align}
 \mathcal B(Y)&=\sum_{r=0}^{p-1}(A+b(Y+r))A_r(Y)w^r,\nonumber\\
 \eta_*&=w^p/a_*,\qquad \xi_*=\sigma w/a_*,\nonumber\\
 Z_*(X)&=\Phi(X)\eta_*^X\mathcal B(pX)
           -\gamma\xi_*^X(\sigma A+\sigma b X). \label{eq:centered}
\end{align}
The two bases belong to $1+p\mathcal O$ by our depth bound.
For $y=u_0^2,u_1^2$ we claim
\begin{equation}\label{eq:tester}
             (Z_*(\theta)y)(a_*)=0 .
\end{equation}
In the following pairing the operator coefficients are held fixed.
On a closed subdisc of $|x-a_*|<1$, choose a larger radius
$\rho<1$ on which $y$ is bounded by $M_\rho$. Then
\[
 \left|\binom{\theta}{j}y(g)\right|
 =\left|\frac{g^j}{j!}y^{(j)}(g)\right|
 \le M_\rho\rho^{-j}.
\]
The first equality is the falling-factorial identity and the bound
follows by Taylor expansion about $g$. The same bound holds for
$\theta^j$ by integral change of basis. Thus series with positive
linear growth of coefficient valuations can be paired by choosing
$\rho$ close enough to one. For such a series $P$ we have
$((c^XP)(\theta)y)(g)=(P(\theta)y)(cg)$. Indeed the binomial
expansion $\sum_{j\ge0}(c-1)^j\binom Xj$ agrees with $c^X$ on
nonnegative integers, hence as a restricted series. It gives
Taylor translation termwise and the bound just proved permits
products and limits.

For any polynomial $P$ the functional at $g$ kills $K_gP$ by
$P(\theta)x=xP(\theta+1)$ and the differential equation for $y$.
On the outer annulus with $f=x(T)$ and $g=x(S)$ we therefore have
\[
 (F^*(T,S)J_y(g))_i=(\mathcal C_i(\theta)y)(g),\qquad i=0,1,2 .
\]
Indeed reducing degree $j$ costs at most $2pv_p(T)(j-2)_+$
in valuation, so the bound $j/2$ permits termwise pairing.
The left side is an entry of a column of $\mathcal V(T)L_0$,
independent of $S$. Put $S=T^p$. Then
$x(T)^p/x(T^p)\in1+p\mathbb Z_p[[T]]$ with integral coefficients
after subtracting one and dividing by $p$. The derivative estimate
before division now extends the right side to the full open
$T$-disc, uniformly on closed subdiscs. Clearing any pole at zero
extends the equality by uniqueness of power series.

At $T=T_*$ we may use $S=\sigma T_*$ on the left by independence
of the column. On the right the base point is $g=x(T_*^p)$.
Translating from $a_*$ to $g$ multiplies the operator by
$(g/a_*)^X$, changing $(w^p/g)^X$ to $\eta_*^X$. The shorter
jet on applying \eqref{eq:branchrow} is evaluated at $\sigma w$
and its translation from $a_*$ uses $\xi_*^X$. This proves
\eqref{eq:tester}. Here $g/a_*$ is in $1+p\mathcal O$ since
$v_p(T_*^{2p})\ge p$.

\subsection{A uniform coefficient bound at every precision}

Let $K_*=K_{a_*}$ and $L_j=v_p((2j)!)-v_p(j!)$.
At the centre the cubics cancel and
\[
 K_* X^{j-2}=-\frac{2j-1}{2}X^j+\text{terms of degree below }j
 \qquad(j\ge2).
\]
In the descending division of $X^j$, a contribution to quotient
degree $i$ needs $j\ge i+2$ and can encounter only the pivots
of degrees $i+2$ through $j$, each at most once. Thus its loss
is at most $L_j-L_{i+1}$. For a remainder of degree at most one
the loss is at most $L_j$.

For $j\ge i+2$, with $\mathcal W_p$ as in Lemma~\ref{lem:newton},
we have
\begin{equation}\label{eq:b11bound}
 \mathcal W_p(j)-L_j+L_{i+1}-2\ \ge\ \lfloor i/2\rfloor.
\end{equation}
For $p\ge7$ the right side can be increased to one at $i=1$.
Indeed $L_a=\sum_{h=1}^a v_p(2h-1)$ is nondecreasing. Hence
\[
 \mathcal W_p(j)-L_j\ge \min_{a\ge j}\{a-v_p((2a)!)\}
 \ge \left\lceil\frac{(p-3)j+1}{p-1}\right\rceil .
\]
The last inequality is Legendre's formula, as the base-$p$ digit
sum of $2a$ is at least one. The ceiling is at least
$\lceil(i+2)/2+1/4\rceil=\lfloor i/2\rfloor+2$,
and at least three when $i=1$ and $p\ge7$.

By Lemma~\ref{lem:newton} the coefficient of degree $j$ of
$Z_*$ has valuation at least $\mathcal W_p(j)$.
Indeed multiplication by $\gamma X$ is allowed since the
weight increases by at most one in a step. Thus division gives
\[
 Z_*=K_*Q_*+r_0+r_1X,\qquad
 Q_*\in p^2\mathcal O\langle X\rangle .
\]
The loss estimates also give linear growth for the quotient
coefficients, and the tails from all higher input degrees converge
by this linear bound. Consequently pairing termwise
is valid even after translating the quotient by one. By
\eqref{eq:tester}, $r_0+r_1X$ pairs to zero against both even
solutions. Their independent initial jets give $r_0=r_1=0$
in characteristic zero.

We now gain a further digit. The constant term shows directly that
$\mathcal B(0)\in p\mathcal O$. Let $\rho_i$ be the representatives
in $\{1,\ldots,p-1\}$ of $1/2,\alpha,1-\alpha$, respectively, and put
\[
 P(Y)=\prod_{i=1}^3\prod_{h=1}^{\rho_i-1}(Y+h).
\]
The degree is $3(p-1)/2$, because
$\rho_1=(p+1)/2$ and $\rho_2+\rho_3=p+1$. Also $P(0)$ is a unit. Since
$P(Y+1)/P(Y)\equiv H(Y)/(Y+1)^3\bmod p$, telescoping gives
\[
 P(Y)\mathcal B(Y)
 \equiv\sum_{r=0}^{p-1}(A+b(Y+r))P(Y+r)
                  \pmod{p\mathcal O[[Y]]}.
\]
Here $Cw\equiv1\bmod p$ and $r<p$ ensure valid expansions.
The translated sum is invariant under $Y\mapsto Y+1$ modulo $p$.
For each monomial of degree $k$ the sum eliminates all powers
$r^i$ for $i<p-1$, so its degree in $Y$ is at most
$3(p-1)/2+1-(p-1)=(p+1)/2<p$. An invariant polynomial of degree
less than $p$ is constant, since its highest positive exponent
would be a unit in the first difference. This works even with
nilpotents in $\mathcal O/p\mathcal O$. The constant is
$P(0)\mathcal B(0)\equiv0$. Therefore
\[
                 \mathcal B(Y)\in p\mathcal O[[Y]] .
\]
In particular the coefficient of $X$ in
$\Phi(X)\eta_*^X\mathcal B(pX)$ belongs to $p^2\mathcal O$.
The same holds in $Z_*=K_*Q_*$. Subtracting the two coefficients gives
\[
 \gamma(\sigma b+\sigma A\log\xi_*)\in p^2\mathcal O,
 \qquad b\in p\mathcal O .
\]
The last implication uses $v_p(\gamma)=1$ and
$\log\xi_*\in p\mathcal O$. Consequently the improved estimate
\[
                  v_p([X^j] Z_*)\ge1+\mathcal W_p(j)
\]
holds in every degree, by taking out one $p$ on both sides of the
subtraction in \eqref{eq:centered}.

Using \eqref{eq:b11bound} a second time gives
\[
 v_p([X^i]Q_*)\ge3+\lfloor i/2\rfloor,
\]
with at least four at $i=1$ if $p\ge7$. Multiplying
$Z_*(k)=K_*Q_*(k)$ by $g_k a_*^k$ and summing gives
\[
 W(pn)-\gamma\sigma(W(n))=-n^3g_na_*^nQ_*(n),\qquad
 u(X)=-\xi_*^{-X}Q_*(X)/p^3.
\]
Multiplication by $\xi_*^{-X}$ preserves the required bounds
since $v_p([X^j]\xi_*^{-X})\ge 3j/4$. This concludes the
proof of Theorem~\ref{thm:algbranch}.\hfill$\square$

\begin{corollary}[Recovery at any precision]\label{cor:b11precision}
For any $h\ge1$ the reduction of $u$ modulo $p^h\mathcal O$
has degree less than $2h$. Values at $1,\ldots,2h$ computed
modulo $p^{h+v_p((2h-1)!)}\mathcal O$ recover it coefficientwise.
\end{corollary}
\begin{proof}
The degree follows from the theorem. The interpolant at the stated
integers is obtained by reduction modulo the monic polynomial
$\prod_{j=1}^{2h}(X-j)$. Reduction is integral and continuous
on restricted series, so the high terms do not affect it modulo
$p^h$. Converting the forward-difference interpolant from the
binomial basis to ordinary powers loses at most $v_p((2h-1)!)$.
\end{proof}

\subsection{The two exceptional coefficients at small primes}

The proof by division gives more than \eqref{eq:b11bound}. In fact,
with $D_p(j)=\lceil((p-3)j+1)/(p-1)\rceil$, we have
\begin{equation}\label{eq:sharpq18}
 v_p([X^i]Q_*)\ge 1+L_{i+1}+D_p(i+2).
\end{equation}
This is at least five for $i\ge3$. For this, at $i=3$ use
$L_4=1$ for $p=5$ and $D_p(5)\ge4$ for $p\ge7$.
It is at least five also at $i=2$ except for $p=7$, by $L_3=1$
at five and $D_p(4)\ge4$ for $p\ge11$. At $i=1$ the bound
is four except at five. Multiplication by $\xi_*^{-X}$ preserves
these conclusions since its nonconstant terms have valuations
at least $j-v_p(j!)$ in degree $j$. Thus only two coefficients
can obstruct constancy modulo $p$ and affinity modulo $p^2$.

For $p=5,7$ set $r=(p+1)/2$, $x_p=(Cw-1)/p$. Scale the pair
so that at least one of $A,b$ is a unit. This scales the endpoint
series by the same factor, since $\gamma$ includes $b/\sigma b$.
Theorem~\ref{thm:algbranch} now gives $A$ a unit and
$y_p=b/(pA)$ integral. We claim
\begin{equation}\label{eq:fiveslope}
 \frac{[X^{r-2}]u}{p^{r-3}}
 \equiv -\frac{2\chi}{r!}\frac b{\sigma b}
 \sigma\bigl(Ax_p^{r-1}(x_p+r y_p)\bigr)
 \pmod{p\mathcal O}.
\end{equation}

Indeed, for quotient degree $r-2$, all input degrees $j\ge r+1$
contribute to $Q_*$ with valuation at least
$1+L_{r-1}+D_p(r+1)=r+1$. The pivot at $j=r$ is $-p/2$.
The terms of $Q_*$ of degree below $r-2$, multiplied by the
corresponding terms of $\xi_*^{-X}$, have valuation at least
$r+1$ by \eqref{eq:sharpq18}. Hence the left side of
\eqref{eq:fiveslope} is congruent to $2[X^r]Z_*/p^{r+1}$.

To compute the latter term define
\[
 P_k(Y)=C^{-k}A_k(Y),\quad
 R_0(Y)=p^{-1}\sum_{k<p}P_k(Y),\quad T_0(Y)=\sum_{k<p} kP_k(Y).
\]
Since $\mathcal B\equiv0\bmod p$ and $A$ is a unit, $R_0$ is
integral. Consequently
\[
 \mathcal B(Y)/p\equiv A(R_0(Y)+(x_p+y_p)T_0(Y))\pmod p.
\]
Here the term $Ay_pY\sum P_k$ vanishes. Put
$q=(g_p/g_1-1)/p^3$ and $\ell=(C^{1-p}-1)/p$.
With $Y=pX$, the coefficients through degree $r$ of
$\Phi(Y/p)\eta_*^{Y/p}$ agree modulo $p$ with those of
$(1+qY^3)\exp(\ell Y)$. Indeed $\eta_*=C^{1-p}(1+px_p)^p$,
$\log\Phi$ is odd with no linear term, and the terms of
$\Phi(1)$ from degree four on are divisible by $p^4$ by
Lemma~\ref{lem:newton}. The exponential is truncated before
degree $p$.

Here is the small polynomial multiplication, listing coefficients
from degree zero through $r$ modulo $p$.
\[
\begin{array}{c|c|c|c|cc}
p&N&R_0&T_0&q&\ell\\\hline
5&2,3&(0,4,1,2)&(4,1,2,1)&0&1\\
7&1,2&(0,6,0,5,5)&(6,5,5,2,6)&1&5\\
7&4&(0,5,5,0,4)&(3,1,6,0,1)&1&2
\end{array}
\]
To obtain the entries start at $P_0=1$ and multiply successively
for $0\le k\le p-2$ by
\[
 H(k+Y)\sum_{j=0}^{r}(-1)^j\binom{j+2}2 Y^j/(k+1)^{j+3}
 \pmod{(Y^{r+1},p^2)}.
\]
In the omitted cases $(p,N)=(5,1),(5,4),(7,3)$, the constant
term of $\sum P_k$ is respectively $1,4,2\bmod p$, impossible.
For either coefficient list $(a_j)$ in each row one finds
\[
 \sum_{j=0}^r a_j\frac{\ell^{r-j}}{(r-j)!}
 +q\sum_{j=0}^{r-3}a_j\frac{\ell^{r-3-j}}{(r-3-j)!}=0\bmod p .
\]
Thus the long term in \eqref{eq:centered} contributes zero.
For the short term use $\log\xi_*/p\equiv\sigma x_p\bmod p$
and $\sigma b=p\sigma(Ay_p)$. Extracting degree $r$ gives
\eqref{eq:fiveslope}.

For reference the catalogue pairs with $x_p\not\equiv0\bmod p$
are as follows, by $x_p=(C-M)/(pM)$ and $y_p=b/(pA)$.
\[
\begin{array}{c|rrrrrrrr}
 (p,\mathrm{CG})&(5,12)&(5,20)&(5,41)&(7,1)&(7,11)&(7,36)&(7,38)&(7,43)\\\hline
 x_p&1&4&4&6&1&5&1&2\\
 y_p&3&2&2&2&5&4&5&3
\end{array}
\]
In all eight columns $x_p+r y_p\equiv0\bmod p$.
Thus the two obstructions vanish throughout the catalogue.

\subsection{All 59 branch pairs}

\begin{corollary}[The complete weighted catalogue]\label{cor:b11all}
For every row of Section~\ref{sec:catalogue}, $p\ge5$ with
$p\nmid M$, and $n\ge1$, put $w=1/M$ and $\chi=(s/p)$.
Then with $W(n)$ the weighted sum above one has
\[
 W(pn)-p\chi W(n)=p^3n^3g_n w^n u(n)
\]
for a restricted series $u$ over $\Z_p$ constant modulo $p$.
In particular the eleven level-one rows recover the weighted
statement of \cite[Theorem~28.1]{Joint} without a crystalline
comparison, including their 21 branch pairs. The formula also
applies to sums over successive blocks by subtraction at the
two endpoints.
\end{corollary}
\begin{proof}
At regular primes use Theorem~\ref{thm:regularcm} and
Proposition~\ref{prop:exact}. In the branch case $v_p(R(w))$
is a positive integer. Since $D_{K_0}R(w)$ has square class $s$
and $s$ is a unit, $\sigma$ acts on its square root through
$(s/p)$. The series from Theorem~\ref{thm:algbranch} has
rational $p$-adic coefficients by its explicit construction.
At $p=5$ the only possible nonconstant term modulo five is
linear, and \eqref{eq:fiveslope} makes it zero in all these rows.
\end{proof}

\begin{corollary}[Two cutoffs for the next digit]\label{cor:b11two}
For every one of the 44 rows and every $p\ge5$ away from $M$,
\[
 u(X)\equiv (2-X)u(1)+(X-1)u(2)\pmod {p^2\Z_p\langle X\rangle}.
\]
Consequently $u(1)$ alone supplies the next digit at every cutoff
if and only if $u(2)\equiv u(1)\bmod p^2$.
\end{corollary}
\begin{proof}
In the regular case $\mathcal W_p(i+2)-2\ge2$ for $i\ge2$
by monotonicity and $\mathcal W_p(4)=4$. Apply
Proposition~\ref{prop:exact}. On the branch, \eqref{eq:sharpq18} and
the ensuing estimates remove all coefficients of degree at
least two modulo $p^2$, except possibly the quadratic term at
seven. Formula~\eqref{eq:fiveslope} removes that term as well.
Interpolating at one and two now gives the assertion.
\end{proof}

\begin{corollary}[Exact valuations and the exceptional cutoffs]\label{cor:b11exact}
In each of the 59 branch pairs set
$B(n)=3+3v_p(n)+v_p(g_n)$ and $D(n)=W(pn)-p\chi W(n)$.
For 42 pairs we have $v_p(D(n))=B(n)$ at every positive integer
$n$. In the remaining 17 pairs, displayed below, there is a unique
$\rho\in\Z_p$ with $u(\rho)=0$ and
\[
 \boxed{v_p(D(n))=B(n)+1+v_p(n-\rho)}.
\]
No such $\rho$ is a positive integer. For each $h\ge1$ the
cutoffs gaining at least $h+1$ digits above $B(n)$ form exactly
one residue class modulo $p^h$ in each exceptional pair.
\end{corollary}

\begin{proof}
By Corollaries~\ref{cor:b11all} and \ref{cor:b11two} we need
only the following residues at $n=1$ and, when $z_1\equiv0\bmod p$,
also at $n=2$:
\[
 z_n=\frac{M^n}{p^3n^3g_n}
 \left(\sum_{k<pn}(A+bk)g_kM^{-k}
       -p\chi\sum_{k<n}(A+bk)g_kM^{-k}\right)\pmod {p^2}.
\]
Compute $g_k$ by the factorial definitions. Use modulus
$p^{5+3v_p(n)+v_p(g_n)}$ in the sums, cancel the power of $p$
and invert the remaining unit. In particular $z_n=u(n)\bmod p^2$.
In table order from Section~\ref{sec:catalogue}, omitting
empty entries and using increasing prime order within each row,
the common residues are
\[
\begin{array}{c|l}
N&u\bmod p\\\hline
1&5,6,10,11,8,10,3,10,1,10,18,1,5,15,72,161,4,7,2,0,1\\
2\ (12\text{--}23)&3,0,10,4,0,3,1,4,0,6,6,6,4,0,0,2,0,3,4,27\\
3\ (24\text{--}32)&0,9,0,15,0,3,28,23,0,6\\
4\ (33\text{--}36)&2\\
\text{rows }37\text{--}44&0,0,0,0,0,1,0
\end{array}
\]
For each zero, $u(X)/p\equiv c+aX\bmod p$ with
$c=(2z_1-z_2)/p$ and $a=(z_2-z_1)/p$, taken modulo $p$, 
where the following table gives $(c,a)$ and $r=-c/a\bmod p$.
\[
\begin{array}{rr|rrr@{\qquad}rr|rrr}
 \mathrm{CG}&p&c&a&r&\mathrm{CG}&p&c&a&r\\\hline
 11&7&2&2&6&24&5&4&4&4\\
 13&5&4&2&3&27&5&1&2&2\\
 15&5&2&2&4&28&5&1&2&2\\
 17&5&0&2&0&31&5&2&3&1\\
 21&5&4&2&3&37&5&1&4&1\\
 22&5&1&1&4&38&5&0&2&0\\
 23&5&3&2&1&38&7&0&2&0\\
 39&5&0&2&0&40&11&0&5&0\\
 43&7&0&6&0&&&&&
\end{array}
\]
Each $a$ in the table is nonzero.
Thus $u/p=c+aX+pR_1(X)$ with
$a$ a unit and $R_1$ restricted integral. Hensel lifting gives
a unique zero $\rho$ in the class of $r$. Subtracting the value
at $\rho$ shows $v_p(u(n)/p)=v_p(n-\rho)$ since the divided
difference of $R_1$ is integral. This proves the valuation
formula and the residue class assertion.

The nonvanishing at positive integers follows from the next
corollary, whose proof does not use this calculation.
\end{proof}

\begin{corollary}[A finite degree bound at every prime]\label{cor:b11global}
For any of the 44 rows and any $p\ge5$ with $p\nmid M$, use
$u$ from Corollary~\ref{cor:b11all}, $D(n)=W(pn)-p\chi W(n)$
and $B(n)=3+3v_p(n)+v_p(g_n)$. Then $D(n)\ne0$ for $n\ge1$.
Put $r=v_p(u(1))$. There are integers $0\le s_*\le r$,
$0\le d_*\le2s_*+1$, and $d_*$ integral algebraic elements
$\rho_j$ over $\Q_p$, counted with multiplicities, such that
\[
 v_p(D(n))=B(n)+s_*+\sum_{j=1}^{d_*}v_p(n-\rho_j).
\]
The two integers $s_*,d_*$ are determined by the first $2r+2$
cutoffs. If $d_*>0$ and $k\ge1$, the set of positive integers
with $v_p(D(n))\ge B(n)+s_*+k$ has natural density at most
$d_*p^{-\lceil k/d_*\rceil}$. For $d_*=0$ this set is empty.
\end{corollary}
\begin{proof}
First we rule out positive integer zeros. Write
$t_k=(A+bk)g_k/|M|^k$. In the rows with $|M|\ge C$
we have $t_{k+1}/t_k\le C/|M|$ for $k\ge1$ since
$H(k)\le(k+1/2)^3$ and $(k+1/2)^3\le k(k+1)^2$.
For $M\le-C$ the alternating sum satisfies
$3A/8\le A-t_1\le W(n)\le A$ by substitution in the table.
For $M>C$ we have $(A+b)g_1/(M-C)<A$ in each row, so that
$A\le W(n)<2A$. In either case $|W(pn)|<p|W(n)|$.

For the eight remaining rows put $r_k=t_{k+1}/t_k$ and $D=(p-1)n$.
Here are the required lower bounds. An entry in the last column
holds for all $k$ from the indicated index onwards.
\[
\begin{array}{c|ccc|c}
\mathrm{CG}& r_0&r_1&r_2&r_k\\\hline
38,39,40,43,44&7/8&5/4&11/8&11/8\ (k\ge2)\\
41,42&2&2&2&2\ (k\ge0)\\
37&1&4/3&7/5&31/20\ (k\ge3)
\end{array}
\]
The first columns follow by substitution in
$r_k=C(A+b(k+1))H(k)/(|M|(A+bk)(k+1)^3)$.
For a last entry $c$ starting at $k_0$, put $k=k_0+X$.
All coefficients of $C(A+b(k+1))H(k)-c|M|(A+bk)(k+1)^3$
are nonnegative after this substitution.

In the first group the terms are positive. For $n\ge2$ we have
$W(n)\le(8/7)nt_{n-1}$ and
\[
 W(pn)\ge t_{pn-1}\ge (5/4)(11/8)^{D-1}t_{n-1}>
 (8/7)pn\,t_{n-1}.
\]
The strict inequality holds already at $(n,p)=(2,5)$.
Increasing $n$ or $p$ by one increases the exponential factor
by at least $(11/8)^4$ or $(11/8)^2$, respectively, more than
the relative increase of $pn$. For $n=1$ we have
$W(5)/A\ge1+(7/8)(1+(5/4)(1+11/8+(11/8)^2))>5$,
and each subsequent term exceeds $A$.

In the other two groups the signs alternate and the magnitudes
are nondecreasing. Pairing adjacent terms gives
$|W(n)|\le t_{n-1}$ and $|W(pn)|\ge t_{pn-1}-t_{pn-2}$.
For rows 41 and 42 the latter is at least $2^{D-1}t_{n-1}>pt_{n-1}$.
For row 37 it is at least $(11/31)t_{pn-1}$. If $n\ge2$, then
\[
 (11/31)t_{pn-1}/t_{n-1}\ge
 (11/31)(4/3)(7/5)(31/20)^{D-2}>p.
\]
For $n=1$, $p\ge11$ the same estimate holds with exponent
$p-4$, since $r_0=1$. The strict inequalities hold at $(2,5)$
and $(1,11)$ respectively and persist by the same ratio argument.
Finally for row 37 the recurrence gives $2A<W(5)<3A$ and
$5A<W(7)<6A$. This proves nonvanishing in all cases.

In the regular case Proposition~\ref{prop:exact} gives
$v_p([X^i]u)\ge\mathcal W_p(i+2)-2\ge\lfloor i/2\rfloor$
for $i\ge1$, using $\mathcal W_p(j)\ge 3j/4$.
At the branch this is Theorem~\ref{thm:algbranch}. Therefore
Corollary~\ref{cor:b11precision} applies on both loci.
Since $u(1)\ne0$, the minimum $s_*$ of the coefficient valuations
is at most $r$. Let $d_*$ be the largest index attaining the
minimum. Then $d_*\le2s_*+1$. Both integers can be read off
modulo $p^{r+1}$ with the precision prescribed by
Corollary~\ref{cor:b11precision}.

For completeness we give the preparation argument in this case.
Modulo $p$, write $u/p^{s_*}$ as a nonzero constant times a
monic polynomial of degree $d_*$. Lift this factorization to
$U P$ with $U$ a restricted series reducing to that constant
and $P$ monic of the same degree. Indeed if the error is divisible
by $p^a$, reduce the error divided by $p^a$ modulo $p$, a
polynomial. Divide it by $\bar P$ with remainder. Add $p^a$
times a lift of the quotient to $U$, and $p^a$ times a lift
of the remainder divided by $\bar U$ to $P$. The error is now
divisible by $p^{a+1}$ and the limits exist in the coefficient
norm. The roots $\rho_j$ of $P$ are integral, and $U(n)$ is
always a unit. This proves the formula. The density exists because
the condition is a union of classes modulo $p^k$ by evaluation
of $P$. One summand must reach $k/d_*$ when $d_*>0$. For
each root all such integers lie in at most one class modulo
$p^{\lceil k/d_*\rceil}$ by the ultrametric inequality. This
gives the claimed bound.
\end{proof}

\subsection{An endpoint criterion for arbitrary analytic tests}\label{sec:duality}

The integral estimates above have a more general counterpart. We
give it for linear functionals, so that it applies to combinations of
arguments and jets. This will also allow both arguments of the
fourth column to move. Here a single right inverse handles the regular
and the branch discs. In particular no division at the moving point
is needed.

Over a finite extension $K/\Q_p$, take a unit $a$, put $z=x/a-1$,
and let $\mathcal A_a$ be the algebra of analytic functions on
$|z|<1$, with the Gauss norms $\|\ \|_c$ on $|z|\le p^{-c}$ for
$c>0$. For a linear functional $Z$ on this space, continuity means
$|Z(y)|\le p^B\|y\|_{2c}$ for some $B,c$, $c>0$. Indeed these
nested norms define its topology, and the absolute values of
scalars in $K$ have bounded successive ratios. One may always
decrease $c$. In this subsection a right inverse is a continuous
linear map $\mathcal I$ with $L\mathcal I=1$.

\begin{theorem}[Endpoint criterion]\label{th:dual12}
Let $L=P(\theta)-CxH(\theta)$ with $P,H\in K[X]$, $C\ne0$,
$P(0)=0$ and $P(n+1)H(n)\ne0$ for $n\ge0$.
Assume a right inverse exists on $\mathcal A_a$.
Set $g_0=1$ and $P(n+1)g_{n+1}=CH(n)g_n$.
For a continuous $Z$ the following are equivalent.
\begin{enumerate}
\item $Z$ vanishes on all solutions of $Ly=0$ in $\mathcal A_a$.
\item There is a series $Q(X)=\sum_{j\ge0}q_j\binom Xj$
with $v_p(q_j)\ge c'j-B'$ for some $c'>0,B'$ such that
\[
 Z((x/a)^n)=P(n)Q(n)-Ca H(n)Q(n+1)\qquad(n\ge0).
\]
\item For such a $Q$ the sums satisfy
\[
 \sum_{m=0}^{n-1}g_m a^m Z((x/a)^m)=-P(n)g_n a^n Q(n)
 \qquad(n\ge1).
\]
\end{enumerate}
The function $Q$ is unique, $q_j=Z(\mathcal I z^j)$ and
$Q(0)=Z(y)$ for \emph{any} solution of $Ly=1$.
If $\|\mathcal I r\|_{2c}\le p^{D(c)}\|r\|_c$,
one may take $c'=c$, $B'=B+D(c)$.
\end{theorem}

\begin{proof}
If (1) holds then $Z(y)=Z(\mathcal I Ly)$, since
$L(y-\mathcal I Ly)=0$. The continuous functional
$\Lambda=Z\mathcal I$ has moments $q_j=\Lambda(z^j)$ of the
asserted growth by continuity, with the displayed constants in
the bounded case. Expand $(1+z)^n$ to obtain
$\Lambda((x/a)^n)=Q(n)$. Applying $\Lambda$ to
$L((x/a)^n)$ now gives (2). Conversely any such sequence $q_j$
defines $\Lambda(\sum r_jz^j)=\sum r_jq_j$ by absolute convergence
in the nonarchimedean sense. For instance its norm is bounded by
$p^{B'}$ for the norm $\|\ \|_{c'/2}$. By (2) the continuous
functionals $Z,\Lambda L$ agree on polynomials, which are dense by
Taylor expansion. This gives (1), and surjectivity gives
$\Lambda=Z\mathcal I$ independently of the right inverse.
In particular $\Lambda(1)=Z(y)$ for $Ly=1$.
Multiplication by $g_n a^n$ and telescoping gives (3).
Subtraction of adjacent partial sums (including the empty sum)
recovers (2). Already (3) determines $Q$ on a dense set in $\Z_p$,
and finite differences at zero determine its binomial coefficients.
\end{proof}

\begin{lemma}[Explicit inverse on both discs]\label{lem:inverse12}
For the four levels, $P=X^3$, $p\ge5$, take $a$ either the
Teichm\"uller lift of a regular nonzero residue, or $a=1/C$.
The hypotheses on $\mathcal I$ in Theorem~\ref{th:dual12} hold.
The dimensions of the two solution spaces are respectively three
and two. Put
\[
 I(t)=\max(0,\sup_{j\ge1}(v_p(j)-jt)),\quad
 N(c)=\min\{k\ge0:p^k c>1/(p-1)\},
\]
\[
 H_c=\sup_{m\ge0}\{2\lfloor\log_p(24(m+1))\rfloor-cm/2\}.
\]
One can use
\[
 D(c)=
 \begin{cases}
 6N(c)+I(c)&\text{at a regular residue},\\
 6H_c+3c+I(c/2)&\text{at the branch}.
 \end{cases}
\]
All suprema admit finite evaluation by the logarithmic bounds.
\end{lemma}
\begin{proof}
For a system in coordinate $v$, a primitive with zero constant
loses at most $I(t)$ in passing from radius $p^{-t}$ to $p^{-2t}$.
Indeed $v^{j-1}$ goes to $v^j/j$ with norm ratio
$p^{v_p(j)-(j+1)t}$. We apply this to variation of constants.

At a regular residue denote the jet matrix normalized to identity
at $a$ by $Y_a$. Locally it and its inverse have coefficients in
degree $j$ of norm at most $p^{v_p(j!)}$, by repeated
differentiation of the system and its dual, whose coefficients
are integral power series in $z$. For larger radii use
\[
 Y_a(x)=F(x,x^p)Y_{a^p}(x^p)F(a,a^p)^{-1}.
\]
On small discs this follows from \eqref{eq:horizontal} and the
initial value. The entries of $F(x,x^p)$ have norm at most one
on the open disc by the integral division. Its determinant is
$p^3\delta^3$ by \eqref{eq:cmform} (apply the same cusp argument
on the base to $x\mapsto x^p$), with $\delta$ and its inverse
of norm one. Thus each inverse matrix costs at most three.
The valuation of $(x/a)^p-1$ is at least
$\min(pc,1+c)$ when $v_p(z)\ge c$. After $N(c)$ steps the small
disc bound is one. Iterating gives analytic matrices on the
specified closed disc with both norms at most $p^{3N(c)}$.
Uniqueness at the centre gives compatibility for all radii.
With $e_3=(0,0,1)^{\mathsf t}$ the required jet is
\[
 Y_a(x)\int_0^z Y_a(x(v))^{-1}e_3
       \frac{r(x(v))}{(1+v)R(x(v))}\,dv,\qquad x(v)=a(1+v).
\]
This proves the first bound and gives three independent solutions.

At the branch use $z=-T^2$, $\delta=T\theta$ and
$d_0=\alpha(1-\alpha)$. Direct expansion gives
\[
 T Ly=\delta^3y-d_0(1-T^2)\delta y-\tfrac12d_0T(1-T^2)y.
\]
In the jets for $\delta$, let $Y$ consist of the columns for
$u_0^2,u_0u_1,u_1^2$. The determinant is $2(-1/2)^3=-1/4$
by the Wronskian. Each coefficient of $T^m$ in $u_i$ has
valuation at least $-2\lfloor\log_p(24(m+1))\rfloor$. Pair each
of the two numerator factorials with one denominator factorial.
For a given $p^k$ their counts differ by at most one since each
is a count of a single residue class in an interval of the same
length. No numerator or denominator after clearing the fixed
denominators exceeds $24(m+1)$. Thus on $|T|\le p^{-c/2}$ one
has $\|Y\|\le p^{2H_c+c}$, allowing $c/2$ for each derivative,
and $\|Y^{-1}\|\le p^{4H_c+2c}$ by minors. Use the jet
\[
 Y(T)\int_0^T Y(v)^{-1}e_3
        \frac{-2v}{1-v^2}\,r((1-v^2)/C)\,dv .
\]
Its first entry is even by uniqueness with zero initial jet,
since reflection changes sign on both sides of the equation for
$T Ly$. It descends to an analytic solution in $z$. The even
part of the homogeneous space consists precisely of the two
columns for $u_0^2,u_1^2$. This proves the remaining assertions.
\end{proof}

\subsection{Two arbitrary lifts, including fractional depth}
Take units $f,g$ in a finite extension with $\bar g=\bar f^p$
and $R(f)R(g)\ne0$. At a regular residue define
\[
 F^\natural(f,g)=F(f,f^p)T_A(f^p,g),\qquad
 T_A(v,u)=Y_a(v)Y_a(u)^{-1},
\]
where $a$ is the Teichm\"uller lift of $\bar g$. This transports
from the second argument to the first. At branch reduction choose
$T^2=R(f), S^2=R(g)$ and take $F^\natural(f,g)=F^*(T,S)$,
with $a=1/C$. Both sheets are part of the data. Write
$\mathbf Z_n(x)=(\sum_{j<n}j^i g_jx^j)_{0\le i\le2}$,
with $j^0=1$. Here is one form of transfer without CM.

\begin{theorem}[Transfer on open discs]\label{th:open12}
Let $p\ge5$ and use the four levels. For any row $\lambda_0$
over the field and $\lambda_1=\lambda_0 F^\natural(f,g)$,
a unique locally analytic function $u$ on $\Z_p$ satisfies
\[
 \lambda_0\mathbf Z_{pn}(f)-\lambda_1\mathbf Z_n(g)
             =p^3 n^3 g_n g^n u(n)\quad(n\ge1).
\]
Choose
\[
 \begin{aligned}
 0<2c&<\min\{3/4,v_p(f^p/a-1),v_p(g/a-1)\},\\
 p^B&\ge\max\big\{1,\|\lambda_0\|,\max_{0\le i\le2}
                        p^{2ic}|(\lambda_1)_i|\big\},
 \end{aligned}
\]
where the row norm is the largest entry norm. Then
\[
 u(X)=\sum_{j\ge0}u_j\binom{X-1}j,\qquad
 v_p(u_j)\ge cj-B-D(c)-3 .
\]
For integral CM weights $(A,b,0)$ at $f=w,\ g=\sigma w$,
with $T,S=T_*,\sigma T_*$ at branch reduction, one can take
$B=0$, and $\lambda_1=\gamma(\sigma A,\sigma b,0)$ with
$\gamma$ as in \eqref{eq:branchend}, at \emph{every} finite
depth $v_p(R(w))\ge0$. At regular supersingular residues
\[
 F^\natural(f,g)F^\natural(g,f)=\epsilon_2p^2 I_3 .
\]
\end{theorem}

\begin{proof}
We first extend the regular correspondence argument. Both
fundamental matrices exist on the open discs by
Lemma~\ref{lem:inverse12}. Multiplying $F(f,f^p)$ on the left
by the inverse source matrix and on the right by the target
matrix at $f^p$ gives a constant, by \eqref{eq:horizontal}.
Consequently $F^\natural$ is horizontal in both variables. It
agrees with the original division whenever $f^p/g\in1+p\mathcal O$.
In fact fix $f$ and vary $g$ in the closed ball about $f^p$ of
radius $|p|$. Division is analytic there and the target equation
and its initial value determine it. With the analytic root
$\delta^2=R(g)/R(f)$ reducing to $R(\bar f)^{(p-1)/2}$ the same
transport statement holds for $U^\natural$ in the $B(x)$ frame.
This root exists by binomial expansion about the Teichm\"uller
centres. Its value for $g=\sigma f$ is
$\sigma(\sqrt{R(f)})/\sqrt{R(f)}$. The similitude and determinant
persist since transport in that frame preserves the form and
has determinant one. The product in \eqref{eq:ssprod} is constant
in $g$ and changes by conjugation in $f$ on the open discs.
Its scalar value at the two centres therefore suffices.

Use the cyclic correspondence of Section~\ref{sec:cmtransport},
retaining the unramified chart about the residue of $P$ and the
cusp. Only the evaluation point needs ramified coefficients. Now
take the lift $t\mapsto t^p$ for $t=x_1$. Let $P'$ be its image
on the conjugate chart, so $x_1(P')=w^p$ and
$x_2(P')\equiv x_2(P)^p\bmod p$. By the cusp calculation,
\[
 M(P)U^\natural(w,x_1(P'))=U^\natural(w,x_2(P'))M^\sigma(P').
\]
Here the superscript denotes the correspondence on the conjugate
chart, with the same rational formula. For any other point $P''$
in that target disc the differential equation for $M$ gives
\[
 M^\sigma(P')T_B(x_1(P'),x_1(P''))
     =T_B(x_2(P'),x_2(P''))M^\sigma(P''),
\]
where $T_B$ denotes transport in the trace-free frame. To see
this, conjugate $M^\sigma$ by the two fundamental matrices.
Its derivative is zero in the \'etale parameter, hence it is
constant on the open disc. Multiplying the previous equation on
the right by the first transport therefore permits $P''=\sigma P$.
This proves \eqref{eq:cmcommute} with the continued matrix.
The diagonalization still works in characteristic zero since
$\sigma(\kappa)=\kappa^{\varepsilon}$ for either action of $\sigma$
on the quadratic field. This yields the asserted regular row.
For the branch row the proof through \eqref{eq:branchrow} only
uses $v_p(R(w))>0$. In particular $\sigma$ need not be uniquely
determined by its residual action.

For the analytic step set
\[
 D_i(X)=\Phi(X)\sum_{r<p}(pX+r)^i A_r(pX) f^r,\qquad
 \mathbf D=(D_0,D_1,D_2)^{\mathsf t},
\]
\[
 Z(y)=\lambda_0(\mathbf D(\theta)y)(f^p)-\lambda_1 J_y(g).
\]
The norm of $\theta=(1+z)d/dz$ is at most $p^{2c}$ on the
disc of exponent $2c$. Each coefficient in degree $j$ of
$D_i$ has valuation at least $3j/4$, by
Lemma~\ref{lem:newton} and the unit denominators in $pX$.
Thus the first functional has norm at most $\|\lambda_0\|$,
while evaluation of derivative $i$ in the second costs at most
$p^{2ic}$. This gives the claimed bound for $Z$. In the CM case
$\lambda_1$ has norm at most $p^{-1}$ and its last entry is zero.
Since $2c<1$, the maximum for $p^B$ is then one.

On a regular disc let $Ly=0$. Pairing the division at $f^p$
with $y$ gives
\[
 (\mathbf D(\theta)y)(f^p)=F(f,f^p)J_y(f^p)
                              =F^\natural(f,g)J_y(g).
\]
Indeed a polynomial multiple in the image of $K_{f^p}$ pairs
to zero by the equation, and monomial division is integral and
degree nonincreasing, so the operator norm estimate permits the
limit. For a branch disc use the two even solutions in the proof
of \eqref{eq:tester}. The argument there, before translation to
$a_*$, pairs at $g_0=x(T^p)$. The ratio $f^p/g_0$ always belongs
to $1+p\mathcal O$, by expansion of $(1-T^2)^p$. Hence the one
translation from $g_0$ to $f^p$ is valid. On the matrix side one
can change $T^p$ to $S$ since $\mathcal V(S)^{-1}J_y(g)$ is
constant. This proves the same identity for every solution on
the branch $x$-disc. No translation by the possibly shallow
ratio $g/a$ as an exponential in $\theta$ has been made.

Now $Z$ kills the homogeneous space, and
$g_m a^m Z((x/a)^m)$ is the difference between the weighted
block of length $p$ starting at $pm$ and the weighted term of
index $m$. Apply Theorem~\ref{th:dual12} and set
\[
 u(X)=-p^{-3}(a/g)^X Q(X),\qquad
 (a/g)^X=\sum_{k\ge0}(a/g-1)^k\binom Xk .
\]
In products of binomial polynomials the coefficients are integers
by finite differences and the degree is at most the sum of the
degrees. The displayed coefficient bound follows first in the
basis $\binom Xj$, then in $\binom{X-1}j$ by Pascal's identity.
The products converge since the valuations grow at least
linearly in the sum of the indices. On $X=i+p^hY$ for an integer
$i$ the Gauss norm of $\binom{X-1}j$ is at most
$p^{j/(p^h(p-1))}$. Indeed the numerator accounts for at least
$\lfloor j/p^k\rfloor$ factors of $p$ at each $1\le k\le h$
by counting consecutive translates, and
$\sum_{k>h}\lfloor j/p^k\rfloor\le j/(p^h(p-1))$.
Taking $1/(p^h(p-1))<c$ proves local analyticity.
This is the sufficient direction of the classical Mahler
coefficient criterion of Amice, cf.~\cite[Section~4]{Mahler}.
Uniqueness
follows by continuity.
\end{proof}

\paragraph{Finite precision.}
For an integer $s\ge0$ take $J\ge1$ with $cJ\ge s+B+D(c)+3$.
The values $u(1),\ldots,u(J)$ determine all values modulo
$p^s\mathcal O$, since $u_j=\Delta^j u(1)$ for the forward
difference and the tail is zero at that precision. In particular
they decide membership in $p^s\mathcal O$ for every cutoff.
Testing constancy modulo $p\mathcal O$ uses $s=1$ and differences
of those same values. Thus the criterion requires no evaluation
of the analytic right inverse for a known CM row. The uniform
integral claims of Theorems~\ref{thm:regularcm} and
\ref{thm:algbranch} use their stronger hypotheses.

\subsection{Two sharpness examples at level three}\label{sec:sharpcounter}

The distinction between the ideal $(5)$ and the maximal ideal
in a ramified extension is essential. We give one example where
the slope really survives modulo $(5)$ and a second where even
the third power fails. Both have $N=3$, $p=5$, $w=1/M$, $A=1$
and the exact CM weight $b=1/e$. Write $d=v_5(M-108)$,
$S_n=W(n)$ and take $\gamma$ as in Section~\ref{sec:branch},
whose definition also makes sense at positive fractional depth.

For the first example put
\[
 M=48168+15120\sqrt{10},\qquad
 b=\frac{M}{18648}+\frac{1641}{259}.
\]
In this case
\begin{align*}
 x_5&=-247/1458-7\sqrt{10}/729,\qquad
 y_5=(66+6\sqrt{10})/37,\\
 x_5+3y_5&=279545/53946+12863\sqrt{10}/26973 .
\end{align*}
Thus $x_5$ is a unit, $d=1$ and $v_5(x_5+3y_5)=1/2$.
By \eqref{eq:fiveslope}, $v_5(u(2)-u(1))=1/2$ for every lift
of Frobenius. The values of $u$ are integral, but their reduction
modulo $5\mathcal O$ is nonconstant.

For the second example take $M=108+z$, where
\begin{gather*}
 z^3-75375360z^2-10099391040z-881017378560=0,\\
 b=\frac{665z^2}{8720305301664}
      -\frac{16003531z}{2784260952}+\frac{7844650}{1998999}.
\end{gather*}
The polynomial is Eisenstein at five, so $d=v_5(z)=1/3$
and $v_5(b)=1/3$. Reducing after each multiplication in the basis
$1,z,z^2$ gives
\[
 \begin{array}{c|ccccc}
 n&1&2&3&4&5\\\hline
 S_n\bmod 25&1&15+15z^2&0&0&0 .
 \end{array}
\]
Indeed in this computation $z^3\equiv10z^2+15z+10\bmod25$ and
one adds $(1+kb)g_k/(108+z)^k$ at step $k+1$.
Consequently $v_5(S_5-\gamma\sigma(S_1))=1$ since $S_1=1$ and
$v_5(\gamma)=1$. Here $g_1=12$ is a unit. This disproves the
unrestricted extension of the integral assertion to every $d>0$.

We include the exact CM certificates for both examples. We use the
modular equation and tangent calculation proved independently in
Section~\ref{sec:catalogue}, specifically \eqref{eq:tangent}.
That argument only requires an algebraic $M$ away from the three
marked values and a simple nonreal slope, since the steps consist
of differentiation on a complex graph. For the first and second
examples take $m_0=13,37$ respectively and use
\begin{align*}
 f_{13}(X)&=X^2-96336X+34012224,\\
 f_{37}(X)&=X^3-75375684X^2+6181721712X-669462604992 .
\end{align*}
Work in $\mathbb Q[M]/(f_{m_0}(M))$. If
$\mathcal P(X,Y)=\sum c_{ij} X^i Y^j$ is the modular equation, form
\[
 \mathcal T_d(v)=\sum_{r=0}^d v^r
 \sum_{\substack{i\ge d-r\\ j\ge r}}
 c_{ij}\binom{i}{d-r}\binom jr M^{i+j-d},\qquad 0\le d\le3 .
\]
In both rows $\mathcal T_0=\mathcal T_1=0$. Writing $h=[v^2]\mathcal T_2$, the other
checks are
\[
\begin{array}{c|c|c|c}
 m_0&h\bmod101&\mathcal T_2/h&\mathbb Q(\tau)\\\hline
 13&71+19M&v^2+14v/13+1&\mathbb Q(\sqrt{-30})\\
 37&75+52M+40M^2&v^2+26v/37+1&\mathbb Q(\sqrt{-3})
\end{array}
\]
and, in each row,
\[
 \left(1+b+\frac{54b}{M-108}\right)v(v-1)\mathcal T_2'(v)
       +2Mb\mathcal T_3(v)\equiv0\pmod{\mathcal T_2(v)} .
\]
For reproducibility the entries use the Newton reconstruction of
Section~\ref{sec:catalogue} through $m_0^2+m_0$ in $qX(q)$.
Reduce every power of $M$ by $f_{m_0}$ in the displayed sum.
For the last check clear $M-108$ and successively replace $v^2$
by $-14v/13-1$ or $-26v/37-1$. Both the constant and linear
coefficients vanish. The check modulo $101$ only witnesses
$h\ne0$. The other identities use rational arithmetic. The two
discriminants of the tangent quadratics are negative, with the
indicated square classes. Thus the simple-tangent argument proves
complex multiplication and the last identity gives $be=1$.
Neither of these examples depends on an approximate period.

\section{A fourth column of the digit matrix}\label{sec:ext}
To recover $u_p(0)$ we keep the right side of an inhomogeneous
equation. The row indices of a jet start at zero.

\subsection{An inhomogeneous equation}
For $N=1,2,3,4$ in that order put
\[
 (C,\alpha)=(1728,1/6),(256,1/4),(108,1/3),(64,1/2),\quad
 R(x)=1-Cx,\quad \theta=x\,d/dx ,
\]
\[
 H(X)=(X+1/2)(X+\alpha)(X+1-\alpha)
     =X^3+\sum_{j=0}^2 H_jX^j,\qquad L=\theta^3-CxH(\theta).
\]
For $Ly=r$ with $r$ constant write $J_y=(y,\theta y,\theta^2y)^{\mathsf t}$.
Then
\[
 \theta\binom{J_y}r=\mathcal A(x)\binom{J_y}r,\qquad
 \mathcal A(x)=
 \begin{pmatrix}
 0&1&0&0\\0&0&1&0\\
 CxH_0/R&CxH_1/R&CxH_2/R&1/R\\0&0&0&0
 \end{pmatrix}.
\]
With $K_gQ=X^3Q(X)-CgH(X)Q(X+1)$ and any polynomial $Q$ we have
\begin{equation}\label{eq:kpair}
 ((K_gQ)(\theta)y)(g)=(Q(\theta)Ly)(g)=Q(0)r .
\end{equation}
In the first expression the coefficient $g$ is fixed. The equality
uses $Q(\theta)x=xQ(\theta+1)$ before evaluating at $x=g$.

Let $f,g$ be the long and short arguments, $f^p=g\lambda$,
$\lambda\in1+p\mathcal O$, with $R(g)$ a unit in the integral
coefficient ring. We use the interpolation $\Phi_N(n)=g_{pn}/g_n$
from Lemma~\ref{lem:block} and put
\begin{align*}
 A_j(Y)&=\prod_{k=0}^{j-1}\frac{CH(Y+k)}{(Y+k+1)^3},\\
 \mathcal C_i(X)&=\Phi_N(X)\lambda^X
      \sum_{j=0}^{p-1}(pX+j)^i A_j(pX) f^j,\qquad 0\le i\le3 .
\end{align*}
For $i=0,1,2$ divide as in Section~\ref{sec:digit},
\[
 \mathcal C_i(X)=\sum_{k=0}^2 F_{ik}X^k+K_g Q_i,\qquad
 B=(Q_0(0),Q_1(0),Q_2(0))^{\mathsf t},\quad
 \mathcal F=\begin{pmatrix} F&B\\0&p^3\end{pmatrix}.
\]
The division fixes all three additive constants in $B$.
\begin{lemma}\label{lem:inh}
For a derivation $\nabla$ of the arguments,
\begin{equation}\label{eq:hor4}
 \nabla\mathcal F=(\nabla\log f)\mathcal A(f)\mathcal F
                -(\nabla\log g)\mathcal F\mathcal A(g).
\end{equation}
At a simultaneous cusp with $\lambda(0)=1$ the initial data are
\[
 F(0)=\operatorname{diag}(1,p,p^2),\quad
 B(0)=(\phi_N,0,0)^{\mathsf t},\quad
 \phi_N=b_3\begin{cases}186&N=1,\\360/(N(N+1))&N>1,\end{cases}
\]
where $b_3$ is independent of $N$.
\end{lemma}
\begin{proof}
For $P=\sum_{k<3}d_kX^k+K_g Q$ let $[P]=(d_0,d_1,d_2,Q(0))$.
Differentiation of the two terms in $K_g$ gives
\[
 (\nabla+X\nabla\log g)K_gQ=K_g((\nabla+X\nabla\log g)Q).
\]
Also $X^3= Cg\sum_{k<3}H_kX^k/R(g)+K_g(1/R(g))$.
Consequently
\[
 [(\nabla+X\nabla\log g)P]=\nabla[P]+(\nabla\log g)[P]\mathcal A(g).
\]
The digit satisfies $(\nabla+X\nabla\log g)\mathcal C_i
=(\nabla\log f)\mathcal C_{i+1}$. The last step uses
\[
 R(f)\mathcal C_3-Cf\sum_{i<3}H_i\mathcal C_i
            =p^3K_g(\Phi_N\lambda^X).
\]
This follows by cancellation of successive summands using the
recursion for $A_j$ and $\Phi_N(n)=g_{pn}/g_n$ at the two ends.
The bracket of the right side is $(0,0,0,p^3)$. This proves
\eqref{eq:hor4}, including the fourth column.

At the cusp $K_0Q=X^3Q$ and $\mathcal C_i=(pX)^i\Phi_N(X)$.
If $P_p$ denotes the odd interpolating logarithm called $B(X)$
in Lemma~\ref{lem:block}, put $b_3=[X^3]P_p$.
For $g_n=\prod_d((dn)!)^{\epsilon_d}$ balance kills the linear
term in $\log\Phi_N=\sum_d\epsilon_dP_p(dX)$. Therefore
\[
 [X^3]\Phi_N=b_3\sum_d\epsilon_d d^3
 =b_3\begin{cases}216-27-3&N=1,\\64-4&N=2,\\8+27-5&N=3,\\24-6&N=4.\end{cases}
\]
The last three answers are $60b_3,30b_3,18b_3$, as required.
\end{proof}

\subsection{Reading the column at a branch reduction}
Let $w\ne0$, $R(w)\ne0$, and use the target $g=\sigma w$
for a lift of residue Frobenius $\sigma$. Write $\gamma$ for the
multiplier in the CM row of Sections~\ref{sec:cmtransport}--\ref{sec:branch}.
Thus $(A,b,0)F=\gamma(\sigma A,\sigma b,0)$ in the continued
matrix. This includes the five rational rows with $\gamma=p$.
We assume regular reduction with convergent division as above,
or $v_p(R(w))\ge1$.

\begin{proposition}\label{prop:b}
In the frame $J_y$, with continuation as described below,
\[
                   (A,b,0)B=-p^3u_p(0).
\]
For conjugate data the normalization is
$S_{pn}-\gamma\sigma S_n=p^3n^3g_n(\sigma w)^n u_p(n)$.
\end{proposition}
\begin{proof}
At regular reduction $Q=AQ_0+bQ_1$ is the quotient for the
weighted digit minus $\gamma(\sigma A+\sigma b X)$.
Summing $K_gQ$ gives the upper endpoint with a minus sign. Hence
$-p^3u_p(X)=Q(X)$.

At branch reduction set $x=(1-T^2)/C$, $a_*=1/C$ and
$\delta=T\theta=-(1-T^2)(d/dT)/2$. Write $d_0=\alpha(1-\alpha)$.
As $\delta T=-(1-T^2)/2$ and $\delta^2T=T\delta T$,
\begin{align*}
 \delta^3 y&=T^3\theta^3y+3T(\delta T)\theta^2y+(\delta^2T)\theta y,\\
 T Ly&=\delta^3 y-d_0(1-T^2)\delta y-
                  \tfrac12 d_0 T(1-T^2)y .
\end{align*}
The first three jets in $\delta$ are regular at $T=0$.
The homogeneous fundamental matrix on the open unit disc is the
symmetric square in Section~\ref{sec:branch}. Its determinant is constant
and nonzero. Variation of constants gives an analytic particular
solution for $r=1$ on the same disc. Integration of a power series
loses at most $v_p(j+1)$ in going from degree $j$ to $j+1$, so the
radius is preserved. Averaging at $T$ and $-T$ gives an even
particular solution $y$ analytic in $x-a_*$. Along with the three
homogeneous solutions this gives a fundamental matrix for the
four-dimensional system.

Use independent variables $T,S$ for the two jets. On the annulus
$0<v_p(T)<1/(8p)$, $S=T^p+pZ$, $|Z|\le1$, the same division
bounds hold for $Q_i(0)$ as for the remainder. The loss in degree
$j$ is at most $2pv_p(T)(j-2)_+$, against a gain of $j/2$.
Between the two fundamental matrices \eqref{eq:hor4} has zero
partial derivatives. Laurent expansion in $T$ and ordinary
expansion in $Z$ give one constant matrix. This extends $\mathcal F$
in regular jets to the product of open discs. Passing back to
$\theta$ may introduce poles only at $T=0$ or $S=0$.

By \eqref{eq:kpair}, the first three entries of
$\mathcal F\binom{J_y(g)}{1}$ are $(\mathcal C_i(\theta)y)(g)$.
To see this termwise on the annulus, first reduce each monomial and
then sum. On closed subdiscs $\binom\theta j y(g)=g^jy^{(j)}(g)/j!$
is bounded by $C_\rho\rho^{-j}$ with $\rho$ arbitrarily close to
one. This also bounds ordinary powers by the integral change of basis.
The convergence margin just given absorbs that loss.
The transported column is independent of $S$ since $\binom{J_y}1$
is a solution. Set $S=T^p$ on the right. Before division all powers
have positive linear growth in valuation uniformly on closed
subdiscs. The identity thus extends to $T^2=R(w)$, where we
may take $S=\sigma T$ on the left.

Translate the right side to $a_*$ by Taylor's formula
$(c^\theta y)(g)=y(cg)$. Put $\eta=w^p/a_*$ and
$\xi=\sigma w/a_*$. Subtracting the contribution of the CM row
on the left gives
\begin{align*}
 (A,b,0)B&=(Z_*(\theta)y)(a_*),\\
 Z_*(X)&=\Phi_N(X)\eta^X\sum_{j<p}(A+b(pX+j))A_j(pX)w^j\\
       &\hspace{9mm}-\gamma\xi^X(\sigma A+\sigma bX).
\end{align*}
Section~\ref{sec:branch} proves $Z_*=K_{a_*}Q_*$ with a convergent
quotient and $-p^3u_p(X)=\xi^{-X}Q_*(X)$. Thus \eqref{eq:kpair}
at $a_*$ gives $(A,b,0)B=Q_*(0)$, proving the assertion.
\end{proof}
The right side of \eqref{eq:kpair} explains why the two even
homogeneous tests alone cannot decide the present question.

\subsection{The fourth column on the open product}\label{sec:taylor12}
Keep the notation of Theorem~\ref{th:open12}. All matrices below
map target jets to source jets. For a branch disc choose the
regular jet $(y,\delta y,\delta^2y)^{\mathsf t}$ at the centre
and return to $J_y$ off the centre. Use the corresponding
homogeneous transport $T_A$ in these frames, with the chosen
square-root coordinates at both ends.

\begin{proposition}[Evaluation and change of target]\label{prop:four12}
The matrix $\mathcal F$ continues on these products, in the
specified frames, with upper blocks $F^\natural,B^\natural$.
For every row and its function $u$ in Theorem~\ref{th:open12},
\[
 \lambda_0 B^\natural(f,g)=-p^3u(0),\qquad
 v_p(\lambda_0 B^\natural(f,g))\ge -B-D(c).
\]
For two targets $g_1,g_2$ in the same disc and any particular
solution $Ly=1$ there, put
\[
 T_{12}=T_A(g_1,g_2),\qquad
 c_{12}=J_y(g_1)-T_{12}J_y(g_2).
\]
In branch notation a jet here includes its specified sheet. Then
\[
 \mathcal F^\natural(f,g_2)=\mathcal F^\natural(f,g_1)
             \begin{pmatrix}T_{12}&c_{12}\\0&1\end{pmatrix},\qquad
 B^\natural(f,g_2)-B^\natural(f,g_1)=F^\natural(f,g_1)c_{12}.
\]
In the regular case suppose $v=v_p(g_1-g_2)\ge1$ and
$f^p/g_1\in1+p\mathcal O$. The change of $p^{-3}B$ belongs
to $p^{v-1}\mathcal O^3$ in valuation notation. Its pairing
with an integral CM row for $g_1=\sigma f$ has valuation
at least $2v-2$.
\end{proposition}
\begin{proof}
Adjoin the column $(J_y,1)^{\mathsf t}$ to a homogeneous
fundamental matrix with a zero bottom row. By
Lemma~\ref{lem:inverse12} this gives a fundamental matrix
throughout the disc, using regular jets at the branch. Its
values at $g_1,g_2$ in that order, the second inverted, give
the displayed upper triangular transport. Changing $y$ by a
homogeneous solution leaves $c_{12}$ unchanged. It is precisely
the jet at $g_1$ of the particular solution with zero jet at
$g_2$. The transport composition law follows by cancellation of
the middle matrix.

At a regular point multiply $\mathcal F(f,f^p)$ on the right by
the extended transport from $g$ to $f^p$. Conjugation by the
extended fundamental matrices gives a constant in the remaining
source variable by \eqref{eq:hor4}. This gives analytic
continuation and agrees with division on the ball of radius
$|p|$ about $f^p$ by target uniqueness. At branch reduction the
constant matrix construction in Proposition~\ref{prop:b} gives
the same composition rule. Take $y=\mathcal I(1)$ analytic in
$x$ in both cases. Before translating to $a_*$, the pairing
calculation of that proposition gives
\[
 F^\natural(f,g)J_y(g)+B^\natural(f,g)
                    =(\mathbf D(\theta)y)(f^p).
\]
Indeed, for regular reduction first pair at $f^p$ by
\eqref{eq:kpair} and then transport. At the branch use the
translation from $x(T^p)$ to $f^p$ justified in
Theorem~\ref{th:open12}. Multiplying by $\lambda_0$ identifies
the paired column with the functional $Z(y)$ of that proof.
It is $Q(0)$ by Theorem~\ref{th:dual12}, with the stated bound.
The evaluation at zero removes the factor $(a/g)^X$.

For the last claims expand at $g_2$ the particular solution
with zero jet there. In the ordinary coordinate $x-g_2$ the
extended system has integral power series coefficients. The
coefficient of order $j$ costs at most $v_p(j!)$ by repeated
differentiation. In component $i=0,1,2$ the initial order is
at least $3-i$ by the first two companion equations.
Consequently $v_p((c_{12})_i)\ge (3-i)v$. In fact
$jv-v_p(j!)\ge(3-i)v$ for $j\ge3-i$, since $p\ge5$, $v\ge1$,
and $v_p(j!)\le j-3$ for $j\ge4$. Column $i$ of $F(f,g_1)$
is divisible by $p^i$ by Lemma~\ref{lem:column}. Taking the
minimum of $i+(3-i)v-3$ gives $v-1$. For the CM row use
$\lambda_0 F=\gamma(\sigma A,\sigma b,0)$ and $v_p(\gamma)=1$,
giving $1+2v-3=2v-2$.
\end{proof}

For a numerical bound at greater distance, choose $c$ with both
targets in the disc of exponent $2c$ in $z$. The integrals in
Lemma~\ref{lem:inverse12} with lower limit the second target
give $\|c_{12}\|\le p^{D(c)}$ in regular jets, since subtracting
the value of a primitive there has no extra norm cost. Passing
from $\delta$ to $\theta$ at $S_1^2=R(g_1)\ne0$ costs at most
$3v_p(S_1)$ more in valuation by
$\delta^2=S_1^2\theta^2+(\delta S_1)\theta$ on functions.
All these formulas concern the extension $Ly=r$ with constant
$r$ and fourth weight $p^3$. Applying them to a different
realization requires identification of that extension and its
normalization.

\subsection{Moving the intermediate lifts}\label{sec:path13}
The two-target calculation can be iterated without choosing a
preferred lift at intermediate stages. Write $H(x,y)$ for the
four by four horizontal matrix in Proposition~\ref{prop:four12},
and $S(x,x')$ for ordinary transport within a disc in the extended
system $Ly=r$, with $r$ constant. At a branch use the regular frame
and the chosen points on the cover. On returning to the meromorphic
frame, exclude its poles. Thus $S$ has bottom row $(0,0,0,1)$
and upper blocks $T_A,c$ of that proposition.
\begin{proposition}\label{prop:compose13}
Take $x_0,\ldots,x_l$ along consecutive Frobenius residue discs as
in Theorem~\ref{th:open12}, $l\ge1$. Put $F_i=F^\natural(x_i,x_{i+1})$,
$B_i=B^\natural(x_i,x_{i+1})$. The product in increasing order of
$H(x_i,x_{i+1})$ is independent of every intermediate lift, provided
each occurrence is changed on both sides. With an initial row
$\lambda_0$ put $\lambda_{i+1}=\lambda_i F_i$.
Let $u_i$ be the locally analytic functions for these adjacent rows.
The initial row paired with the upper right column of the product is
\[
                  -\sum_{i=0}^{l-1}p^{3(l-i)}u_i(0).
\]
At finite positive cutoff $n$ the exact difference is
\[
\begin{split}
 &\lambda_0\mathbf Z_{p^l n}(x_0)-\lambda_l\mathbf Z_n(x_l)\\
 &\quad=n^3\sum_{i=0}^{l-1}p^{3(l-i)}g_{n_i}x_{i+1}^{n_i}u_i(n_i),
               \qquad n_i=p^{l-i-1}n .
\end{split}
\]
\end{proposition}
\begin{proof}
The fundamental solution of the extended system is obtained by
adjoining the jet of any particular solution with $r=1$ to the
homogeneous basis and adding last row $(0,0,0,1)$. The inverse
exists by the determinant of the homogeneous basis. Its evaluation
at $x$ times its inverse at $x'$ gives $S(x,x')$. Consequently
$S(x,x')S(x',x)=I$. Horizontality in both variables gives
\[
 H(x,y')=H(x,y)S(y,y'),\qquad
 H(y',z)=S(y',y)H(y,z).
\]
Indeed, conjugating by the two fundamental solutions removes both
derivatives in \eqref{eq:hor4}. The two inserted factors cancel.
For the upper right column, the summand using $B_i$ has $F_0$
through $F_{i-1}$ on its left and $l-i-1$ factors $p^3$ on its
right. Apply $\lambda_i B_i=-p^3u_i(0)$, with the minus sign from
the orientation of the upper endpoint. Finally apply
Theorem~\ref{th:open12} at $n_i$ to each adjacent pair. Its lower
term cancels the next upper term because $n_i=pn_{i+1}$. This
proves the finite formula without substituting zero in a factorial
sequence or taking a limit of the cutoffs.
\end{proof}
For example, the two-step upper right column is $F_0B_1+p^3B_0$.
A scalar homogeneous return does not determine this column. If
$v_p((u_i)_j)\ge c_i j-b_i$ in the shifted Mahler basis, then
the displayed finite difference has valuation at least
\[
 3v_p(n)+\min_{0\le i<l}
     \big\{3(l-i)+v_p(g_{n_i})-b_i\big\}.
\]
Indeed each binomial polynomial is integral on $\Z_p$ and the
parameters are units. This estimate keeps any loss from the
transported rows.

\subsection{Direct division at a ramified regular lift}
The following estimate extends V.~Men\dj{}u\v{s}i\'c's calculation
at level three to the four factorial ratios. It
allows a direct computation of the fourth column in the original
basis without choosing an unramified point of the disc.

\begin{proposition}[A precision bound for the raw digit]\label{p:direct17}
For one of the four levels, $p\ge5$, take units $f,g$ in the ring
of integers $\mathcal O$ of a finite extension of $\Q_p$. Suppose
$R(g)$ is a unit and
\[
 \rho=v_p(f^p/g-1)>1/(p-1),\qquad
 \gamma=\min\{1,\rho\}-1/(p-1)>0 .
\]
With the notation of Section~\ref{sec:ext}, the coefficients of
$\mathcal C_i$ for $i=0,1,2$ satisfy
$v_p([X^j]\mathcal C_i)\ge\gamma j$. The integral division by
$K_g$ gives exactly $F^\natural(f,g)$ and $B^\natural(f,g)$.

For an integer $H\ge1$ put $d=\lfloor H/\gamma\rfloor$.
Given $g$ modulo $p^H$, it suffices to know each digit at
$0,1,\ldots,d$ modulo $p^{H+v_p(d!)}$ to recover these two
blocks modulo $p^H$. In particular degree $3H$ suffices for
$p\ge7$ and $\rho\ge1/2$.
\end{proposition}
\begin{proof}
The factorial interpolation has coefficient bounds
$j(1-1/(p-1))$ by Lemma~\ref{lem:newton}. The remaining finite
factor apart from $\lambda^X$, where $\lambda=f^p/g$, has bounds
$j$ because the denominators have unit constant term in $pX$.
For $\lambda\ne1$, the logarithm has valuation exactly $\rho$.
Indeed for $k\ge2$ the $k$th term of its series has valuation
$k\rho-v_p(k)>\rho$ since $v_p(k)\le(k-1)/(p-1)$.
Thus $[X^j]\lambda^X$ has valuation $j\rho-v_p(j!)\ge\gamma j$.
For $\lambda=1$ the same lower bound is immediate. Multiplication
preserves the common linear bound by convolution. The division
of Section~\ref{sec:digit} now converges with integral coefficients
because its leading pivot $R(g)$ is a unit.

For equality with the continued blocks, fix $f$ and choose a rational
$\rho'$ strictly between $1/(p-1)$ and $\min\{1,\rho\}$.
Vary the target $g'$ on $v_p(g'-f^p)\ge\rho'$. On this closed
ball $g'$ and $R(g')$ have analytic inverses of norm one. The
same bounds in the coefficient norm with $\rho'$ in place of
$\rho$ give uniform convergence of the digit, its quotient and
its remainder. The two resulting blocks are therefore analytic
in $g'$. They agree with the continued blocks on the smaller ball
$v_p(g'-f^p)\ge1$ by Theorem~\ref{th:open12} and
Proposition~\ref{prop:four12}. The identity principle gives
equality at $g$.

Finally reduce the entire restricted series modulo the monic
polynomial $\prod_{a=0}^d(X-a)$. For polynomials the remainder
map has norm at most one, hence it extends continuously to our
series. The terms of degree greater than $d$ have coefficient
valuation greater than $H$. Consequently the remainder agrees
modulo $p^H$ with the original digit, and it interpolates the
exact samples at the nodes. The Lagrange denominator at $a$
is $(-1)^{d-a}a!(d-a)!$, of valuation at most $v_p(d!)$.
This gives the asserted sample precision. Division of the
interpolating polynomial by $K_g$ uses only integral operations
and the inverse of a unit, so the conclusion follows. For the
last assertion $\gamma\ge1/2-1/6=1/3$.
\end{proof}

The precision in Proposition~\ref{p:direct17} refers to samples
after any factorial divisions. The estimate controls the two
blocks before division by $p^3$. To recover $p^{-3}B^\natural$
to $H$ digits one can replace $H$ by $H+3$. No lower bound of
three on the valuation of the unscaled column is needed for the
algorithm. At branch reduction the pivot is a nonunit and the
argument above does not apply.

\section{A relative calculation on the regular open}\label{sec:relative}
We isolate what the fourth column determines without a choice of
motivic class. This gives a comparison for an explicit connection
and its relative de Rham complex, including the supersingular discs.
It also specifies the boundary datum needed in a geometric application.

Let $K/\Q_p$ be finite unramified. On the reduction of
$xR(x)\ne0$ let $E$ be the trivial rank three bundle in the jet frame
with $\nabla=d-A(x)d\log x$, where $A$ is the top left block of
$\mathcal A$. Set $\omega=(0,0,1)^{\mathsf t}d\log x/R(x)$.
Use the dagger algebra of functions analytic on some
\[
 \Omega_\delta=\{|x|,|1/x|,|1/R(x)|\le p^\delta\},\qquad \delta>0
\]
with restriction to smaller $\delta$. Write $g=x^p l(x)$ where
$l-1$ has norm at most $p^{-1}$ on the unit domain and $l$ lies in
the dagger algebra. The bound here is the supremum norm over
geometric points of the unit domain. Such a lift can be adapted to any regular unit
$w\in K$ by taking $l=\sigma(w)/w^p$. Coefficients in the source of
a Frobenius map are conjugated by $\sigma$.

\begin{theorem}[Relative primitive and its boundary]\label{th:relative}
At each of the four levels and every $p\ge5$ the matrix of
Lemma~\ref{lem:inh} with $f=x$ is overconvergent, and
\[
 h_g=p^{-3}B(x,g),\qquad
 \nabla h_g=\beta_g:=\omega-p^{-3}F(x,g)g^*\omega .
\]
This is the unique overconvergent primitive. In the two-term relative
complex with differential $v\mapsto(\nabla v,v(w))$ we have
\[
 [(\beta_g,z)]=[(0,z-h_g(w))].
\]
The representative on the right is unique. In particular for
$g(w)=\sigma w$ the vector at $z=0$ is independent of the lift.
For any weighted endpoint of Proposition~\ref{prop:b} on this open
its pairing with $(A,b,0)$ is $u_p(0)$.
\end{theorem}
\begin{proof}
First suppose $l$ is constant in $1+p\mathcal O_K$. On $\Omega_\delta$
the error $R(g)-R(x)^p$ has norm at most $p^{-1+p\delta}$,
so $\|R(g)^{-1}\|\le p^{p\delta}$ for $2p\delta<1$. For nonconstant
$l$ shrink $\delta$ until $\|l-1\|\le p^{-7/8}$, using convergence
on a larger domain. Indeed one may take nested closed rational
domains tending to the unit domain in that larger affinoid.
The maximum norms tend to the maximum on their intersection by
compactness of its Berkovich spectrum and continuity of evaluation
norms. In particular the same argument works with any fixed
constant strictly between $3/4$ and $1$ in place of $7/8$. Replace $1$ by $7/8$ in the preceding comparison.
For a digit $\mathcal C_i$ the norm of the coefficient of $X^j$
is at most $p^{-j/2+(p-1)\delta}$. Indeed the factorial part satisfies
Lemma~\ref{lem:block}, the exponential of $-X\log l$ costs at most
$p^{-7j/8+v_p(j!)}$, and the finite factors use $pX$ with unit
denominators at zero. These estimates are stable under multiplication.
When reducing $X^j$ by $K_g$ each descending step uses one division
by $R(g)$ and coefficients bounded by $p^{p\delta}$. At most
$j+1$ steps are needed for the remainder and the quotient at zero.
Thus $0<\delta<1/(8p)$ sufficiently small gives uniform convergence
for both, and differentiation is valid on smaller domains.
The last column of \eqref{eq:hor4} gives the asserted equation.

A horizontal section would have first coordinate $y$ with $Ly=0$.
On the annulus $1<|x|<p^\delta$ write $y=\sum_{j\in\Z}y_j x^j$.
Then $j^3y_j=C H(j-1)y_{j-1}$. The equation at zero and the absence
of integer roots of $H$ kill every negative coefficient. For $j\ge0$
we have $y_j=g_j y_0$. Lemma~\ref{lem:block} gives
$v_p(g_{p^m})=v_p(g_1)$ for every $m$, even for $p=5$ at level one.
Convergence forces $y_0=0$. The section vanishes on the connected
rational domain by analytic continuation, since the other two
entries are its derivatives. This proves uniqueness. Subtracting
$(\nabla h_g,h_g(w))$ gives the relative formula. If two pure
boundary vectors differ by a coboundary the witnessing section
is horizontal, hence zero. In the continuation just used,
$\Omega_\delta$ is the closed disc about zero of radius
$p^\delta$ with the disjoint open discs of radius $p^{-\delta}$
about zero and $1/C$ removed. It is geometrically connected.
Vanishing on a nonempty open annulus therefore forces vanishing
on the domain, by the identity principle on a smooth connected
curve. Evaluation uses just the two arguments
of $B$. The sign in the last assertion follows from
Proposition~\ref{prop:b}.
\end{proof}

\begin{corollary}[Change of relative data]\label{cor:relchange}
For two lifts $g_1,g_2$, write
\[
 \mathcal T=\mathcal F(x,g_1)^{-1}\mathcal F(x,g_2)
=\left(\begin{smallmatrix}T&c\\0&1\end{smallmatrix}\right).
\]
Then $\mathcal T$ transports the extended equations between the
two targets, and the correction to $h_{g_1}$ is
$p^{-3}F(x,g_1)c$. For a change $\beta\mapsto\beta+\nabla a$ of
exact form the boundary datum must change by $a(w)$ to preserve
the relative class.
\end{corollary}
\begin{proof}
The determinant of $F$ is a unit in the dagger algebra over $K$. Indeed
$\det(F)^2=p^6(R(g)/R(x))^3$ by the trace in \eqref{eq:hor4}.
For $g=x^p$ the constant is fixed at the cusp on the connected
domain with $|R(x)|=1$, $|x|\le1$. For general $l$, vary $l$
linearly from $1$ and use the same trace identity in the varying
argument. The identity extends by restriction and analytic continuation.
Differentiating the product by \eqref{eq:hor4} cancels the two
source terms. Matrix multiplication gives the correction, which
vanishes at any common target value. By
Proposition~\ref{prop:four12} this transport is the actual Taylor
isomorphism, including its fourth column. In particular on a fibre
the primitive difference is the integral with zero initial jet
at the second target, carried by $p^{-3}F(x,g_1)$ from the first.
The last statement follows
from uniqueness in Theorem~\ref{th:relative}.
\end{proof}

This separates two questions. The calculation fixes the primitive
for the displayed form, with no ordinary-locus hypothesis. Identifying
a specific geometric Eisenstein or graph class requires its map
to this complex with the actual endpoint $z$. In particular an
absolute comparison alone cannot set $z=0$. We make no assertion
here about a regulator lattice or its index.

\section{The Eisenstein identity and the Frobenius column}\label{sec:trace}
The fourth column contains an integration constant. An identity of
modular forms determines its differential equation. The identity
among the constants in Lemma~\ref{lem:inh} determines the actual
solution. We give the two computations separately.

\subsection{The weight four form}
Let $q=\exp(2\pi iz)$, $D=q\,d/dq$ and write $\eta(z)$ for the
Dedekind eta function. For $N=2,3,4$ put
\[
 c=N^{6/(N-1)},\quad t=t_N=(\eta(z)/\eta(Nz))^{24/(N-1)},\quad
 x_N=\frac{t}{(t+c)^2},\qquad T_N=\frac{t-c}{t+c}.
\]
Then $C=4c$, $T_N^2=R(x_N)$ and
\[
 G_N=-D\log t_N,\quad \ell_N=D\log x_N=T_NG_N,\quad
 f_N=\ell_N G_N.
\]
For a weight two form we use the determinant normalization,
so $G_N$ is invariant on $\Gamma_0(N)$ and changes sign under
$W_Nz=-1/(Nz)$ in weight two. This follows by differentiating
$t_N(W_Nz)=c^2/t_N(z)$. Section~\ref{sec:cmtransport} proves that
$G_N,zG_N,z^2G_N$ span the solutions of $Ly=0$. Thus
\begin{equation}\label{eq:bol}
  D^3(y/G_N)=\frac{\ell_N^3}{R(x_N)G_N}Ly=f_N Ly .
\end{equation}
Indeed $\theta=\ell_N^{-1}D$. The leading terms agree, and
subtraction leaves an operator of order at most two killing
three independent germs.

Let $E(z)=1+240\sum_{n\ge1}\sigma_3(n)q^n$ with
$\sigma_j(n)=\sum_{d\mid n}d^j$. We have
\begin{equation}\label{eq:eisen}
             f_N(z)=\frac{N^2E(Nz)-E(z)}{N^2-1}.
\end{equation}
The only possible interior pole in $T_NG_N^2$ is at $t=-c$.
At levels two and three this is elliptic of order $e=2,3$,
respectively, so $T_N$ has order $-e$ and $G_N$ order $e-1$.
At level four this point is a cusp, where $t+c$ has a simple
zero and so does $G_N$ in the cusp frame. At the other cusps
logarithmic differentiation of $t$ gives a regular form.
Both sides have weight four. The orders needed by the valence
bound are $\lfloor4[\mathrm{SL}_2(\Z):\Gamma_0(N)]/12\rfloor
=1,1,2$. The constant is one. From
\[
 G_N=1+\frac{24}{N-1}\sum_{n\ge1}
       \bigl(\sigma_1(n)q^n-N\sigma_1(n)q^{Nn}\bigr),
\]
and $T_N=1-2c/(t+c)$, the linear coefficients are $-80,-30,-16$.
At level four the quadratic coefficient is $112-512+256=-144$.
These are precisely the coefficients of the right side.

\subsection{Three subgroups of order two}
Write $h_\infty(z)=z$, $h_0(z)=z/2$, $h_1(z)=(z+1)/2$ and
$\epsilon_\infty=1$, $\epsilon_0=\epsilon_1=-1$. For an affine
map $h(z)=l z+a$, $l>0$, write $h^*f=l^2f(h(z))$. We claim
\begin{equation}\label{eq:star}
      2\sum_{j=\infty,0,1}\epsilon_j h_j^* f_2=E(z).
\end{equation}
Indeed
\[
 E(z/2)+E((z+1)/2)=18E(z)-16E(2z).
\]
For the nonconstant coefficients this is
$\sigma_3(2n)=9\sigma_3(n)-8\sigma_3(n/2)$ with the last term
taken as zero for odd $n$. Substitute \eqref{eq:eisen} to get
\[
 2\left\{\frac{4E(2z)-E(z)}{3}
 -\frac{8E(z)-18E(z)+16E(2z)}{12}\right\}=E(z).
\]
Thus for $a_N(z)=Nz$ the difference of \eqref{eq:star} at
$a_N$ and at the identity equals $(N^2-1)f_N$, using the pullback
on the first copy.

\subsection{Putting different arguments in one frame}
Take a common base $G=G_N(z)$, $\partial_0=D/G$ and the jet
$\mathcal J(Y)=(Y,\partial_0Y,\partial_0^2Y)^{\mathsf t}$.
For an entry $(i,h)$ of the preceding identity set
\[
   Y=\frac{G(z)}{lG_i(hz)}\,y(x_i(hz)),\qquad
   r=L_i y,\qquad
   \mathcal L Y=\frac{1}{G^2}D^3(Y/G).
\]
Here $L_i$ denotes $L$ at level $i$. By \eqref{eq:bol},
\begin{equation}\label{eq:transport}
             \mathcal L Y=a_{i,h}r,\qquad
             a_{i,h}=h^*f_i/G^2 .
\end{equation}
In particular the homogeneous operator is the same in every
entry, and is monic in $\partial_0$. For the base entry
$\partial_0=T_N\theta$ and the equation is the regular
equation in the proof of Proposition~\ref{prop:b}, with
$a_{N,\mathrm{id}}=T_N$. Given $u=G/(lG_i(hz))$ and
$d=\partial_0\log x_i(hz)$, the change of jets is
\[
 P_{i,h}=
 \begin{pmatrix}
 u&0&0\\
 \partial_0u&ud&0\\
 \partial_0^2u&2d\partial_0u+u\partial_0d&ud^2
 \end{pmatrix}.
\]
It involves only modular functions on the common cover.
At the standard cusp this matrix has diagonal $(1/l,1,l)$
and all its other entries vanish.

In \eqref{eq:hor4} use $f=x_i(hz)$ and its lifted argument $g$.
Conjugate $\mathcal F$ by $\operatorname{diag}(P_{i,h},1)$ on
the left and the inverse target change on the right. Denote the
upper left block by $F^0_{i,h}$ and its fourth column above the last
entry by $B^0_{i,h}=P_{i,h}B_{i,h}$. There is no contribution from
the target change to this column. Set
\[
        U(h)=2\sum_{j=\infty,0,1}\epsilon_j B^0_{2,h_j\circ h}.
\]
\begin{proposition}\label{prop:trace}
In the common frame, first on the cusp chart and then on the
pairs of residue discs specified below, we have
\begin{equation}\label{eq:vertex}
       (N^2-1)B^0_{N,\mathrm{id}}=U(a_N)-U(\mathrm{id}).
\end{equation}
\end{proposition}
\begin{proof}[Proof on the cusp chart]
Choose a common cover with cusp parameter $Q=q^{1/d_1}$ of
width $d_1$ prime to $p$, so that $x_i(hz)$ starts with
$\zeta Q^{ld_1}$, $\zeta$ a prime-to-$p$ root of unity.
The target starts with $\zeta^p Q^{pld_1}$. Hence $\lambda(0)=1$.
The conjugated three-dimensional blocks all have initial value
$\operatorname{diag}(1,p,p^2)$ and the same homogeneous equation.
They coincide. Indeed in degree $k>0$ the equation for a
difference with zero lower coefficients is
\[
 k Z=d_1(JZ-pZJ),\qquad
 J=\begin{pmatrix}0&1&0\\0&0&1\\0&0&0\end{pmatrix}.
\]
The operator on the right is nilpotent. This proves uniqueness in
characteristic zero by induction. Denote the common block by $F^0$.

Let $\omega,\omega'$ be the source and lifted target one-forms
dual to the corresponding $\partial_0$, let $H^0$ denote the
common companion matrix, and let $e_3=(0,0,1)^{\mathsf t}$.
Taking the last column in the conjugated equation gives
\[
 d B^0_{i,h}=\omega H^0 B^0_{i,h}
   +p^3\omega e_3 a_{i,h}
   -\omega' F^0 e_3 a'_{i,h}.
\]
Primes mean target evaluation. Both inhomogeneous terms in the
difference of \eqref{eq:vertex} vanish by \eqref{eq:eisen}
and \eqref{eq:star} at source and target. Each column starts at
$(\phi_i/l,0,0)^{\mathsf t}$. The first entry of $U(\mathrm{id})$
is thus
\[
 2(1-2-2)\phi_2=-360b_3 .
\]
For $U(a_N)$ this number is divided by $N$, and
\[
      -360b_3(1/N-1)=(N^2-1)\phi_N .
\]
The homogeneous equation for the remaining vector has zero
constant, so the same nilpotent induction proves the assertion
on the chart.
\end{proof}
This calculation would fail if one assigned an arbitrary
integration constant to the fourth column.
\subsection{Continuation on the common modular curve}\label{sec:cont}
The main subtlety in \eqref{eq:vertex} is that an auxiliary
coordinate $x_2(hz)$ may have a pole after reduction, even if the
original argument is a unit. The following construction avoids
evaluating any digit at such a pole.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:trace}]
Fix a noncuspidal geometric point $P$ with $x_N(P)$ a unit and
$t_N(P)+c$ a unit, with noncuspidal reduction. Work at the point
and at its Frobenius conjugate on a common full-level refinement.
A multiple of $2N$ sufficiently divisible by $2$ and $3$ suffices.
Indeed the matrices of all the maps have denominators and
determinants supported at these primes. Conjugating a principal
congruence subgroup of sufficiently high such level therefore
lands in every required congruence subgroup. Choose a component
with fixed Weil pairing over an unramified coefficient ring.
The integral modular curve is smooth with geometrically connected
special fibre and prime-to-$p$ cusp widths \cite{DR}. At noncusps,
specifying the auxiliary subgroups is \'etale since their orders
are prime to $p$. A base marking with $t_N\ne-c$ has no extra
automorphisms, as explained in Section~\ref{sec:cmtransport}. Thus $t_N$ is
a parameter locally, and
\[
   \omega=2\pi iG\,dz=-dt_N/t_N,\qquad
   \partial_0=-t_N\,d/dt_N
\]
are a regular nonvanishing differential and its dual. The formula
with $dz$ is an identity over the complex numbers. The right sides
specify the algebraic objects over the coefficient field.

For precision, all target modular functions here are on the
Frobenius-conjugate component. Thus the target marking and every
map used with it are conjugated together. To see directly why the
common refinement suffices, represent each fractional transformation
by a primitive integral matrix of determinant $d$ prime to $p$.
Smith reduction expresses the map as integral changes of marking and
a cyclic quotient of degree $d$. Full level divisible by $d$ times
the required target level specifies both the kernel and the target
marking. On the open modular curve these data extend over the
unramified base by finite \'etale torsion. The quotient projection
is \'etale on deformation discs as well, since the dual kernel also
lifts uniquely and the double quotient is identified by multiplication
by $d$. Passing to the component with the specified Weil pairing
keeps these statements valid. This argument only concerns noncusps.
The cusp expansion is taken separately in the prime-to-$p$ width
parameter.
Each $a_{i,h}$ is regular on the full disc. Indeed it is the ratio
of a pulled-back holomorphic weight four form and $G^2$, nonvanishing
in the denominator by the formula for $\omega$. Equivalently,
the Kodaira--Spencer identification at a smooth elliptic curve
identifies the pullback with a quadratic differential. The only
possible poles in the ratios involving $G_i$ used for $P_{i,h}$
occur on a proper divisor. All these functions are algebraic:
the eta coordinates are rational on the indicated curves, the
ratios of weight two forms are ratios of logarithmic differentials,
and their derivatives use $\partial_0$. Their generic reductions
are nonzero for the denominators, by the leading cusp terms, which
are units. We use these changes initially only away from that divisor.

Choose a parameter $s$ \'etale at the cusp and at the chosen
residue point, with $s=Q+O(Q^2)$ at the cusp and a unit at the
second point. Such a rational function is obtained by prescribing
the two first jets on an affine neighborhood by the Chinese remainder
theorem. At the cusp impose the condition along the section
modulo the square of its ideal over the unramified ring, requiring
constant zero and linear coefficient one. At the other closed
point prescribe a unit with nonzero derivative in the special
fibre. The two ideals are comaximal because the reduction is
noncuspidal. First lift residue Frobenius on this chart with
\[
                     s'=s^p(1+pYs),
\]
where $Y$ is a free restricted variable. Formal \'etaleness gives
the lift at every finite precision. Then localize off the vanishing
divisors of the required denominators and complete $p$-adically.
At the cusp first remove the powers of $s$ from the arguments
in the quotients $f^p/g$. Their leading coefficients are conjugate
as in the cusp calculation. All divisions now have unit pivots
in the localization. Expansion at the cusp is injective modulo $p$
by geometric integrality and smoothness, also with polynomial $Y$.
Successive division by $p$ proves injectivity in the completion.
This proves \eqref{eq:vertex} on the completed localization.

We detail the analytic meaning of this equality. Use a disc
parameter $u$ centered at an unramified lift of the residue point.
For the finitely many rational expressions involved, a denominator
of order $d$ in the reduction can be written $u^d V+pW$ after
clearing fixed powers of $p$, with $V$ an integral unit and $W$
integral on the open disc. On $v_p(u)=\rho>0$ sufficiently small,
its inverse to power $a$ expands as
\[
 u^{-da}V^{-a}\sum_{k\ge0}(-1)^k
       \binom{a+k-1}k(pW/u^d V)^k.
\]
The loss is at most $da\rho$ and the summands gain $k(1-d\rho)$.
The same applies to lifted denominators. There is a fixed integer
$D_1$ such that, in each digit, $v_p(\lambda-1)\ge1-D_1\rho$:
write $\lambda-1$ over a common denominator, whose numerator
vanishes modulo $p$ by Frobenius. Take $D_1\rho<1/4$.
The coefficient of degree $j$ of $\lambda^X$ then has valuation
at least $j(1-D_1\rho)-v_p(j!)\ge j/2$. The finite powers $f^r$
cost at most a fixed multiple of $\rho$ since $r<p$.
In reducing a monomial of degree $j$, at most $j$ steps introduce
factors from $1/R(g)$ or $Cg/R(g)$ and integral binomial
coefficients. Thus for some fixed $D_2$ the resulting degree-$j$
contribution has valuation at least
\[
               j/2-D_2(j+1)\rho .
\]
The changes of jets only alter the fixed loss. Choose also
$D_2\rho<1/4$. These bounds give normal convergence on closed
subannuli, with Laurent coefficients equal to the formal ones.
This proves the identity on a genuine outer annulus with $|Y|\le1$.
More explicitly, reduce the localized identity modulo $p^a$ before
completing at the residue point. A denominator that is generically
nonzero modulo $p$ becomes a unit after adjoining $u^{-1}$ to the
formal series ring modulo $p^a$. Its inverse is computed by the
displayed geometric expansion truncated before its $a$th correction.
The resulting Laurent series have finitely many negative powers at
each precision. For each fixed Laurent coefficient the finite
precision limits therefore give the same coefficient as the normally
convergent expansions on the annulus. This identifies the two
notions of equality without attributing analytic continuation to an
arbitrary element of a completed localization.

To extend it, first take a fundamental matrix of the base homogeneous
equation over the entire open disc. At a branch reduction this was
constructed in Proposition~\ref{prop:b}. At a regular reduction in
the $x_N$ coordinate this follows from Lemma~\ref{lem:inverse12}.
We recall the argument here to specify the normalization on the
cover. The matrices $F(x,x^p)$
of Section~\ref{sec:digit} are analytic and invertible on the disc.
Indeed on the completed regular chart, the determinant equation
and cusp injection in Section~\ref{sec:cmtransport} give
\[
 \det F(x,x^p)=p^3\delta^3,\qquad
 \delta^2=R(x^p)/R(x).
\]
The square root is the cusp-normalized one, namely
$R(x)^{(p-1)/2}(R(x^p)/R(x)^p)^{1/2}$ with the second factor in
$1+p\mathcal O$. Both factors are units on the entire disc. Center the disc at the Teichm\"uller
lift $x_0$. Iterating $x\mapsto x^p$ carries any closed subdisc into
arbitrarily small neighborhoods of the corresponding conjugates
of $x_0$, since $v_p(x^p-x_0^p)\ge\min(1+v_p(x-x_0),pv_p(x-x_0))$.
There are only finitely many centers. On small neighborhoods
ordinary power series solutions exist by the coefficient recursion
and the factorial bound. Pull them back using the product of the
successive horizontal matrices and normalize to identity at $x_0$.
Uniqueness at $x_0$ makes the resulting matrices compatible on nested
subdiscs. This gives the required fundamental matrix.

For each inhomogeneous equation \eqref{eq:transport}, variation
of constants now gives a full fundamental matrix since $a_{i,h}$
is regular on this disc. The same holds on the target. Between
the two fundamental matrices the transformed $\mathcal F$ is
constant in $u,Y$ by \eqref{eq:hor4} and uniqueness of Laurent
coefficients. It therefore extends to the product of open discs.
For each source value on the annulus, varying $Y$ gives a target
disc of positive radius, since $s$ is a unit there. Analytic
uniqueness first in the target and then in the source proves
\eqref{eq:vertex} everywhere on that product. In particular we
may take $P,\sigma P$ independently. The proof also shows that
changing the \'etale parameter or refining the level gives the same
germ: the two lifts agree modulo $p$, so their target neighborhoods
of radius $|p|$ coincide in any integral \'etale coordinate.
\end{proof}

\section{Cancellation at isomorphic endpoints}\label{sec:cancel}
We now use the unordered set of the three subgroups. The identity
needed here concerns a row on jets, not the value of a primitive
chosen up to an additive constant.

\subsection{The middle row}
For $z$ in the upper half-plane write
\[
 c_z=\frac1{2\pi\operatorname{Im}z},\qquad
 e_N(z)=\frac{c_z-D\log G_N}{\ell_N},\qquad
 \mathfrak m_z(Y)=(D+c_z)(Y/G_N).
\]
The last expression means evaluation on first jets at $z$.
Equivalently,
\begin{equation}\label{eq:middle}
  \mathfrak m_z(Y)=\partial_0Y+T_N e_N Y .
\end{equation}
At a CM point with $T_N\ne0$ the latter coefficients are algebraic
by Section~\ref{sec:cmtransport}. We apply this algebraic row to the first
two entries of a column, never taking the complex value of a
$p$-adic function. In particular the derivative entry is the
transported jet. The column need not itself be a homogeneous solution.

Let $g$ be a real fractional linear transformation of positive
determinant, normalized to determinant one with bottom row $(c,d)$.
Write $g'$ for its ordinary derivative in $z$. For any first jet $V$,
\begin{equation}\label{eq:slash}
 (D+c_z)\left(\frac{V(gz)}{g'(z)}\right)
       =((D+c_{gz})V)(gz)
\end{equation}
where on the right $D$ differentiates the argument of $V$.
Indeed the chain rule cancels $g'$, and the remaining factor is
\[
 \frac{c(cz+d)}{\pi i}+(cz+d)^2c_z=|cz+d|^2c_z=c_{gz}.
\]
For the affine argument $h$ in Section~\ref{sec:trace} this gives
\[
       \mathfrak m_z(Y)=
       T_i(hz)(\theta y+e_i(hz)y)
\]
where the right side is used only at regular points. The left
side is the definition for a continued auxiliary column.

\subsection{The order-two markings and their signs}
Write $S z=-1/z$ and $L_1z=z+1$. The three maps
\[
       d_\infty=1,\qquad d_0=S,\qquad d_1=S L_1
\]
represent the three classes in $\Gamma_0(2)\backslash\mathrm{SL}_2(\Z)$, as seen by their distinct bottom rows modulo
two. As fractional maps $h_\infty=d_\infty$,
$h_j=W_2d_j$ for $j=0,1$. Hence the signs $\epsilon_j$ in the
trace are exactly the signs from using the two reversed edges.
If $\gamma\in\mathrm{SL}_2(\Z)$, right multiplication permutes
the cosets. For the resulting permutation $j\mapsto k$ we have
\[
 h_j\gamma=\Delta_j h_k,\quad
 x_2(\Delta_j v)=x_2(v),\quad
 \Delta_j'(v)G_2(\Delta_j v)=\epsilon_j\epsilon_kG_2(v).
\]
Indeed $\Delta_j$ is a product of the two indicated Fricke factors
and a matrix in $\Gamma_0(2)$. These are functional identities on
the upper half-plane.

\begin{theorem}[Cyclic endomorphism criterion]\label{thm:loop}
Suppose $N\in\{2,3,4\}$, $\tau$ is a CM point, $j(N\tau)=j(\tau)$
and $w=x_N(\tau)$ is finite, nonzero with $R(w)\ne0$.
Assume $p\ge5$ and the reductions in Section~\ref{sec:cont}.
For $A=b e_N(\tau)$ with $A,b$ integral and $b\ne0$, take
$g=\sigma w$ and conjugate sheets if needed. The endpoint in
Theorem~\ref{th:open12} satisfies $u_p(0)=0$, also for ramified
lifts and fractional branch depths.
\end{theorem}
\begin{proof}
Choose $\gamma\in\mathrm{SL}_2(\Z)$ with $N\tau=\gamma\tau$ and
put $g=\gamma^{-1}a_N$. Then $g\tau=\tau$.
Consider the two projections $z$ and $gz$. They are defined on a
further common modular cover of prime-to-$p$ level since $g$ has
an integral representative of determinant $N$. At the chosen lift
of $\tau$ they coincide as points of the original cover with its
markings, by the equality $g\tau=\tau$. This equality holds at
the conjugate point for the conjugate maps as well. We do not
require $\sigma$ to fix individual subgroups of order two.

For a matched pair of indices write $Y_L$ for the transported
column at $h_j a_N$ and $Y_R$ for the column at $h_k$, each in its
base frame. The comparison of jets is
\begin{equation}\label{eq:germ}
 \frac{Y_L(z)}{G_N(z)}
   =\epsilon_j\epsilon_k\,\frac{1}{g'(z)}
         \frac{Y_R(gz)}{G_N(gz)} .
\end{equation}
Here and below this notation applied to columns denotes the jet
change for a product and a composition. To check it first at
ordinary arguments, use $h_j a_N=\Delta_j h_k g$. The original
$x_2$ arguments coincide identically at source and target. Their
untransformed fourth columns are therefore identical by the digit
formula. As
\[
 (h_j a_N)'G_2(h_j a_N z)
 =\epsilon_j\epsilon_k\,g'(z)h_k' G_2(h_k gz),
\]
division gives \eqref{eq:germ}. Applying the product and chain
rules to the two transformations of an arbitrary input jet proves
the equality of the rows as well. No differentiation of a
Frobenius constant is implicit in this argument.

We justify the use of this calculation when an auxiliary marking
has singular reduction. Pull back the two disc pairs to the
common refinement. Its projections are \'etale in deformation
coordinates since their kernels have order prime to $p$ and the
auxiliary levels remove stabilizers. On a common outer annulus
take target coordinates within $|p|$ of a Frobenius lift on the
refinement. Each projected pair lies in the corresponding
annular domain of Section~\ref{sec:cont}. Indeed a parameter pulls
back with unit linear term and constant in the maximal ideal,
and two integral lifts differ by a multiple of $p$ over the
unramified charts. Thus the two raw digit formulas agree there.
The jet matrix in \eqref{eq:germ} is algebraic: its multiplier
in $Y$ coordinates is the ratio of the two differentials
$G_N(z)\,dz$ and $G_N(gz)\,d(gz)$, with the indicated sign.
More explicitly, put $\rho=g'G_N(gz)/G_N(z)$. In the first
two entries the transformation is
\[
 \epsilon_j\epsilon_k
 \begin{pmatrix}\rho^{-1}&0\\ \partial_0(\rho^{-1})&1\end{pmatrix},
\]
since $\partial_0(Y_R\circ g)=\rho\,(\partial_0Y_R)\circ g$
on test functions. Both differentials are regular and nonzero
on the discs.
To make the overlap explicit, let $u$ be a source parameter on the
refinement, and let $s_i$ be either of the two parameters used on
the base charts, pulled back by its projection. For an integral
Frobenius lift $\varphi$ on the refinement we have
$\varphi(s_i)-s_i^p\in p\mathcal O[[u]]$ with target coefficients
conjugated. Moving the target coordinate by at most $|p|$ changes
the evaluation of an integral series by at most $|p|$. Since $s_i$
is a unit on the source disc, every such target point has
\[
 Y_i=\frac{s'_i-s_i^p}{p\,s_i^{p+1}},\qquad |Y_i|\le1.
\]
Thus both comparisons hold on the same nonempty target ball for
each source point of the common outer annulus, regardless of whether
the final CM pair itself belongs to that ball.
Uniqueness in the target and then in the source extends the
equality to the entire pair. This argument includes $t_2=-64$
in the special fibre and $t_2=64$ in characteristic zero.
The latter occurs among the neighbors of $j=8000$.

At the common point apply \eqref{eq:slash} to \eqref{eq:germ}.
After writing the row by \eqref{eq:middle}, this equality of
algebraic linear functionals holds over our $p$-adic coefficient
field. Since $g\tau=\tau$, we obtain
\[
 \epsilon_j\mathfrak m_\tau(Y_L)
      =\epsilon_k\mathfrak m_\tau(Y_R).
\]
Summing the three equalities annihilates the right side of
\eqref{eq:vertex}. On the left the answer is
\[
 (N^2-1) T_N(\tau)(e_N(\tau),1,0)B_{N,\mathrm{id}}=0 .
\]
The factor $T_N(\tau)$ is nonzero in characteristic zero. Division
takes place in the field, even if this factor or $N^2-1$ is a
nonunit. To identify the column, the identity map on the
base uses exactly the regular transport of
Proposition~\ref{prop:four12}. At the branch the local parameter
$T_N$ and its conjugate have $T_N' \equiv T_N^p\bmod p$ for a
lift on the refinement. The same outer annulus meets the
normalizing annulus of the continued fourth column, so the two
germs agree by uniqueness. Multiplication by $b$ and
Proposition~\ref{prop:four12} give the theorem.
\end{proof}

\subsection{Verifying the five rational points}
We apply the criterion at the five rational parameters in the introduction.
Use $t=t_N$, $X=1/x_N=t+2c+c^2/t$
and write $J(t)=j(z)$, $K(t)=J(c^2/t)=j(Nz)$. The standard eta
coordinates give, in level order,
\[
 J_2=\frac{(t+256)^3}{t^2},\qquad
 J_3=\frac{(t+27)(t+243)^3}{t^3},\qquad
 J_4=\frac{(t^2+256t+4096)^3}{t^4(t+16)} .
\]
Here is a finite way of checking the three formulas. On the
genus-zero curve with coordinate $t$, $j$ has degree
$[\mathrm{SL}_2(\Z):\Gamma_0(N)]$, respectively $3,4,6$,
by counting primitive vectors modulo $N$ up to units.
The displayed rational functions have the same degrees and the same
simple pole at infinity. Substitute
$t=q^{-1}\prod_{i\ge1}((1-q^i)/(1-q^{Ni}))^{24/(N-1)}$,
and $j=E_4^3/(q\prod_{i\ge1}(1-q^i)^{24})$, where
$E_4=1+240\sum_{i\ge1}i^3q^i/(1-q^i)$.
Truncation of the products at $i=14$ gives zero coefficients
of $q^{-1},\ldots,q^{12}$ in each difference. The order of the zero
exceeds its possible pole degree, proving the identities.
For $(N,M)=(2,81),(3,8),(3,64),(4,1),(4,16)$ put
$P_M(t)=t^2+(2c-M)t+c^2$. After replacing $t^2$ by
$(M-2c)t-c^2$, the numerator of $J-K$ is zero in each case.
The next table also gives the common value. Both $t$ and
$t+c$ are units at $p\ge5$, by the constant term of $P_M$
and $(t+c)^2=Mt$. Thus these points and their reductions are noncuspidal.

For completeness we compute the weights without choosing a complex
period. Use dots for $d/dX=(1-c^2/t^2)^{-1}d/dt$. Invert $J$ locally
to write $J(Y)=K(X)$ on the branch through $Y=X$. Its first and
second derivatives at that point are
\[
   v=\dot K/\dot J,\qquad u=(\ddot K-\ddot Jv^2)/\dot J .
\]
This is the graph of $X(gz)$ over $X(z)$ with $g=\gamma^{-1}a_N$
fixing $z=\tau$. Thus the tangent computation of
Section~\ref{sec:catalogue}, which uses only this fixed point, gives
\[
           e_N=-1-\frac{2c}{X-4c}+\frac{Xu}{v(v-1)}.
\]
For clarity, write $g'(\tau)=v$ and differentiate
$X(gz)$ twice. One gets
$u=(v^2-v)D^2X/(DX)^2+(Dg')/(DX)$.
At a fixed point $(Dg')/g'=(1-v)c_\tau$
by \eqref{eq:slash}. Also $DX=-X\ell_N$ and
$D\log\ell_N=D\log G_N-Cx_N\ell_N/(2R)$.
Substitution yields the formula above.
Reducing the rational expressions modulo the five polynomials $P_M$ gives
\[
\begin{array}{cc|rrl}
N&X&J&v+v^{-1}&e_N\\\hline
2&81&-3375&-3/2&8/35\\
3&8&8000&-2/3&3/10\\
3&64&-32768&-5/3&3/11\\
4&1&-3375&1/4&8/21\\
4&16&54000&-1&1/3
\end{array}
\]
All denominators in this calculation are invertible in the finite
rational algebras, as checked by \texttt{loops.py}. None of the
listed $J$ is $0$ or $1728$. The five rows
38, 39, 40, 43 and 44 have the required endpoints by
Corollary~\ref{cor:b11all}. In these five cases $\chi=1$.
Their noncuspidal reductions, already checked, suffice for
Section~\ref{sec:cont}. Hence $u(0)=0$ at every admissible prime.

\section{Four comparisons and the scope of earlier conditional formulas}\label{sec:consequences}

\subsection{Weighted first blocks of Zhi-Hong Sun}
We separate evaluation of a coefficient from propagation. For a catalogue row
put $E(n)=W(pn)-p\chi W(n)$ and $D(n)=n^3g_n M^{-n}$.

\begin{corollary}[Propagation of four explicit corrections]\label{cor:sun11}
Let $p\ge5$ and $n\ge1$. Let $B_j$ denote Bernoulli numbers and
set $U_0=1$, $U_{2r-1}=0$,
$U_{2r}=-2\sum_{j=0}^{r-1}\binom{2r}{2j}U_{2j}$ for $r>0$.
For the first three rows below,
\[
 \frac{E(n)}{p^3 D(n)}\equiv \frac{M}{g_1}c\,U_{p-3}\pmod p .
\]
\[
\begin{array}{c|r|c|r|r|r}
 i&M&A+bk&g_1&s&c\\\hline
 24&-192&1+5k&12&-3&5/3\\
 37&-144&1+5k&24&-3&5/2\\
 30&216&1+6k&12&-3&-5/2\\
 40&64&3+11k&12&1&7/2
\end{array}
\]
The fourth satisfies
\[
 \frac{E(n)}{p^4 n D(n)}\equiv \frac{56}{3}B_{p-3}\pmod p .
\]
All quotients displayed are integral including when $p\mid n g_n$.
\end{corollary}
\begin{proof}
At $n=1$ these are Z.-H.~Sun's evaluations
\cite[(1a)--(1d)]{SunI} of conjectures of Z.-W.~Sun.
As noted in \cite{SunI}, a different proof of (1a) appears in
\cite[Proposition~11.1]{SPmult}. For the first three use
Corollary~\ref{cor:b11all} to replace $u(n)$ by $u(1)$ modulo $p$.
For all five cyclic rows $38,39,40,43,44$ the conclusion of
Section~\ref{sec:cancel} and Corollary~\ref{cor:b11two} give
\[
 u(0)=0,\qquad u(X)\equiv X u(1)\pmod{p^2}.
\]
In particular $u(1)\in p\Z_p$. Since the constant term vanishes
exactly, $u(X)/(pX)$ is restricted integral with reduction $u(1)/p$.
In row 40 this is $(64/12)(7/2)B_{p-3}$ modulo $p$. This also gives
a propagation law with $u(1)/p$ for the four other cyclic rows
without evaluating that residue.
\end{proof}
Thus a nonzero right side yields the exact valuation, respectively
$3+3v_p(n)+v_p(g_n)$ or $4+4v_p(n)+v_p(g_n)$, simultaneously at every
cutoff. If the right side vanishes, all cutoffs improve by at least
one digit.

For the six weights of \cite{SunL} our indices in printed order
are $10,3,4,5,6,7$. Sun already obtains the arbitrary-cutoff
divisibility in \cite[(8.2)]{SunL} under his restrictions.
We use his frame in Section~\ref{sec:cmtransport}. For the five
weights of \cite{SunQ}, the parameters $5,11,25,29,37$ correspond to
$20,22,16,23,17$. Corollaries~\ref{cor:b11all} and
\ref{cor:b11two} give a common error function construction and the next digit
for these eleven weights throughout $p\ge5$, $p\nmid M$.
At the branch Corollary~\ref{cor:b11exact} goes further by describing
all exceptional cutoffs. We do not count the eleven first blocks
or the frame argument as new results.

\subsection{Arbitrary cutoffs in the table of Li and Sun}
The fourteen first blocks are recorded with their original ranges
in Section~\ref{sec:table}. The following result specifies how much
information one block supplies. It also works outside CM.

\begin{proposition}[Finite differences for all fourteen sums]\label{prop:LSall}
Use any of the four factorial sequences, or
$g_k=\binom{2k}k\binom{4k}{2k}$, and any $p$-adic unit $w\in\Z_p$.
Write $S_n=\sum_{k<n}g_kw^k$ and
\[
 d_j=\frac{S_{p(j+1)}-S_{pj}}{g_jw^j},\quad
 \partial d_j=d_{j+1}-d_j,\quad
 A_{i,n}=\sum_{j<n}\binom ji g_j w^j.
\]
The $d_j$ are integral. For every $h,n\ge1$,
\[
 S_{pn}\equiv\sum_{i=0}^{b-1} A_{i,n}\partial^i d_0 \pmod{p^h},
 \qquad b=\begin{cases} h&h\le3,\\2h&h>3.\end{cases}
\]
Thus the table supplies $d_0$ at its printed precision. At most two
additional blocks suffice at that precision, one for $63$.
For the first thirteen rows at regular inert primes,
\[
 S_{pn}\equiv \frac{p^2 L_n(P)}{L_p(P)}\pmod{p^3}.
\]
If $\Delta$ is a unit this equals $2 S_p L_n(P)/\Delta$ modulo $p^3$.
\end{proposition}
\begin{proof}
The extra sequence equals $(4k)!/((2k)!(k!)^2)$, so balance
and the proofs of Lemmas~\ref{lem:block} and \ref{lem:newton} apply.
Its successive ratio is $64(k+1/4)(k+3/4)/(k+1)^2$.
For each of the five sequences, let $A_r(Y)$ be the product of
$r$ successive ratios starting at $Y$. Direct grouping gives
\[
 d_j=\mathcal D(j),\qquad
 \mathcal D(X)=\Phi(X)(w^{p-1})^X
                   \sum_{r=0}^{p-1} A_r(pX)w^r .
\]
There are only unit denominators at $X=0$ in the finite products.
Thus degree $m$ costs at least $\mathcal W_p(m)$, which is at
least $m/2$ and at least $\min(m,3)$. Modulo $p^h$ the series is
a polynomial of degree less than $b$. Binomial inversion on
nonnegative integers and summation give the claim. Compute the
quotients before reducing when an endpoint is a nonunit.
The thirteen indices are $43,36,38,44,35,18,10,37,9,31,12,13,1$.
By Theorem~\ref{main:exchange} at $n=1$,
$L_p(P)\equiv u^{-1}\bmod p$, even when $\Delta$ vanishes.
Substitution gives both formulas.
\end{proof}

\begin{corollary}[Only the original block is needed]\label{cor:jets14}
Take the five sequences of Proposition~\ref{prop:LSall}. For any
polynomial weight $P_0\in\Z_p[X]$ define
\[
 c_i=[Y^i]\sum_{r=0}^{p-1}P_0(Y+r)A_r(Y)w^r,\quad
 t=w^{p-1}-1,\qquad J_j=\sum_{k<n} k^j g_kw^k .
\]
Then the weighted sum of length $pn$ satisfies
\begin{align*}
 L_{pn}(P_0)\equiv{}&c_0J_0+
 (pc_1+(t-t^2/2)c_0)J_1\\
 &+(p^2c_2+ptc_1+t^2c_0/2)J_2\pmod{p^3}.
\end{align*}
In particular the three coefficients can be found from a truncated
polynomial calculation of length $p$ without dividing by a vanishing
numerator. For $P_0=1$ the table gives $c_0$ at the printed precision.
For $63$ use the reduction modulo $p^2$.
\end{corollary}
\begin{proof}
Insert $P_0(pX+r)$ in the previous digit sum. By
Lemma~\ref{lem:block} the factorial quotient is one modulo $p^3$.
Multiply $(1+t)^k\equiv1+kt+\binom{k}{2}t^2\bmod p^3$ by
$c_0+pk c_1+p^2k^2c_2$ and sum. This argument also works with
any balanced factorial ratio of integral terms for which the
successive products $A_r(Y)$ belong to $\Z_p[[Y]]$ for $r<p$.
\end{proof}

In particular $M=1458$ is the case where $\Delta=0$ and division by
that obstruction would discard a moment. The first-block vanishing
is due to Li and Sun \cite[Corollary~9.2]{LS}. Theorem~\ref{main:exchange}
and Corollary~\ref{main:class} give higher cutoffs. The splitting
problem treated by Li and Sun is studied separately in the companion
paper \emph{Signed local factors, Newton polygons and ramification
of hypergeometric truncations}. This proposition does not give fourteen new closed forms
for the additional blocks.

\subsection{Which prior assumptions have disappeared?}
The statements below concern arithmetic conclusions. All earlier
versions retain their own hypotheses and numbering. The deductions
here use the displayed proofs and the inputs identified with them.

\begin{itemize}
\item In \cite[Theorem~28.1]{Joint} the eleven level-one weights
now follow from Corollary~\ref{cor:b11all}, including the 21 branch
pairs. The ordinary and inert arguments of
Corollary~\ref{cor:othersplit} give the four cases of
\cite[Corollary~28.3]{Joint} and the eleven-row formulation in its
stated range. For \cite[Corollary~28.4]{Joint} use the result at
$1458$ just discussed, including the direct check at five.
\item The denominator rule of \cite[Theorem~28.5]{Joint} follows
for $3,4,5,6,7,9,10$ from Proposition~\ref{prop:otherden}. Its
endpoint premise for an arbitrary integer sequence is proved there
for each of the seven affine sequences.
\item The two assumed sextic inputs of \cite[Theorem~D]{TF} are
dispensed with in Corollary~\ref{cor:cover7}, for denominators
$8,54,-44,-108,243,-972,-5292$ and every multiplier $m$.
Proposition~\ref{prop:paired} and Corollary~\ref{cor:apery54}
supply the three evaluations in \cite[Theorem~F]{TF} where defined.
Lemma~\ref{lem:aperycontract} derives the homogeneous identity used
from \cite[(26.7)]{Joint}. This includes the period at $1/54$ for
$p=11$ separately, without assigning a value to $66^{-3}$ there.
\item Corollary~\ref{cor:fricke} gives the regular unramified
quartic part of \cite[Corollary~3.4]{Fricke}. Theorem~\ref{th:fullreturn}
uses just a regular supersingular residue, even without a CM lift.
Theorem~\ref{th:relative} determines the relative value for the
specified analytic form. A motivic comparison is not an input to
any of these finite conclusions.
\end{itemize}
\subsection{Two cuts in row 19 and extrapolation at arbitrary height}
\label{s:suncuts17}
For this comparison alone write
\[
 b_k=(8k+1)\frac{(4k)!}{2304^k(k!)^4},\qquad
 F_N=\sum_{0\le k<N}b_k,\qquad
 H_N=\sum_{0\le k\le(N-1)/2} b_k\quad(N\text{ odd}).
\]
Thus $F_N$ is the weighted full sum, not the unweighted period.
Use $\varepsilon=(-3/p)$, $p\ge5$. In his paper on two truncations,
Z.-H.~Sun \cite[Theorem~1 and (15)--(16)]{SunCuts17} computes
the two cubic terms and propagates them to prime powers.
Guo and Zudilin \cite[(1.4)--(1.5)]{GZ17} supply the two
one-step congruences. We distinguish these inputs from the
arbitrary-cutoff assertion and the exact residue below.

\begin{proposition}[Row 19 and the exceptional prime seventeen]
\label{p:seventeen17}
Write $D(n)=n^3(4n)!/(2304^n(n!)^4)$. For $n\ge1$,
\[
 \frac{F_{pn}-p\varepsilon F_n}{p^3D(n)}
       \equiv -120U_{p-3}\equiv
       -720\,\frac{H_p-\varepsilon p}{p^3}\pmod p .
\]
In particular $F_{pn}-p\varepsilon F_n+720D(n)(H_p-\varepsilon p)$
has valuation at least $4+v_p(D(n))$. At $p=17$ and every $a\ge1$,
\[
 F_{17^a}-H_{17^a}\equiv
       10(-1)^{a-1}17^{a+3}\pmod{17^{a+4}},
 \qquad v_{17}(F_{17^a}-H_{17^a})=a+3 .
\]
\end{proposition}
\begin{proof}
The full quotient is integral and constant modulo $p$ by
Corollary~\ref{cor:b11all}. At $n=1$, $D(1)=1/96$.
Sun's two coefficients in the order $F,H$ are
$-5U_{p-3}/4$ and $U_{p-3}/6$. Multiplication by $96$ for the
full quotient and by $-720$ for the half quotient gives the
same residue, including at five. Multiplying back proves the
valuation bound even for nonunit $D(n)$.

For $X=F,H$ put $Y_r=X_{p^r}/p^r$. The two congruences of
Guo and Zudilin give $Y_r-\varepsilon Y_{r-1}\in p^{2r}\Z_p$
for $r\ge2$. Iterating proves Sun's (16),
$Y_a\equiv\varepsilon^{a-1}Y_1\bmod p^4$. To retain the fourth
digit of $Y_1$ at seventeen use $M_0=17^5=1419857$.
Start at $c_0=1$, add $(8k+1)c_k$ at each $k$ and update by
\[
 c_{k+1}=c_k\frac{(4k+1)(4k+2)(4k+3)(4k+4)}
                      {2304(k+1)^4}\pmod{M_0}
       \quad(0\le k<16).
\]
Every division is by a unit. The terms through index eight are
\[
\begin{gathered}
 1,\ 576817,\ 210086,\ 329584,\ 815358,\ 984895,\\
 380052,\ 371416,\ 276913 .
\end{gathered}
\]
The last eight are
\[
\begin{gathered}
740129,\ 1242122,\ 1349630,\ 588693,\\
1041556,\ 1375640,\ 393040,\ 1203685 .
\end{gathered}
\]
This gives $H_{17}\equiv1105408$, $F_{17}\equiv520761$.
The difference of these representatives is $-7\cdot17^4$.
Divide by seventeen, apply (16) with $\varepsilon=-1$, then
multiply by $17^a$. The leading residue is a unit.
\end{proof}

The full sum permits another limit, which uses the normalized
one-step discrepancy rather than the normalized period itself.

\begin{proposition}[Extrapolation of the observation]\label{p:extra17}
For any row of Corollary~\ref{cor:b11all}, keep its assumptions
and use its $D(n)=n^3g_n w^n$ and character $\chi$. For $n\ge1$
put
\[
 Z_h=\frac{W(np^{h+1})-p\chi W(np^h)}{p^3D(np^h)}
 \quad(h\ge0),\qquad
 P_m(T)=\prod_{j=1}^{m-1}\frac{T-p^j}{1-p^j}\quad(m\ge1).
\]
With $E$ the forward shift, there is a $C\in\Z_p$ independent
of $n$ and $m$ such that
\[
 (P_m(E)Z)_h-C\ \in\
      p^{\,1+m(h+v_p(n))+\binom m2}\Z_p .
\]
For row 19, $C\equiv-120U_{p-3}\bmod p$. Thus for any chosen
precision one can compare two initial cutoffs by using the same
finite list of shifts at both.
\end{proposition}
\begin{proof}
Write the restricted series of Corollary~\ref{cor:b11all} as
$u(X)=\sum_{s\ge0}a_sX^s$. Then $Z_h=u(np^h)$, $C=a_0$,
and every $a_s$ for $s>0$ belongs to $p\Z_p$. The finite
operator fixes constants and kills the terms with $1\le s<m$.
For $s\ge m$ each denominator in $P_m(p^s)$ is a unit and
$v_p(p^s-p^j)=j$, so its valuation is $\binom m2$.
The remaining series converges even when $h=v_p(n)=0$,
since $a_s\to0$. The asserted bound holds term by term.
The preceding proposition identifies the reduction for row 19.
The bound uses only the stated restricted series property.
It gives no corresponding analytic interpolation for an
arbitrary half cutoff.
\end{proof}

\subsection{A fourth digit previously subject to comparison}
There is a further application beyond the seven denominators and
the three periods. In \cite[Proposition~28.15]{Joint} both the cubic
coefficient and the identity (28.14) that follows it were stated
under comparison hypotheses. We derive the coefficient directly in
the rational argument, using only one digit polynomial.

\begin{proposition}[Regular fourth digit at all four levels]\label{prop:cubic11}
At any regular prime of any of the 44 rows, put
$q_M=(M^{p-1}-1)/p$ and take $c_j$ from Corollary~\ref{cor:jets14}
for $P_0(Y)=A+bY$. In $\mathbb F_p$ one has
\[
 c_0=0,\qquad c_1=\chi b,\qquad c_2=\chi b q_M,\qquad
 D_p=\frac{c_3-\chi b q_M^2/2}{1-Cw}.
\]
For each $n\ge1$,
\[
 \frac{E(n)}{p^3n^3g_n w^n}\equiv-D_p\pmod p.
\]
This recovers \cite[Proposition~28.15]{Joint} with the weight
slope there denoted by $A$ and the base by $b$. The test now
includes every regular $p=5,7,11$.
\end{proposition}
\begin{proof}
Let $\ell=p^{-1}\log(w^{p-1})\equiv-q_M\bmod p$.
The weighted digit equals
\[\Phi(X)\exp(p\ell X)\sum_{j\ge0}c_jp^jX^j.\]
By Proposition~\ref{prop:exact} and the regular row equation,
subtracting $p\chi(A+bX)$ gives $K_wQ$ with $Q=-p^3u$.
In particular $c_0$ vanishes modulo $p$. The coefficients of $X$
and $X^2$, divided by $p$ and $p^2$ respectively and then reduced,
give $c_1=\chi b$ and $c_2+\ell c_1=0$. By
Lemma~\ref{lem:block} the contribution of $\Phi-1$ in degree three
is divisible by $p^4$ since its constant multiplier is $c_0$.
The cubic coefficient divided by $p^3$ therefore reduces to
\[
 c_3+\ell c_2+\ell^2c_1/2=c_3-\chi b q_M^2/2 .
\]
On the right, $Q/p^3$ has constant reduction $-u(1)$, hence the
same coefficient is $-(1-Cw)u(1)$. This gives the claim also when
$p\mid g_1$ since we never divided by $g_1$ in the residue field.
\end{proof}

\begin{corollary}[The alternating identity and all its cutoffs]\label{cor:alt11}
In row 2, the seventh row of \cite[Theorem~28.1]{Joint}, let
$M=-32768$, $A=15$, $b=154$ and
$H_p=\sum_{i=0}^{p-1}(-1)^i(4i+1)^{p-3}$.
For every $p\ge7$ and $n\ge1$,
\[
 \frac{8E(n)}{p^3n^3g_n w^n}\equiv M H_p\pmod p .
\]
Thus for every regular $p\ge7$ we have $8D_p+M H_p=0$ in
$\mathbb F_p$, giving \cite[(28.14)]{Joint} without the comparisons.
\end{corollary}
\begin{proof}
The independent evaluation \cite[Theorem~28.7]{Joint} gives
$E(1)/p^3\equiv(15/16)\mathcal E_{p-3}(1/4)$, with
$\mathcal E_j$ the Euler polynomial. Alternating its difference
equation $\mathcal E_j(X+1)+\mathcal E_j(X)=2X^j$ for $p$
steps gives $\mathcal E_{p-3}(1/4)\equiv16H_p\bmod p$.
Indeed the coefficients are integral away from two and
$4^{3-p}\equiv16\bmod p$. Now $g_1=120$ is a unit for $p\ge7$.
Apply Corollary~\ref{cor:b11all} even at $7$ and $11$, and
Proposition~\ref{prop:cubic11} only in the regular case.
\end{proof}

\subsection{The missing quartic branch}
We now pass beyond the regular restriction in
Corollary~\ref{cor:fricke}. The extra argument is an integral
de Rham projection, which is independent of a comparison of
Frobenius matrices.

\begin{corollary}[Quartic branch and conductor loss]\label{cor:qbranch}
Use the quartic curve and weight of Corollary~\ref{cor:fricke}.
Allow an algebraic $u$ with $u(1-u)$ a unit and
$1/2\le v_p(2u-1)<\infty$ in a finite extension, $p\ge5$.
Assume complex multiplication as before. Let $\mathcal O_0$ be
the CM order, $d_0$ its discriminant, $a=v_p(d_0)/2$, and
$\sigma$ a lift of Frobenius as in Theorem~\ref{thm:algbranch}.
Write $\varepsilon=\sigma(\sqrt{d_0})/\sqrt{d_0}$.
Then $v_p(\alpha_u)\ge-a$ and for every $n\ge1$,
\[
 T(pn)-p\varepsilon\,\sigma T(n)
       =p^3 n^3g_n(\sigma w)^n J(n),\qquad
 v_p([X^i]J)\ge \lfloor i/2\rfloor-a.
\]
In particular, if $p\nmid d_0$ the formula is integral with the full
precision of Corollary~\ref{cor:fricke}. Its normalized error is
constant modulo $p$ for $p\ge7$. At five it is affine modulo five
and is constant exactly when $J(1)\equiv J(2)\bmod 5$.

More generally, let $0\le v_p(2u-1)<\infty$ with arbitrary
ramification. The same identity and the bound on $\alpha_u$
hold with $J$ locally analytic on $\Z_p$. In the notation of
Theorem~\ref{th:open12}, writing $J=\sum_{j\ge0}J_j\binom{X-1}j$,
one has $v_p(J_j)\ge cj-D(c)-3-a$. In particular finite
differences decide the integral congruence even in this range.
\end{corollary}
\begin{proof}
Enlarge the field to contain all the data, including the
endomorphisms. The equation of $E_u$ has discriminant a unit since
$p\ge5$ and $u(1-u)$ is a unit. Its relative de Rham module on the
smooth family is locally free, with the line generated by $\omega$
a direct summand. The Gauss--Manin connection preserves the integral
module with values in regular one-forms, by its construction as the
connecting map for the filtration by base differentials \cite{GM}. Since
\[
 2b\nabla_\theta\omega=-2u(1-u)\nabla_{\partial/\partial u}\omega,
\]
this vector is integral at the given point. Endomorphisms of the
generic elliptic curve extend over good reduction by the N\'eron
mapping property \cite[Section~2]{Neron}, hence act integrally on this module on the fibre.

Take an integral generator $\lambda$ of the quadratic order, and
write $\lambda_1,\lambda_2$ for its action on the holomorphic and
complementary lines. Thus $(\lambda_1-\lambda_2)^2=d_0$.
The holomorphic projector is
$(\lambda^*-\lambda_2 I)/(\lambda_1-\lambda_2)$.
Project $2b\nabla_\theta\omega$ and negate. Its coefficient on
$\omega$ is $\alpha_u$, so the projector gives the asserted bound.
The characteristic-zero calculation of Corollary~\ref{cor:fricke}
still gives $\alpha_u=be$ since $b\ne0$.

If both weights are integral, take $T_*=b$ since $R(w)=b^2$.
The multiplier in Theorem~\ref{thm:algbranch} is $p\varepsilon$.
Otherwise multiply both by any scalar $\mu$ of valuation $a$.
The new multiplier is $p\varepsilon\mu/\sigma\mu$. Dividing the
resulting identity by $\mu$ proves the bounds and removes the
auxiliary scalar. In the integral case the last assertion follows
by reducing the series coefficientwise.

The de Rham argument required only good reduction and $b\ne0$,
so it also bounds the weights in the general case. Multiply
them by $\mu$ of valuation $a$, for example $\sqrt{d_0}$.
Use Theorem~\ref{th:open12} with $B=0$ and the same cancellation
$\sigma(b)/b$ against $b/\sigma b$, followed by division by
$\mu$. This gives the bound on $J_j$. For a desired congruence
modulo $p^s\mathcal O$ use $cJ_0'\ge s+D(c)+3+a$ and evaluate
the first $J_0'$ positive cutoffs, by the finite precision
argument there. No assertion is made at the branch point
$2u=1$ itself.
\end{proof}

\begin{remark}
The loss in the weight can really occur. In row 38 let
$b=5\sqrt{-7}/9$ and $u=(1+b)/2$. Then $w=1/81$,
$j(E_u)=-3375$, and $e=8/35$ by Section~\ref{sec:cancel}.
The self-isogeny of degree two has trace squared one by the
listed tangent ratio, hence generates the order of discriminant
$-7$. Thus $\alpha_u=8\sqrt{-7}/63$ has valuation $-1/2$ at seven.
The endomorphism projection cannot in general be replaced by an
integral projector at a ramified prime.
The error has additional cancellation. Here $T(n)$ is
$\sqrt{-7}/63$ times the rational weighted sum of row 38. Since
$\varepsilon\sigma(\sqrt{-7})=\sqrt{-7}$, the error scales by the
same factor. The two branch entries of row 38 in
Corollary~\ref{cor:b11exact} have $u(1)/p\equiv2\bmod p$ for
the normalized rational error. The exact zero of Section~\ref{sec:cancel}
therefore gives valuation $4+4v_p(n)+v_p(g_n)+v_p(\sqrt{-7}/63)$
at both five and seven. At seven this is a half-integer.
\end{remark}

\section{Fourteen finite evaluations in common notation}\label{sec:table}
We give a comparison with \cite[Table 1]{LS}, limited to the stated
unweighted evaluations. We use the signature as subscript, writing
$S_d(b)=\sum_{k<p}g_k b^{-k}$ for $\alpha=1/d$, and
$U(63)=\sum_{k<p}\binom{2k}k\binom{4k}{2k}63^{-k}$.
Put $h=(p-1)/2$, $\epsilon=(-1)^h$, $m=\lfloor p/7\rfloor$,
$B=\binom{3m}m$ and
\[
 L=c_r B,\qquad(c_3,c_5,c_6)=(-2,8/3,-44/5),\quad r=p\bmod7
\]
when $r\in\{3,5,6\}$. Write $J=\binom h{\lfloor p/6\rfloor}$,
$K=\binom{h-1}{\lfloor p/4\rfloor}$ and
$R_{20}=\binom h{\lfloor p/20\rfloor}\binom h{\lfloor3p/20\rfloor}$.
All rows require $p>3$. Conditions $I_7,I_3,I_4,I_{20}$ mean
$r\in\{3,5,6\}$, $p\equiv2\bmod3$, $p\equiv3\bmod4$ and
$p\bmod20\in\{11,13,17,19\}$, respectively.
A character in parentheses is a Legendre symbol.
The right column is the value modulo $p$ of the middle column, so each
row gives the unscaled congruence modulo $p^3$ except the last, modulo
$p^2$. All rows use the original upper limit $p-1$.
\[
\begin{array}{cll}
\text{range}&\text{normalized sum}&\text{value}\\\hline
 I_7&S_2(1)/p^2 &-11/L^2\\
 I_7&\epsilon S_2(4096)/p^2&-9/(32L^2)\\
 I_7,\ p>7&S_4(81)/p^2&-50/(9L^2)\\
 I_3&S_2(16)/p^2&-1/J^2\\
 I_3&\epsilon S_2(256)/p^2&1/(8J^2)\\
 I_4&S_4(648)/p^2&-5/(36K^2)\\
 I_4,\ p\ne11&(33/p)S_6(66^3)/p^2&65/(1452K^2)\\
 I_3,\ p>5&S_4(-144)/p^2&1/J^2\\
 I_3,\ p>5&(5/p)S_6(54000)/p^2&1/(25J^2)\\
 I_3&S_3(1458)/p^2&0\\
 I_{20}&S_4(-1024)/p^2&(2,2/9,6/7,2/21)/R_{20}\\
 I_7&S_4(-3969)/p^2&7/(9L^2)\\
 I_7,\ p>7&(-15/p)S_6(-3375)/p^2&-188/(75L^2)\\
 I_7&(p/3)U(63)/p&(1/3,-1/4,5/66)/B
\end{array}
\]
The tuples are in increasing order of residue. The first five entries
come from \cite[Theorems A and D]{Pair}. The two signed normalizations
there use the indicated $\epsilon$. The next two are
Proposition~\ref{prop:paired}. At $-144,54000$ use
\cite[Theorem C]{FP} with $(p-5)/6=\lfloor p/6\rfloor$.
The tenth row is proved in Sections~\ref{sec:zeros} and
\ref{sec:finite}. At $-1024$ the four constants are $8/(5a_r)$ for
$a_r=4/5,36/5,28/15,84/5$ in \cite[Theorem B]{Fermat}.
The last row is \cite[Theorem 14.9]{Joint}. These correspondences
do not assert independent new proofs of these quoted statements.

For the remaining two rows take the twisted values in
\cite[Theorems A and C and proof of Theorem C]{RW}. Write
$S,K_1,C_1$ for the zeroth, first and reciprocal $(k+1)^{-1}$
moments with a common twist $1$ and $(-15/p)$ respectively.
Take $R_7=\sum_{k=0}^h\binom{2k}k^3/(k+1)$. For $p>7$, excluding
$13$ in the quartic row, the cited calculations give
\[
 S\equiv0\bmod p^2,\qquad
 (K_1/p,C_1)\equiv
 \begin{cases}(-8/65,-21R_7)&d=4,\\
 (8/63,15R_7/4)&d=6
 \end{cases}\pmod p .
\]
The finite product in \cite[Theorem A]{RW} reduces to
$SC_1\equiv p^2+(z-1)K_1^2/(z\sigma_0)\bmod p^3$ with
$z=C/b$ at the base $b$. The right side divided by $p^2$ is
$1+4/3=7/3$ and $1+12/35=47/35$ respectively.
Since $R_7\equiv-L^2/7\bmod p$ by \cite[Lemma 4.1]{Pair}, division
gives the two displayed entries. At $p=5,13$ the quartic recurrence
of Section~\ref{sec:zeros} gives $75\bmod125$ and $1859\bmod2197$,
which agree with the claimed values. No division by $47$ occurs.

\section{Analytic tails at every height}\label{s:parity15}
This section concerns values on a fixed supersingular tube. Keep
$\epsilon=\epsilon_2$ of Theorem~\ref{th:fullreturn}. For a unit
$x$ as there write $\omega$ for the Teichm\"uller lift of its
residue, so that $\omega^{p^2}=\omega$, and
$\ell=\log(x/\omega)\in p\mathcal O$.
For $i=0,1,2$, $m\ge1$, $a\ge0$ put
\[
 M_{i,a}=\epsilon^{-\lfloor a/2\rfloor}p^{-a}
              (Z_{p^a m}(x))_i,\quad
 G(T)=\prod_{j\ge0}\Phi(p^jT)^{-1},\quad g_\infty=g_m/G(m)
\]
with $\Phi$ from Lemma~\ref{lem:block}. Define
$A_i(T)=G(T)\exp(\ell T)D_i(T)$ using \eqref{eq:ssrow}.

\begin{theorem}[Interpolation on the two progressions]\label{t:parity15}
For each $b=0,1$ the sequence $M_{i,2h+b}$ has a limit $L_{i,b}$.
For $a=2h+b$ one has
\begin{align*}
 L_{i,b}-M_{i,a}
 &=\epsilon^{-h-1}p^{2a+3-i}m^3g_\infty\omega^{p^b m}R_i(p^a m),\\
 R_i(T)&=\sum_{j\ge0}(\epsilon p^4)^j A_i(p^{2j}T)
 =\sum_{k\ge0}\frac{[T^k]A_i}{1-\epsilon p^{4+2k}}T^k.
\end{align*}
The series $R_i$ is integral restricted and independent of $m,b$.
If $D_i\ne0$ has first nonzero term $dT^u$, the exact valuation
of the error for all sufficiently large $a$ is
\[
 (2+u)a+3-i+(3+u)v_p(m)+v_p(g_m)+v_p(d).
\]
When $D_i(0)$ is a unit this formula holds at every height.
If $D_i=0$ each progression is constant.
\end{theorem}
\begin{proof}
The norm of $\Phi(p^jT)-1$ is at most $p^{-3-3j}$ in the
restricted series ring. Each factor is invertible by the geometric
series. The products and their inverses are Cauchy and have
constant term one. Thus $G(pT)=\Phi(T)G(T)$ and induction gives
$g_{p^a m}=g_\infty G(p^a m)$, with $v_p(g_\infty)=v_p(g_m)$.
The exponential is restricted since $v_p(k!)\le k/(p-1)$.
The unit decomposition of $x$ yields
$x^{p^a m}=\omega^{p^b m}\exp(\ell p^a m)$.
Substitute $n=p^a m$ into \eqref{eq:ssrow} and divide by
$\epsilon^{h+1}p^{a+2}$. The term with $Z_n$ becomes $M_{i,a}$,
leaving
\[
 M_{i,a+2}-M_{i,a}=\epsilon^{-h-1}p^{2a+3-i}
          m^3g_\infty\omega^{p^b m}A_i(p^a m).
\]
The right side tends to zero. Completeness over a nonarchimedean
field gives convergence of its sum. At the next step the external
factor is multiplied by $\epsilon p^4$. Summing gives the first
formula for $R_i$. The restricted norms of the summands are at
most $p^{-4j}$, so coefficient extraction commutes with summation.
This proves the coefficient formula and uniqueness as the
restricted solution of $R_i(T)-\epsilon p^4R_i(p^2T)=A_i(T)$.

The first coefficient of $R_i$ is $d/(1-\epsilon p^{4+2u})$
in degree $u$, with all higher coefficients integral. At
$v_p(p^am)>v_p(d)$ the first term strictly dominates. This gives
the valuation. If $D_i(0)$ is a unit, all the other coefficients
of $D_i$ are divisible by $p$ by Theorem~\ref{th:fullreturn}.
The same holds for $A_i,R_i$, giving domination even at units.
The zero case follows from the difference formula.
Finally $G(0)=1$ gives $g_\infty=\lim_{t\to\infty}g_{p^t m}$,
so $m^3g_\infty\omega^{p^b m}=c_{m,b}$. This proves
Theorem~\ref{main:tail} with $m$ restored to the notation.
\end{proof}

\subsection{Removing any prescribed number of terms in the return}
\label{s:filter16}
The analytic tail gives relations among the errors at different
heights which individual valuations need not detect.
Fix $b=0,1$ and write $M_h=M_{i,2h+b}$ in this subsection.
Let $E$ increase $h$ by one, so it increases the original height
by two. Put $A_{i,j}=[T^j]A_i(T)$ and
\[
 \lambda_j=\epsilon p^{4+2j},\qquad
 P_l(X)=(X-1)\prod_{0\le j<l}(X-\lambda_j),\quad l\ge0.
\]
\begin{corollary}\label{c:filter16}
If $u$ is the least $j\ge l$ for which $A_{i,j}\ne0$, then for
$a=2h+b$ sufficiently large,
\[
 \begin{aligned}
 v_p\big((P_l(E)M)_h\big)
   ={}&(2+u)a+3-i+(3+u)v_p(m)+v_p(g_m)\\
       &+v_p(A_{i,u})+l(l+3).
 \end{aligned}
\]
If no such $u$ exists the filtered sequence is identically zero.
For a free constant and the first $l$ free geometric modes
$\lambda_j^h$ the polynomial $P_l$ is the unique monic
annihilator of least degree.
\end{corollary}
\begin{proof}
Theorem~\ref{t:parity15} gives a convergent expression for
$M_h$ as a constant minus a sum of geometric sequences.
The term in degree $j$ at $h$ is
\[
 \epsilon^{-h-1}p^{2a+3-i}m^3g_\infty\omega^{p^b m}
            (p^a m)^j A_{i,j}/(1-\lambda_j).
\]
Increasing $h$ multiplies it by $\epsilon^{-1}p^{4+2j}=\lambda_j$.
A finite shift polynomial acts term by term by convergence.
The constant and terms with $j<l$ vanish. At $j\ge l$ the
factor $\lambda_j-1$ cancels the denominator up to sign.
Each remaining factor $\lambda_j-\lambda_k$ has valuation
$4+2k$ for $k<l$, totalling $4l+l(l-1)=l(l+3)$.
The first remaining term dominates strictly as soon as
$a+v_p(m)>v_p(A_{i,u})$ by integrality of the later coefficients.
This proves the two claims on the actual sequence.
For the free model, testing the constant and then each geometric
mode separately forces the respective roots $1,\lambda_0,\ldots,
\lambda_{l-1}$. They are distinct by their valuations, proving
minimality. For a specified row, absent coefficients can make a
shorter filter sufficient. Compare the precise data-dependent
statement in Section 12 of the companion paper on trinomial sums.
\end{proof}

\subsection{The actual recurrence and cancellation between cutoffs}
\label{s:observed17}
\begin{proof}[Proof of Theorem~\ref{main:observed17}]
Restore the dependence on $m$ in Theorem~\ref{main:tail}.
Expansion at $p^{2h+b}m$ and $\epsilon^{-1}=\epsilon$ give
\[
 N_h=L-\epsilon^{-1}\sum_{j\ge0}a_j\lambda_j^h.
\]
Each $c_{m,b}$ is integral and nonzero. All factors in the
definition of $a_j$ are integral and the coefficients of the
finitely many restricted series tend to zero. Thus $a_j\to0$
and the sum converges uniformly for $h\ge0$. Applying any finite
linear combination of shifts yields
\[
 (Q(E)N)_h-Q(1)L
       =-\epsilon^{-1}\sum_{j\ge0}a_jQ(\lambda_j)\lambda_j^h.
\]
This tends to zero as $h\to\infty$, since each term has valuation
at least $4h$. If $u$ exists, every summand indexed by $j>u$ has
valuation at least $(6+2u)h$. Under the displayed threshold in
the theorem this strictly exceeds the valuation of the term at
$u$. The entire sum then has precisely the latter valuation.

If the shifted sequence vanishes eventually, taking the limit
first gives $Q(1)L=0$. The valuation just proved rules out any
surviving $u$. Conversely the prescribed roots make every term
zero for all $h$. The required roots are distinct, since their
valuations are distinct. Over the fraction field each contributes
one linear factor and a nonzero polynomial has only finitely many
roots. Their product is already integral. The empty product gives
the monic polynomial $1$ for the identically zero sequence.
\end{proof}

\begin{corollary}[Cancellation by varying the cutoff]\label{c:cutoffs17}
Fix $i,b$ and an integer $l\ge1$. Choose $C_*$ among
$c_{1,b},\ldots,c_{l+1,b}$ of largest valuation. Form the integral
linear combination
\[
 N_h=\sum_{t=0}^l(-1)^{l-t}\binom lt
       \frac{C_*}{c_{t+1,b}}\,M_{i,2h+b}(t+1).
\]
Then $(E-1)N$ vanishes identically exactly when $R_i$ is a
polynomial of degree less than $l$, including the zero polynomial.
Otherwise its eventual valuation has slope $4+2u$ in $h$, where
$u$ is the first $j\ge l$ with $[T^j]R_i\ne0$. In particular
two cutoffs remove the term $\lambda_0^h$ without using its
coefficient.
\end{corollary}
\begin{proof}
The choice of $C_*$ makes each ratio integral. The coefficient
$a_j$ of Theorem~\ref{main:observed17} becomes
\[
 C_*p^{2b+3-i+bj}[T^j]R_i
     \sum_{t=0}^l(-1)^{l-t}\binom lt(1+t)^j.
\]
By inclusion and exclusion the sum counts maps from a $j$-element
set to $l+1$ symbols which use each of the first $l$ symbols.
Thus it is zero for $j<l$, equals $l!$ for $j=l$ and is a
positive integer for every $j>l$. No further coefficient is
lost in characteristic zero. Apply the theorem to $Q(X)=X-1$,
whose values at the $\lambda_j$ are units.
\end{proof}
For $l=1$ the two weights are proportional to
$(-c_{2,b},c_{1,b})$ and the integer in the proof is $2^j-1$.
This is a cancellation built into the observation at a given
height. Corollary~\ref{c:filter16} instead retains the same
cutoff and uses successive heights.

\subsection{An exact increase of slope at five}
At level four take $p=5$, $x=1$. This residue is regular since
$1-64\not\equiv0\bmod5$. In the Legendre description in
Section~\ref{sec:branch}, $\lambda(1-\lambda)=16x\equiv1\bmod5$.
Both roots occur on the marked cover, and the Legendre formula
gives $j=0$ for the curve after the degree-two isogeny. Over
$\mathbb F_5$ the model $y^2=x^3-1$ has six points since cubing
permutes the field. Its trace is zero, so it and the original
curve are supersingular. Thus $\omega=\epsilon=1$.

\begin{corollary}\label{c:five17}
Put $U_h(m)=M_{0,2h}(m)/c_{m,0}$ for $m=1,2$.
Both denominators are units. For every $h\ge0$,
\[
 \begin{aligned}
 v_5(U_{h+1}(m)-U_h(m))&=4h+3,\\
 v_5\big((U_{h+1}(2)-U_h(2))-(U_{h+1}(1)-U_h(1))\big)&=6h+4.
 \end{aligned}
\]
\end{corollary}
\begin{proof}
Here $g_k=\binom{2k}k^3$ and $g_1,g_2$ are units. Write
$D=D_0$ from \eqref{eq:ssrow}. For $r=v_5(n)$ the table gives
residues modulo $125$. Each column can be computed with integers
by starting at $B_0=1$ and iterating the exact division
$B_{k+1}=2(2k+1)B_k/(k+1)$ through $k=248$.
Then $S_n=\sum_{k<n}B_k^3$.
\[
\begin{array}{c|rrrr}
 n&1&2&5&10\\\hline
 (S_{25n}-25S_n)/5^{5+3r} &99&74&29&64\\
 (n/5^r)^3g_n &8&103&8&103\\
 D(n)&28&8&113&88
\end{array}
\]
Since $D$ is constant modulo $5$ coefficientwise, $D(0)$ is a
unit and $D(10)-D(5)\equiv5[T]D\bmod125$. Hence
$[T]D\equiv-5\bmod25$. As $G\in1+125T^3\Z_5\langle T\rangle$
and $\ell=0$, the series $A_0=GD$ has the same first two
coefficients as $D$. The difference formula in the proof of
Theorem~\ref{t:parity15} gives
\[
 U_{h+1}(m)-U_h(m)=5^{4h+3}A_0(5^{2h}m).
\]
Every value on the right after removing the power of five is a
unit. In $A_0(2\cdot5^{2h})-A_0(5^{2h})$ the linear contribution
has valuation $1+2h$, and terms of degree at least two have
valuation at least $1+4h$. This proves the second equality for
$h\ge1$. For $h=0$ use $A_0(2)-A_0(1)\equiv8-28\bmod125$.
\end{proof}

\subsection*{Code and reproducibility of the return calculation}
The program \texttt{check15.py} checks the unnormalized difference
at $n=p^{e-2}$ to $\min(t,3e-1-i)$ digits for a modulus $p^t$.
The table has $220$ lifts counted with height, $5\le p\le31$,
$4\le e\le9$, all of positive sign. The program \texttt{jets15.cpp}
computes all six coordinates at both lengths from \texttt{discs15.dat}.
These finite checks
test \eqref{eq:ssrow} at capped precision and cannot certify the
nonvanishing of the leading coefficient in general.

\section*{Limitations and open problems}
The zero classification is finite in catalogue size and uniform in
the prime. The CM proof uses neither a regulator nor an equality of
limiting periods. The denominator application of
Proposition~\ref{prop:otherden} at branch primes uses
Lemma~\ref{lem:branchweak}. The full signed multiplier on this
locus follows independently in Corollary~\ref{cor:b11all}.
The arithmetic evaluations in Section~\ref{sec:cover} use the finite
identities stated there. None of these results identifies a general
crystalline comparison or the integral class of a graph.

For the analytic tails the remaining question is which $R_i$
have finite support and which cutoffs force further cancellation.
Theorem~\ref{main:observed17} gives an exact criterion once those
coefficients are known. The integral estimates at the branch
require the depth in Theorem~\ref{thm:algbranch}. The open-disc
interpolation at smaller depth by itself gives only a finite test.

\section{Code and reproducibility}
\noindent The shared software and data deposit has reserved DOI
\href{https://doi.org/10.5281/zenodo.25796106}{\texttt{10.5281/zenodo.25796106}}.
The directory \texttt{II/} contains the programs for this article.
Its \texttt{README.md} lists the inputs, dependencies and commands.
The root manifest records the SHA-256 digest of each file.

Directory \texttt{II/} of the computational supplement contains the
programs and input data. The modular equation reconstruction and
the algebraic sharpness examples are implemented in
\texttt{exactcm.py} and \texttt{check\_branch\_examples.py}.
The scripts \texttt{defect.py}, \texttt{loops.py} and
\texttt{more.py} perform catalogue and denominator checks.
The script \texttt{b11.py} reproduces the 59 residues, the extra
digits and six-digit lifts of the 17 roots. Its additional checks
at four cutoffs and small Archimedean arguments are redundant
for the proofs. The polynomial arithmetic for the two small primes
and the real inequalities is illustrated in \texttt{small.py}.
The scripts \texttt{paired.py}, \texttt{supersingular.py},
\texttt{apery11.py} and \texttt{blocks11.py} test finite identities,
supersingular residues and expansions of blocks. The six-coordinate
return test uses \texttt{jets15.cpp} and \texttt{check15.py}.
The input formulae and finite reductions are specified in the text.

\section*{Provenance statement}
ChatGPT and Codex assisted with derivations, computation, literature
checks and drafting. The authors are responsible for the statements
and arguments.

\clearpage
\linespread{0.95}\selectfont


\begin{thebibliography}{99}
\bibitem{LS} Y.-T.~Li and Z.-H.~Sun, Supercongruences and local splitting of hypergeometric truncations, \href{https://hexagonmath.org/2612.11271v1}{Hexagon 2612.11271v1} (2026).
\bibitem{Joint} S. Pineda Montoya and V. Men\dj{}u\v{s}i\'c,
Supercongruences for Ap\'ery-like sequences and truncated periods,
\href{https://hexagonmath.org/2612.08173v1}{Hexagon 2612.08173v1}.
\bibitem{CG} H.~Cohen and J.~Guillera,
Rational hypergeometric Ramanujan identities for $1/\pi^c$, survey and generalizations,
\href{https://arxiv.org/abs/2101.12592v1}{arXiv:2101.12592v1} (2021).
\bibitem{SunL} Z.-H.~Sun, Ramanujan-type supercongruences involving $\binom{2k}k\binom{3k}k\binom{6k}{3k}$, \href{https://hexagonmath.org/2612.10570v1}{Hexagon 2612.10570v1} (2026).
\bibitem{SunQ} Z.-H.~Sun, Ramanujan-type supercongruences involving $\binom{2k}k^2\binom{4k}{2k}$, \href{https://hexagonmath.org/2612.10579v1}{Hexagon 2612.10579v1} (2026).
\bibitem{SunI} Z.-H.~Sun, Interpolation and Ramanujan-type supercongruences, \href{https://hexagonmath.org/2612.10502v1}{Hexagon 2612.10502v1} (2026).
\bibitem{FP} S.~Pineda Montoya and V.~Men\dj{}u\v{s}i\'c, Reciprocal moments and third digits of binomial periods at CM parameters, \href{https://hexagonmath.org/2612.10914v1}{Hexagon 2612.10914v1} (2026).
\bibitem{CLDNS} S.~Chisholm, A.~Deines, L.~Long, G.~Nebe and H.~Swisher,
$p$-adic analogues of Ramanujan type formulas for $1/\pi$,
\emph{Mathematics} \textbf{1} (2013), 9--30,
\href{https://doi.org/10.3390/math1010009}{doi:10.3390/math1010009}.
\bibitem{Voight} J.~Voight, \emph{Quaternion Algebras}, Graduate Texts in Mathematics 288, Springer, 2021. \href{https://doi.org/10.1007/978-3-030-56694-4}{doi:10.1007/978-3-030-56694-4}, especially
\href{https://doi.org/10.1007/978-3-030-56694-4_42}{Chapter 42} and
\href{https://doi.org/10.1007/978-3-030-56694-4_13}{Chapter 13}.
\bibitem{SPdigit} S. Pineda Montoya, Stationary digit transfer for
factorial ratios and supercongruences at double Hasse roots,
\href{https://hexagonmath.org/2612.00906v1}{Hexagon 2612.00906v1}.
\bibitem{SPmult} S. Pineda Montoya and V. Men\dj{}u\v{s}i\'c,
Multiplier transfer and exact denominators for cubic and quartic
factorial sums, \href{https://hexagonmath.org/2612.09021v1}{Hexagon 2612.09021v1}.
\bibitem{TF} S.~Pineda Montoya and V.~Men\dj{}u\v{s}i\'c, Transfer matrices, midpoint supercongruences and weighted sums for Ap\'ery-like sequences, \href{https://hexagonmath.org/2612.09033v1}{Hexagon 2612.09033v1} (2026).
\bibitem{DR} P. Deligne and M. Rapoport, Les sch\'emas de modules
de courbes elliptiques, \emph{Lecture Notes in Math.} \textbf{349}
(1973), 143--316.
\bibitem{Fricke} V.~Men\dj{}u\v{s}i\'c and S.~Pineda Montoya,
Integral difference quotients and cubic Fricke supercongruences,
\href{https://arxiv.org/abs/2612.30971v1}{arXiv:2612.30971v1} (2026).
\bibitem{obv} F.~Beukers and M.~Vlasenko, Dwork crystals III.
From excellent Frobenius lifts towards supercongruences,
\href{https://arxiv.org/abs/2105.14841}{arXiv:2105.14841}.
\bibitem{obeu} F.~Beukers, Supercongruences using modular forms,
\href{https://arxiv.org/abs/2403.03301}{arXiv:2403.03301}.
\bibitem{okatz} N.~M.~Katz, The Eisenstein measure and $p$-adic interpolation,
\emph{Amer. J. Math.} \textbf{99} (1977), 238--311,
\href{https://web.math.princeton.edu/~nmk/old/eismeasure.pdf}{author's copy}.
\bibitem{osun} Z.-H.~Sun, Legendre polynomials and supercongruences,
\emph{Acta Arith.} \textbf{159} (2013), 169--200,
\href{https://doi.org/10.4064/aa159-2-6}{doi:10.4064/aa159-2-6}.
\bibitem{osy} Z.-H.~Sun and D.~Ye, Supercongruences via Beukers' method,
\href{https://arxiv.org/abs/2408.09776v4}{arXiv:2408.09776v4}.
\bibitem{Mahler} E.~de Shalit, Mahler bases and elementary $p$-adic
analysis, \href{https://www.ma.huji.ac.il/~deshalit/new_site/files/Mahler.pdf}{author's text}.
\bibitem{SunCuts17} Z.-H.~Sun, Supercongruences for two truncations of a Ramanujan-type sum,
\href{https://hexagonmath.org/2612.12210v1}{Hexagon 2612.12210v1} (2026).
\bibitem{GZ17} V.~J.~W.~Guo and W.~Zudilin, Dwork-type supercongruences through a creative $q$-microscope,
\href{https://arxiv.org/abs/2001.02311}{arXiv:2001.02311}.
\bibitem{GM} The Stacks Project Authors, The Gauss--Manin connection, \href{https://stacks.math.columbia.edu/tag/0FMN}{Tag 0FMN}.
\bibitem{Neron} S.~Lichtenstein, N\'eron models, Stanford seminar notes, \href{https://math.stanford.edu/~conrad/mordellsem/Notes/L11.pdf}{Section 2}.
\bibitem{Pair} S.~Pineda Montoya and V.~Men\dj{}u\v{s}i\'c, Finite pairings for binomial cubes and harmonic sums at complex multiplication parameters, \href{https://hexagonmath.org/2612.09020v1}{Hexagon 2612.09020v1} (2026).
\bibitem{Fermat} S.~Pineda Montoya and V.~Men\dj{}u\v{s}i\'c, Fermat determinants and reciprocal moments of quartic binomial sums, \href{https://hexagonmath.org/2612.11286v1}{Hexagon 2612.11286v1} (2026).
\bibitem{RW} S.~Pineda Montoya and V.~Men\dj{}u\v{s}i\'c, Reciprocal weights for cubic and sextic periods and a comparison with the Fermat curve of degree nineteen, \href{https://hexagonmath.org/2612.09029v1}{Hexagon 2612.09029v1} (2026).
\end{thebibliography}
\end{document}